\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{7d3f8e1b61e38e711bf3a7ea1033d18472d3e4f8aba1386ff8fcfd1151fa9f35}
\newcommand{\revb}{bdfd8c00a5f81d7ddb1a91b23d0d381d980873a4877b27418119326c291e0992}
\newcommand{\revc}{e3f0cf52390e5a788d4c743b4746d5762eeec1997f4516aa5ff26887614975dd}

\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ind}[1]{\mathbf 1_{#1}}
\newcommand{\dd}{\mathrm d}
\newcommand{\symdiff}{\mathbin{\triangle}}
\newcommand{\Nor}{\mathcal N(0,1)}
\newcommand{\T}[1]{T_{#1}}
\newcommand{\Stab}[2]{S_{#1}(#2)}
\newcommand{\hs}[2]{H(#1,#2)}
\newcommand{\Phiinv}{\Phi^{-1}}
\newcommand{\PhiTwo}{\Phi_2}
\newcommand{\Lam}{\Lambda}
\newcommand{\gdens}[1]{g_{#1}}
\newcommand{\Kmeh}[1]{K_{#1}}
\newcommand{\vs}[1]{v_{#1}}
\newcommand{\LG}{\mathcal L}
\newcommand{\gradsq}[2]{\abs{\nabla #1}^2(#2)}
\newcommand{\Jint}[2]{\mathcal J^{#2}_{#1}}
\newcommand{\Iint}[1]{\mathcal I_{#1}}
\newcommand{\pd}[1]{\partial_{#1}}
\newcommand{\pdd}[1]{\partial^2_{#1}}
\newcommand{\Lap}[1]{\Delta_{#1}}
\newcommand{\Phibar}{\bar\Phi}
\newcommand{\Iso}{I}
\newcommand{\Dtr}{\mathcal D}
\newcommand{\sigb}{\sigma_b}
\newcommand{\rb}{r_b}
\newcommand{\Abar}[1]{\bar A_{#1}}
\newcommand{\Hz}{H_0}
\newcommand{\lfac}[1]{\bigl(\sqrt{\log(e/#1)}\bigr)^{-1}}
\newcommand{\phitwo}{\varphi_2}
\newcommand{\Orth}{\mathcal Q}
\newcommand{\Lstar}{\Lambda_\star}
\newcommand{\Pim}[1]{\Pi_{#1}}

\title{Comparison of Gaussian noise-stability deficits and a robust Borell inequality}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Comparison of Gaussian noise-stability deficits and a robust Borell inequality}

\hypersetup{
  pdftitle={Comparison of Gaussian noise-stability deficits and a robust Borell inequality},
  pdfauthor={Yifeng Li},
  pdfsubject={Let Delta\_rho(A) be the deficit in Borell's Gaussian noise-stability inequality at correlation rho of a measurable set A in R\textasciicircum n relative to a half-space H of the same Gaussian measure. We prove that sqrt(1 - rho) Delta\_r(A) <= sqrt(1 + rho - 2r) Delta\_rho(A) for 0 <= r <= rho < 1. For the half-space H whose normal points in the direction of the barycentre of A, we prove a lower bound for Delta\_rho(A) by eta, the integral of (1\_H - 1\_A) T\_rho 1\_H, with explicit constants; together with Eldan's upper bound Delta\_rho(A) <= 2 eta it proves his conjecture of a two-sided estimate without its smallness hypothesis. We also prove a dimension-free lower bound by gamma(A symmetric difference H)\textasciicircum 2 with explicit dependence on the measure and the correlation, and perturbations of half-spaces show that at every fixed measure the orders in the correlation of both lower bounds are optimal at both endpoints. For the barycentre deficit eps of A we prove a lower bound with the loss log(e/eps)\textasciicircum(-1/2), whose power cannot be improved at a fixed positive correlation. Finally, one-dimensional examples disprove the equal-measure version of the monotonicity conjectured by Mossel and Neeman. The proofs compare semigroup interpolations at different correlations and use a spectral estimate at small correlation. The results are formalised in Lean 4.},
  pdfkeywords={Gaussian noise stability, Borell's inequality, Ornstein-Uhlenbeck semigroup, robust isoperimetric inequalities, Gaussian half-spaces, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
Let $\Delta_\rho(A)$ be the deficit in Borell's Gaussian noise-stability inequality at correlation
$\rho$ of a measurable set $A\subseteq\R^n$ relative to a half-space $H$ of the same Gaussian
measure. We prove that
\[
\sqrt{1-\rho}\,\Delta_r(A)\le\sqrt{1+\rho-2r}\,\Delta_\rho(A),\qquad 0\le r\le\rho<1.
\]
For the half-space $H$ whose normal points in the direction of the barycentre of $A$, we prove a
lower bound for $\Delta_\rho(A)$ by $\eta=\int(\ind H-\ind A)\,\T\rho\ind H\,\dd\gamma$ with explicit
constants; together with Eldan's upper bound $\Delta_\rho(A)\le2\eta$ it proves his conjecture of a
two-sided estimate without its smallness hypothesis. We also prove a dimension-free lower bound by
$\gamma(A\symdiff H)^2$ with explicit dependence on the measure and the correlation, and perturbations
of half-spaces show that at every fixed measure the orders in the correlation of both lower bounds
are optimal at both endpoints. For the barycentre deficit $\varepsilon$ of $A$ we prove a lower bound with the loss
$\log(e/\varepsilon)^{-1/2}$, whose power cannot be improved at a fixed positive correlation. Finally,
one-dimensional examples disprove the equal-measure version of the monotonicity conjectured by Mossel
and Neeman. The proofs compare semigroup interpolations at different correlations and use a spectral
estimate at small correlation. The results are formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

\subsection{Noise stability and Borell's inequality}\label{sec:intro-context}

Let $\gamma=\gamma_n$ be the standard Gaussian measure on $\R^n$. For a correlation $\rho\in[0,1)$ the
Ornstein--Uhlenbeck operator acts by $\T\rho f(x)=\int f\bigl(\rho x+\sqrt{1-\rho^2}\,y\bigr)\,\dd\gamma(y)$,
and the noise stability of a measurable set $A\subseteq\R^n$ is
\[
\Stab\rho A=\int\ind A\,\T\rho\ind A\,\dd\gamma
=\int\!\!\int\ind A(x)\,\ind A\bigl(\rho x+\sqrt{1-\rho^2}\,y\bigr)\,\dd\gamma(y)\,\dd\gamma(x)
\]
(\cref{sec:defs-gaussian} and \cref{def:ou}). For $u\in\R^n$ and $b\in\R$ we write
$\hs ub=\{x:\ip ux\ge b\}$. Borell's noise stability inequality states that among all sets of a given Gaussian measure,
half-spaces have the largest noise stability; in the form for two sets it is stated by Mossel and
Neeman as \cite[Theorem~1.1, p.~435]{MosselNeeman2015}, who attribute it to Borell \cite{Borell1985}.
For one set it reads $\Stab\rho A\le\Stab\rho H$ whenever $H=\hs ub$, $\abs u=1$, $\gamma(H)=\gamma(A)$
and $0\le\rho<1$, and \cref{prop:borell}(c) proves it in this form. Mossel and Neeman characterise
the case of equality \cite[Theorem~1.3 and the paragraph after it, p.~436]{MosselNeeman2015}: for
nontrivial sets and nonzero correlation, equality characterises parallel half-spaces modulo null
sets. Eldan gives a proof of the inequality and of its equality case by stochastic calculus
\cite[p.~2 and Theorem~1, p.~3]{Eldan2015} and attributes the inequality to Borell and the
characterisation of equality to Mossel and Neeman \cite[p.~3]{Eldan2015}. The range of his
Theorem~1 includes $\rho=0$, and its equality clause needs $\rho>0$: at $\rho=0$ every measurable set of the
given measure attains equality, as $\Stab0{\hs ub}-\Stab0A=0$ whenever $\gamma(\hs ub)=\gamma(A)$.

For a measurable $A$, a unit vector $u$ and $b$ with $\gamma(\hs ub)=\gamma(A)$, this paper studies
the deficit and the quantity
\[
\Delta_\sigma=\Stab\sigma H-\Stab\sigma A,\qquad
\eta_\sigma=\int(\ind H-\ind A)\,\T\sigma\ind H\,\dd\gamma\qquad(H=\hs ub)
\]
of \cref{def:deficits}, with $\Delta=\Delta_\rho$ and $\eta=\eta_\rho$ when $\rho$ is fixed. For
$\abs\sigma<1$, $\T\sigma\ind H(x)=\Phi\bigl((\sigma\ip ux-b)/\sqrt{1-\sigma^2}\bigr)$
(\cref{lem:ou-elementary}(c)).

\subsection{Main results}\label{sec:intro-results}

\begin{theorem}\label{thm:comparison}
Let $n\in\N$, let $A\subseteq\R^n$ be measurable, $u\in\R^n$ with $\abs u=1$, $b\in\R$ with
$\gamma(\hs ub)=\gamma(A)$, and $r,\rho\in\R$ with $0\le r\le\rho<1$. Put $H=\hs ub$ and
$\Delta_\sigma=\Stab\sigma H-\Stab\sigma A$. Then:
\begin{enumerate}[label=(\alph*)]
\item $\sqrt{1-\rho}\,\Delta_r\le\sqrt{1+\rho-2r}\,\Delta_\rho$;
\item $\sqrt{1-\rho}\,\Delta_r\le\sqrt2\,\sqrt{1-r}\,\Delta_\rho$;
\item $\Delta_r/(1-r)\le\Delta_\rho/(1-\rho)$, so that $\sigma\mapsto\Delta_\sigma/(1-\sigma)$ is nondecreasing on $[0,1)$.
\end{enumerate}
\end{theorem}

By \cref{prop:near-one}(d), the constant $\sqrt2$ in (b) cannot be replaced by a number below $1+2^{-12}$,
already for the sets of measure $1/2$ in $\R$ and $H=\hs{e_0}0$.

\begin{theorem}\label{thm:robust}
Let $n\in\N$, let $A\subseteq\R^n$ be measurable with $0<\gamma(A)<1$, $u\in\R^n$ with $\abs u=1$, and
suppose that there is $t\ge0$ with $\int_Ax\,\dd\gamma(x)=t\,u$. Let $b\in\R$ with
$\gamma(\hs ub)=\gamma(A)$ and $0<\rho<1$. Put $a=\gamma(A)$, $H=\hs ub$,
$\Delta=\Stab\rho H-\Stab\rho A$ and $\eta=\int(\ind H-\ind A)\,\T\rho\ind H\,\dd\gamma$. Then
\begin{enumerate}[label=(\roman*)]
\item $2^{-20}\min(a,1-a)\,(1+\abs b)^{-1}(1-\rho)\,\eta\le\Delta$;
\item $\Delta\le2\eta$;
\item $2^{-20}\sqrt{1-\rho}\,\min\bigl(\rho,(1+\abs b)^{-2}\bigr)\,\gamma(A\symdiff H)^2\le\Delta$.
\end{enumerate}
\end{theorem}

Part (ii) is Eldan's upper bound \cite[(129) and (130), pp.~42--43]{Eldan2015}; it holds without the
hypotheses on the measure and the barycentre (\cref{lem:bilinear}(g)). In \cref{thm:robust} the number
$b$ is determined by $a$: for $u,u'\in\R^n$ with $\abs u=\abs{u'}=1$ and $b,b'\in\R$,
$\gamma(\hs ub)=\gamma(\hs{u'}{b'})$ implies $b=b'$, since $\gamma(\hs ub)=\Phibar(b)$
(\cref{lem:ou-elementary}(c)) and $\Phi$ is strictly increasing.

The proof of \cref{thm:robust} gives larger constants in (i) and (iii): under the hypotheses of
\cref{thm:robust},
\[
2^{-15}\min(a,1-a)\,(1+\abs b)^{-1}(1-\rho)\,\eta\le\Delta,\qquad
2^{-18}\sqrt{1-\rho}\,\min\bigl(\rho,(1+\abs b)^{-2}\bigr)\,\gamma(A\symdiff H)^2\le\Delta .
\]
Indeed, with $\sqrt2\sqrt{1-\rb}\le\frac{283}{200}$ in place of $\sqrt2\sqrt{1-\rb}\le\frac32$ in Step~6 of
the proof in \cref{sec:robust-proof}, the constant $K$ there becomes
$\frac{200}{283}\cdot\frac{127}{256}\cdot2^{-12}$, which is at least $2^{-14}$ and at least $22\cdot2^{-18}$.

Solved for $\gamma(A\symdiff H)$, (iii) gives, under the hypotheses of \cref{thm:robust},
\[
\gamma(A\symdiff H)\le2^{10}(1-\rho)^{-1/4}\max\bigl(\rho^{-1/2},1+\abs b\bigr)\sqrt\Delta .
\]

Under the hypotheses of \cref{thm:robust}, $\eta\ge0$, and each of $\Delta=0$ and $\eta=0$ holds if
and only if $\gamma(A\symdiff H)=0$. Indeed, the coefficient of $\gamma(A\symdiff H)^2$ in (iii) is
positive, so $\Delta\ge0$, $2\eta\ge\Delta$ by (ii), and $\Delta=0$ forces $\gamma(A\symdiff H)=0$;
$\eta=0$ forces $\Delta=0$ by (ii); and if $\gamma(A\symdiff H)=0$, then $\ind A=\ind H$ almost
everywhere, so $\eta=0$ and $\Stab\rho A=\Stab\rho H$ (\cref{lem:bilinear}(e)). Consequently, for
measurable $A\subseteq\R^n$ with $0<\gamma(A)<1$ and $0<\rho<1$, $\Stab\rho A=\Lam(\rho,\gamma(A))$,
the noise stability of a half-space of measure $\gamma(A)$ (\cref{prop:borell}(b)), if and only if
$\gamma(A\symdiff\hs ub)=0$ for some $u\in\R^n$ with $\abs u=1$ and some $b\in\R$; this is the equality case
of Borell's inequality for one set recalled in \cref{sec:intro-context}.

Every measurable set of nontrivial Gaussian measure admits a comparison half-space as in
\cref{thm:robust}, simultaneously for all correlations: if $A\subseteq\R^n$ is measurable with $0<\gamma(A)<1$, there are
$u\in\R^n$ with $\abs u=1$ and $b\in\R$ with $\gamma(\hs ub)=\gamma(A)$ such that (i), (ii) and (iii)
hold for $H=\hs ub$ at every $\rho\in(0,1)$. One takes $b=\Phiinv(1-\gamma(A))$ and, with
$z_A=\int_Ax\,\dd\gamma$, $u=z_A/\abs{z_A}$ if $z_A\ne0$, and an arbitrary unit vector, which exists as
$n>0$, if $z_A=0$.

\begin{theorem}\label{thm:barycentre}
Let $n\in\N$, let $A\subseteq\R^n$ be measurable, $u\in\R^n$ with $\abs u=1$, $b\in\R$ with
$\gamma(\hs ub)=\gamma(A)$, and $0\le\rho<1$. Put $H=\hs ub$ and
$\varepsilon(A)=\abs{\int_Hx\,\dd\gamma}^2-\abs{\int_Ax\,\dd\gamma}^2$. Then
\[
2^{-18}e^{-\abs b}(1+\abs b)^{-3}\sqrt{1-\rho}\,\min\bigl(\rho,\lfac{\varepsilon(A)}\bigr)\,\varepsilon(A)
\le\Stab\rho H-\Stab\rho A .
\]
Moreover, let $\Hz=\hs{e_0}0\subseteq\R^1$, for $t\in\R$ let
$\Abar t=\{x\in\R^1:x_0\in[0,t]\cup(-\infty,-t]\}$, and put
$\varepsilon(t)=\abs{\int_{\Hz}x\,\dd\gamma_1}^2-\abs{\int_{\Abar t}x\,\dd\gamma_1}^2$. For every $t\ge2$,
$\Abar t$ is measurable, $\gamma_1(\Abar t)=1/2$, $\varepsilon(t)>0$, and
$\Stab\rho\Hz-\Stab\rho{\Abar t}\le4\,\varepsilon(t)\,\lfac{\varepsilon(t)}$ for every $\rho\in[0,1)$; and
$\varepsilon(t)\to0$ as $t\to\infty$.
\end{theorem}

In the second part the constant $4$ can be lowered to $2$: for $t>0$ and $0\le\rho<1$,
$\Stab\rho\Hz-\Stab\rho{\Abar t}\le2\,\Nor\bigl((t,\infty)\bigr)$, and if moreover $t\ge2$, then
$\Stab\rho\Hz-\Stab\rho{\Abar t}\le2\,\varepsilon(t)\,\lfac{\varepsilon(t)}$.
Indeed, $\gamma_1(\Abar t)=\gamma_1(\Hz)$ by \cref{lem:tail-family}(a), so \cref{lem:bilinear}(j) and
\cref{lem:tail-family}(c) give the first bound, and for $t\ge2$ the chain
$2\,\Nor((t,\infty))\le2\varphi(t)/t\le2\,\varepsilon(t)/t\le2\,\varepsilon(t)\,\lfac{\varepsilon(t)}$ of the proof of
\cref{thm:barycentre} in \cref{sec:barycentre} gives the second.

We call $\varepsilon(A)$ the barycentre deficit of $A$ with respect to $H$. For the half-space in the
direction of $\int_Ax\,\dd\gamma$ it is the quantity $\varepsilon(A)$ of Eldan
\cite[(1)--(3) and p.~4]{Eldan2015}, recalled in \cref{sec:intro-new}, who interprets it as the
deficit of the first-order Hermite coefficients \cite[Remark~3, p.~4]{Eldan2015}.

The power $-1/2$ of the logarithm in \cref{thm:barycentre} cannot be improved at any fixed
$0<\rho<1$: for all $\alpha<1/2$, $c>0$ and $0\le\rho<1$, with $\Hz$, $\Abar t$ and $\varepsilon(t)$ as
in \cref{thm:barycentre},
$\Stab\rho\Hz-\Stab\rho{\Abar t}<c\,\varepsilon(t)\log\bigl(e/\varepsilon(t)\bigr)^{-\alpha}$ for all
sufficiently large $t$.
Eldan states for the sets $(-\infty,\Phiinv(1/2-s)]\cup[\Phiinv(1-s),\infty)$ with $s\to0$ that a
loss of at least the order $\sqrt{\abs{\log\varepsilon(A)}}$ is necessary in the lower bound of his
Theorem~2 \cite[Section~1.1, p.~7]{Eldan2015}. \Cref{thm:robust} measures the distance from $A$ to
the half-space in the direction of $\int_Ax\,\dd\gamma$ by $\eta$ and by $\gamma(A\symdiff H)$, and
\cref{thm:barycentre} measures it by $\varepsilon(A)$, for every half-space of the measure of $A$ and
without a hypothesis on the direction of $\int_Ax\,\dd\gamma$.

\Cref{thm:comparison,thm:robust}, the first part of \cref{thm:barycentre} and
\cref{thm:counterexample}(a) are vacuous for $n=0$,
where $\R^0$ contains no unit vector; at $r=0$, \cref{thm:comparison}(a) reads
$0\le\sqrt{1+\rho}\,\Delta_\rho$, as $\Stab0H-\Stab0A=0$, and at $r=\rho$ its two sides are equal; and
in \cref{thm:barycentre} the left side of the first inequality is $0$ at $\rho=0$ and when
$\varepsilon(A)=0$.

\begin{theorem}\label{thm:sharp}
In $\R^2$, with $\gamma=\gamma_2$, let $b\in\R$ and $H=\hs{e_0}b$, and for $\rho\in(0,1)$ and measurable
$B\subseteq\R^2$ put $\Delta(B)=\Stab\rho H-\Stab\rho B$, $\eta(B)=\int(\ind H-\ind B)\,\T\rho\ind H\,\dd\gamma$ and
$d(B)=\gamma(B\symdiff H)$. For $\varepsilon,c\in\R$ let
$A(\varepsilon,c)=\{x\in\R^2:x_0\ge b+\varepsilon(x_1^2-1)+c\}$, and put
\[
\varepsilon_0(b)=\frac{e^{-b^2/2}}{32(1+\abs b)^2},\qquad
\Lstar(b,\rho)=\frac{e\pi}4\,\rho\sqrt{1-\rho}\,\frac{e^{\rho b^2/(1+\rho)}}{\sqrt{1+\rho}} .
\]
Call $B\subseteq\R^2$ admissible if $B$ is measurable, $\gamma(B)=\gamma(H)$ and $\int_Bx\,\dd\gamma=\tau e_0$ for some
$\tau\ge0$.
\begin{enumerate}[label=(\alph*)]
\item For every $\varepsilon$ with $0<\varepsilon\le\varepsilon_0(b)$ there is exactly one $c\in\R$ with
$\gamma(A(\varepsilon,c))=\gamma(H)$.
\item Let $c\colon\R\to\R$ satisfy $\gamma(A(\varepsilon,c(\varepsilon)))=\gamma(H)$ for every
$\varepsilon\in(0,\varepsilon_0(b)]$, and put $A_\varepsilon=A(\varepsilon,c(\varepsilon))$. Then for every
$\varepsilon\in(0,\varepsilon_0(b)]$, $\abs{c(\varepsilon)}<(1+\abs b)\varepsilon^2$ and
$\int_{A_\varepsilon}x\,\dd\gamma=\tau e_0$ for some $\tau>0$; and for every $\rho\in(0,1)$, as $\varepsilon\to0^+$,
\[
\frac{\Delta(A_\varepsilon)}{\eta(A_\varepsilon)}\to2(1-\rho),\qquad d(A_\varepsilon)\to0,\qquad
\frac{\Delta(A_\varepsilon)}{d(A_\varepsilon)^2}\to\Lstar(b,\rho).
\]
\item Let $\rho\in(0,1)$. For every $\kappa>2(1-\rho)$ there is an admissible $B$ with $\eta(B)>0$ and
$\Delta(B)<\kappa\,\eta(B)$; for every $\kappa>\Lstar(b,\rho)$ there is an admissible $B$ with $d(B)>0$ and
$\Delta(B)<\kappa\,d(B)^2$; and for all real $p<2$ and $\kappa>0$ there is an admissible $B$ with $d(B)>0$ and
$\Delta(B)<\kappa\,d(B)^p$.
\end{enumerate}
\end{theorem}

The admissible sets of \cref{thm:sharp} are measurable, have the measure $\gamma(H)\in(0,1)$ and a
barycentre that is a nonnegative multiple of $e_0$, so they satisfy the hypotheses of
\cref{thm:robust}. Let $b\in\R$ and $\rho\in(0,1)$, with $\Delta$, $\eta$, $d$, $\Lstar$ and the
admissible sets as in \cref{thm:sharp}. If $c\in\R$ and $c\,\eta(B)\le\Delta(B)$ for every admissible
$B$, then $c\le2(1-\rho)$; if $c\in\R$ and $c\,d(B)^2\le\Delta(B)$ for every admissible $B$, then
$c\le\Lstar(b,\rho)$; and
\[
\frac{e\pi}{4\sqrt2}\,\rho\sqrt{1-\rho}\le\Lstar(b,\rho)\le\frac{e\pi}4\,e^{b^2/2}\rho\sqrt{1-\rho}.
\]
Moreover, for all $a\in(0,1)$, $c>0$ and $\theta<1$ there are $\rho\in(0,1)$, a measurable
$A\subseteq\R^2$ with $\gamma(A)=a$, $u\in\R^2$ with $\abs u=1$, $t\ge0$ with $\int_Ax\,\dd\gamma=t\,u$ and
$b\in\R$ with $\gamma(\hs ub)=\gamma(A)$ such that, with $\Delta$ and $\eta$ taken for $H=\hs ub$ as in
\cref{thm:robust}, $\eta>0$ and $\Delta<c\,(1-\rho)^{\theta}\,\eta$.
At every fixed measure the best possible orders in the correlation are therefore $1-\rho$ in
\cref{thm:robust}(i) and $\rho\sqrt{1-\rho}$ in (iii). The exponent of the distance in (iii) is
optimal by \cref{thm:sharp}(c).

\Cref{prop:layers}(b) shows that the constant $2$ of \cref{thm:robust}(ii) cannot be lowered at any
measure and correlation: for every $b\in\R$ and $\rho\in(0,1)$, with $H=\hs{e_0}b\subseteq\R^1$ and
$\Delta$, $\eta$ as in \cref{thm:robust}, every $C\in\R$ with $\Delta\le C\eta$ for all measurable
$A\subseteq\R^1$ with $\gamma(A)=\gamma(H)$ and $\int_Ax\,\dd\gamma=\tau e_0$ for some $\tau\ge0$
satisfies $C\ge2$.
For large $\abs b$, \cref{prop:small-sets} bounds the factor of a lower bound $c\,\eta\le\Delta$: if
$0<\rho<1$ and $\abs b\ge\max\bigl(8,2/\sqrt{1-\rho^2}\bigr)$, every $c\in\R$ with $c\,\eta\le\Delta$ for
all measurable $A\subseteq\R^2$, $u\in\R^2$ with $\abs u=1$ and $t\ge0$ with $\int_Ax\,\dd\gamma=t\,u$ and
$\gamma(\hs ub)=\gamma(A)$, where $\Delta$ and $\eta$ are taken with $H=\hs ub$, satisfies
$c\le2^{12}/(\rho(1+\abs b))$.

For sets symmetric about the origin the barycentre vanishes, and \cref{thm:robust} applies with every
unit vector.

\begin{corollary}\label{cor:symmetric}
Let $n\in\N$, $u\in\R^n$ with $\abs u=1$ and $H=\hs u0$, and let $A\subseteq\R^n$ be measurable with
$\gamma\bigl(\{x:-x\in A\}\symdiff A\bigr)=0$. Then $\int_Ax\,\dd\gamma(x)=0$ and
$\gamma(A\symdiff H)=1/2$. If moreover $0<\gamma(A)<1$, then for every $b\in\R$ with
$\gamma(\hs ub)=\gamma(A)$ and every $0<\rho<1$, the conclusions (i), (ii) and (iii) of
\cref{thm:robust} hold for $A$, $u$, $b$ and $\rho$. If $\gamma(A)=1/2$, then for every $0<\rho<1$,
\[
\Stab\rho A\le\frac14+\frac{\arcsin\rho}{2\pi}-2^{-20}\rho\sqrt{1-\rho}.
\]
\end{corollary}

\begin{proof}
The map $x\mapsto-x$ preserves $\gamma$ and maps $A$ to a set that agrees with $A$ up to a null set,
so $\int_Ax\,\dd\gamma=\int_A(-x)\,\dd\gamma$, which therefore vanishes. It maps $A\cap H$ onto
$\{x:-x\in A\}\cap\{x:\ip ux\le0\}$, and the hyperplane $\{x:\ip ux=0\}$ is a null set; hence
$\gamma(A\setminus H)=\gamma(A\cap H)$ and
$\gamma(A\symdiff H)=\gamma(A\setminus H)+\gamma(H)-\gamma(A\cap H)=\gamma(H)$, which is $1/2$ by
\cref{lem:sheppard}(e). With $t=0$ the hypothesis on the barycentre in \cref{thm:robust} holds, which
gives the second claim. If $\gamma(A)=1/2$, then $\gamma(H)=\gamma(A)$, and the bound with $2^{-18}$
after \cref{thm:robust}, with $a=1/2$, $b=0$, $\min(\rho,1)=\rho$ and $\gamma(A\symdiff H)=1/2$, gives
$2^{-20}\rho\sqrt{1-\rho}\le\Stab\rho H-\Stab\rho A$; finally
$\Stab\rho H=\frac14+\frac{\arcsin\rho}{2\pi}$ by \cref{lem:sheppard}(c).
\end{proof}

\subsection{Conjecture 6.9 of Mossel and Neeman}\label{sec:intro-mn}

Let $X,Y$ be standard normal real random variables with correlation $\rho$ and write
$J(x,y;\rho)=\Pr\bigl(X\le\Phiinv(x),Y\le\Phiinv(y)\bigr)$ \cite[p.~435]{MosselNeeman2015}, with $\Phiinv(0)=-\infty$ and
$\Phiinv(1)=+\infty$ in this definition. For jointly Gaussian vectors
$X,Y$ in $\R^n$ with $\mathbb EX_iY_j=\delta_{ij}\rho$, Mossel and Neeman conjecture that there is a
function $k(\rho,a)$ with $k(\rho,a)\sim\sqrt{1-\rho}$ as $\rho\to1$ and $k(\rho,a)\sim\rho$ as
$\rho\to0$ for each fixed $a\in(0,1)$, such that for every $a\in(0,1)$ and every $A\subseteq\R^n$ the
quotient of $J(a,a;\rho)-\mathbb E_\rho J(\ind A(X),\ind A(Y);\rho)$ by $k(\rho,a)$ is increasing in
$\rho$ \cite[Conjecture~6.9, p.~467]{MosselNeeman2015}. Here $J(a,a;\rho)$ is the probability that
two standard Gaussian vectors of correlation $\rho$ both lie in a half-space of measure $a$, and
$\mathbb E_\rho J(\ind A(X),\ind A(Y);\rho)$ is the corresponding probability for $A$. By
\cref{prop:borell}(b) and \cref{lem:ou-elementary}(c), for $0\le\rho<1$ the function $\Lam(\rho,a)$ of
\cref{lem:profile-calculus} is the noise stability of every half-space $\hs ub$ with $\abs u=1$ and
$\gamma(\hs ub)=a$, so $\Lam(\rho,a)-\Stab\rho A$ is the quantity of the conjecture.

For $u\in\R^n$ with $\abs u=1$ and $t>0$ let
\[
A_t=\bigl(\hs u0\setminus\hs ut\bigr)\cup\hs{-u}t=\{x:0\le\ip ux<t\}\cup\{x:\ip ux\le-t\}
\]
and $\Delta_\sigma(A_t)=\Stab\sigma{\hs u0}-\Stab\sigma{A_t}$, and in $\R^1$, with $\Hz$ and $\Abar t$ as
in \cref{thm:barycentre}, let $\Delta_\sigma(t)=\Stab\sigma\Hz-\Stab\sigma{\Abar t}$ for
$\sigma,t\in\R$.

\begin{theorem}\label{thm:counterexample}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $n\in\N$, $u\in\R^n$ with $\abs u=1$, $k\colon\R\to\R$ and $K\in\R$, and suppose that there
is $\delta>0$ with $k(r)>0$ for every $r\in(0,\delta)$ and that $k(r)\to0$ as $r\to0^+$. Then there are
$t\ge2$ and $r,\rho$ with $0<r<\rho<1$ such that
$K\cdot\bigl(\Delta_\rho(A_t)/k(\rho)\bigr)<\Delta_r(A_t)/k(r)$. In particular, there is $t\ge2$ such
that the function $\rho\mapsto\Delta_\rho(A_t)/k(\rho)$ is not nondecreasing on $(0,1)$.
\item Let $k\colon\R\to\R$ with $k(r)>0$ for all sufficiently small $r>0$ and $k(r)=O(r)$ as
$r\to0^+$, let $C\in\R$, and let $\rho\in(0,1)$ with $k(\rho)\ne0$. Then there is $T\in\R$ such that for
every $t\ge T$ there is $r_1>0$ with $C\Delta_\rho(t)/k(\rho)<\Delta_r(t)/k(r)$ for every $r\in(0,r_1)$.
\item Let $k\colon\R\to\R$ with $k(\rho)/\rho\to1$ as $\rho\to0^+$, and let $\delta>0$. Then there is
$T\in\R$ such that for every $t\ge T$ the function $\rho\mapsto\Delta_\rho(t)/k(\rho)$ is not
nondecreasing on $(0,\delta)$.
\item There is no pair $(k,K)$ of a function $k\colon\R\times\R\to\R$ and a number $K\in\R$ with the
following three properties: for every $a\in(0,1)$, $k(\rho,a)-\sqrt{1-\rho}=o\bigl(\sqrt{1-\rho}\bigr)$
as $\rho\to1^-$; for every $a\in(0,1)$, $k(\rho,a)-\rho=o(\rho)$ as $\rho\to0^+$; and for every
$a\in(0,1)$, every $m\in\N$, every measurable $A\subseteq\R^m$ with $\gamma_m(A)=a$ and all
$0<r<\rho<1$,
\[
\frac{\Lam(r,a)-\Stab rA}{k(r,a)}\le K\cdot\frac{\Lam(\rho,a)-\Stab\rho A}{k(\rho,a)} .
\]
In particular, there is no function $k$ with the first two properties such that for every
$a\in(0,1)$, every $m\in\N$ and every measurable $A\subseteq\R^m$ with $\gamma_m(A)=a$ the function
$\rho\mapsto\bigl(\Lam(\rho,a)-\Stab\rho A\bigr)/k(\rho,a)$ is nondecreasing on $(0,1)$.
\end{enumerate}
\end{theorem}

The parts are ordered by the assumption on $k$. Part (a) assumes only that $k$ is positive near $0$
and tends to $0$ there, and finds, for the sets $A_t$ of measure $1/2$, correlations $r<\rho$ with the
reversed inequality. Part (b) assumes $k(r)=O(r)$ and $k(\rho)\ne0$ and gives the inequality at every
fixed $\rho\in(0,1)$, for all large $t$ and then all small $r$, for the closed sets $\Abar t$. Part (c)
assumes $k(\rho)/\rho\to1$, and the failure can be placed where $k$ is positive: for every such $k$ and
every $\delta>0$ there is $\delta'$ with $0<\delta'\le\min(\delta,1)$ and $k(\rho)>0$ for every
$\rho\in(0,\delta')$, and there is $T\in\R$ such that for every $t\ge T$ the function
$\rho\mapsto\Delta_\rho(t)/k(\rho)$ is not nondecreasing on $(0,\delta')$.
For this one takes $\delta'=\min(\delta,1,r_0)$ with $r_0$ as in the proof of (c) and argues as there with
$\delta'$ in place of $\delta$. Since a function that is increasing
is nondecreasing, part (d) disproves the equal-measure version of Conjecture~6.9, with $\sim$ read as
asymptotic equivalence, even allowing a fixed multiplicative comparison constant $K$.
\Cref{thm:counterexample} is proved in \cref{sec:counterexample}.

\subsection{Comparison with earlier work}\label{sec:intro-new}

\paragraph{Two correlations.} \Cref{thm:comparison} compares $\Delta_r$ and $\Delta_\rho$ for every
measure, every half-space of that measure and all real $0\le r\le\rho<1$. Eldan remarks that
combining the two bounds of his Theorem~2, which have a logarithmic factor, constants depending on the
measure and the hypothesis $\varepsilon(A)<e^{-1/\rho}$, gives relations between the values of
$\Stab\rho A$ at different $\rho$, and writes out only a relation with the surface area
\cite[Remark~6, p.~5]{Eldan2015}. For balanced sets, that is, sets of measure $1/2$, Mossel and
Neeman state that $\Delta_{\cos(j\vartheta)}\le j\Delta_{\cos\vartheta}$ with $\vartheta=\arccos\rho$
for every positive integer $j$ \cite[Proposition~6.8, p.~466]{MosselNeeman2015}; their proof, by a
union bound along a Gaussian rotation \cite[p.~466]{MosselNeeman2015}, uses
$\arccos(\cos(j\vartheta))=j\vartheta$, that is, $0\le j\vartheta\le\pi$. In their proof of
Theorem~1.5, Mossel and Neeman apply Proposition~6.8 with a multiple $j\vartheta$ of the angle just
below $\pi/2$, so that $\cos(j\vartheta)$ is positive and small \cite[p.~467]{MosselNeeman2015}.
Bebel states the restriction $0\le j\vartheta\le\pi$ and proves the comparison under it, for
$-1<\rho<1$, in Lean, in the theorem \texttt{Gaussian.stability\_subadditivity} of the file
\path{Gaussian/Borell/Crossing.lean} of \cite{Bebel2026LeanPCPUG}, in the commit dated
19~December~2026; the union bound along a Gaussian rotation is also the proof of the subadditivity of
rotation sensitivity of Kindler and O'Donnell \cite[Theorem~2.4, p.~2]{KindlerODonnell2012}. On the
nonnegative-correlation part $0<j\vartheta\le\pi/2$ of this range the coefficient $j$ is smaller than
the factor $\sqrt2\sqrt{1-\cos(j\vartheta)}/\sqrt{1-\cos\vartheta}$ of \cref{thm:comparison}(b).
Indeed, this factor equals $\sqrt2\sin(j\vartheta/2)/\sin(\vartheta/2)$, and for
$x=j\vartheta/2\in(0,1]$ the bounds $\sin x>x-x^3/4\ge3x/4$ and $\sqrt2\ge4/3$ give
$\sqrt2\sin x>x\ge j\sin(\vartheta/2)$.
\Cref{prop:angle-multiple} proves this comparison for balanced sets,
$\Delta_{\cos(kg)}\le k\,\Delta_{\cos g}$ with $k\in\N$ and real $g$, for $0\le g$ and $kg\le\pi$ by the
rotation argument, and for $\cos(kg)\le0\le\cos g$ by Borell's inequality at the correlation $\cos g$
and its form for negative correlations at $\cos(kg)$. The deficits of the sign-product sets $\Pim m=\{x\in\R^m:\prod_{i<m}x_i\ge0\}$
follow from the independence of the coordinates and \cref{lem:sheppard}(c); with them
\cref{prop:angle-multiple} gives an explicit set in $\R^3$ for which the comparison fails at $k=4$,
and shows that for every positive $k$ divisible by $4$ the quotient
$\Delta_{\cos(kg)}/(k\,\Delta_{\cos g})$ is unbounded over balanced sets and angles $g\in(0,\pi/2)$; in
particular the statement without the restriction is false (\cref{cor:angle-unrestricted}).
\Cref{thm:comparison} removes the balance condition and the restriction to integer multiples of an
angle; it does not cover the negative correlations of that range. It has the normalisation
$\sqrt{1-\sigma}$ and the factor $\sqrt{1+\rho-2r}$ and is not the monotonicity of Mossel and Neeman's
Conjecture~6.9, whose equal-measure version fails by \cref{thm:counterexample}. For $n=1$ and $u=e_0$,
\cref{prop:near-one} gives an integral formula for $\Delta_\rho(A_t)$ and the expansion of
$\Delta_{1-w}(A_t)/\sqrt w$ to first order in $w$, with a remainder of order $w^2$, and shows that $\rho\mapsto\Delta_\rho(A_t)/\sqrt{1-\rho}$
is strictly decreasing on an interval $[1-w_0,1)$ when $0<t<1$ and strictly increasing on an interval
$[1-w_1,1)$ when $t\ge1$.

\paragraph{The bound by $\eta$.} Eldan measures the distance of $A$ from the half-space
$H(A)=\{x:\ip x{v(A)}\ge\alpha\}$ of the same measure, where $v(A)=\int_Ax\,\dd\gamma$ (or a fixed unit
vector if this integral vanishes), by
$\varepsilon(A)=\abs{\int_{H(A)}x\,\dd\gamma}^2-\abs{\int_Ax\,\dd\gamma}^2$
\cite[(1)--(3) and p.~4]{Eldan2015}. For $0<\rho<1$, $0<\gamma(A)<1$ and $\varepsilon(A)<e^{-1/\rho}$ he
proves
\[
c_{\gamma(A)}\,\varepsilon(A)\abs{\log\varepsilon(A)}^{-1}\sqrt{1-\rho}\le
\Stab\rho{H(A)}-\Stab\rho A\le\frac{C_{\gamma(A)}}{\sqrt{1-\rho}}\,\varepsilon(A)
\]
with constants depending on $\gamma(A)$ \cite[Theorem~2, p.~4]{Eldan2015}, and, for
$\delta(A)=\gamma(A\symdiff H(A))<e^{-1/\rho}$, the bound
$c_{\gamma(A)}\delta(A)^2\abs{\log\delta(A)}^{-1}\sqrt{1-\rho}\le\Stab\rho{H(A)}-\Stab\rho A$
\cite[Corollary~4, p.~5]{Eldan2015}. In these bounds the expressions $x\abs{\log x}^{-1}$ and
$x^2\abs{\log x}^{-1}$ are extended by continuity at zero. He then replaces $\varepsilon(A)$ by a
quantity $\tilde\varepsilon_\rho(A)$ that depends only on the marginal of $A$ in the direction of
$v(A)$ and conjectures that, under the same hypotheses $\varepsilon(A)<e^{-1/\rho}$ and
$0<\gamma(A)<1$, $C_{\gamma(A)}\tilde\varepsilon_\rho(A)\ge\Stab\rho{H(A)}-\Stab\rho A\ge
c_{\gamma(A)}\tilde\varepsilon_\rho(A)(1-\rho)$ \cite[Conjecture~7, p.~7]{Eldan2015}. Eldan defines
$\tilde\varepsilon_\rho(A)$ with reference to his (130) \cite[p.~7]{Eldan2015}; he proves
$\Stab\rho{H(A)}-\Stab\rho A\le2I$ for $I=\int(\ind{H(A)}-\ind A)\,\T\rho\ind{H(A)}\,\dd\gamma$ and
writes $I$ as an integral over the marginals in (130) \cite[(129) and (130), pp.~42--43]{Eldan2015},
and by that computation $\tilde\varepsilon_\rho(A)$ is $\eta_\rho$ for $H=H(A)$. The upper bound
$\Delta\le2\eta$ of \cref{thm:robust}(ii) is therefore Eldan's. Heilman states the conjecture without
the hypothesis $\varepsilon(A)<e^{-1/\rho}$, as $c(a)\eta(1-\rho)\le\Delta\le c'(a)\eta$ (his $\delta$ is $\Delta$ here) for sets of
measure $a$ together with $\eta\ge0$ and $\eta=0$ only for a half-space, and observes that by Eldan's
(129) and (130) only the lower bound remains \cite[Conjecture~1.5, p.~4]{Heilman2021}. Under the
hypothesis $\abs{\int_Ax\,\dd\gamma}\ge z_0>0$ he proves the lower bound with a factor depending on
$z_0$ that vanishes as $\rho\to0$ and is of higher order in $1-\rho$, and for $\gamma(A)\ne1/2$ only with
$\T\beta\ind H$, $\beta<\rho$, in place of $\T\rho\ind H$ in $\eta$; for $\gamma(A)=1/2$ he states
$10^{-9}\rho^2z_0^2(1-\rho^2)^2\eta_\rho\le\Delta\le2\eta_\rho$ \cite[Theorem~1.6, p.~5]{Heilman2021}.

\Cref{thm:robust}(i) bounds $\Delta$ from below by $\eta$ with the explicit constant
$2^{-20}\min(a,1-a)(1+\abs b)^{-1}$, without a logarithmic factor and without a smallness hypothesis.
Together with Eldan's upper bound, \cref{thm:robust} gives the two-sided estimate of Eldan's
Conjecture~7 without the hypothesis $\varepsilon(A)<e^{-1/\rho}$, with
$c_{\gamma(A)}=2^{-20}\min(a,1-a)(1+\abs b)^{-1}$ and $C_{\gamma(A)}=2$; for $\int_Ax\,\dd\gamma=0$ the
hypothesis on the barycentre holds with $t=0$ for every unit vector $u$. For nonzero barycentre,
\cref{thm:robust} and the equality statement after it prove Heilman's Conjecture~1.5, including its equality assertion modulo null sets. For zero barycentre they
establish the natural extension with an arbitrary choice of unit normal.

\paragraph{The bound by the squared distance.} \Cref{thm:robust}(iii) bounds $\Delta$ from below by
$2^{-20}\sqrt{1-\rho}\min(\rho,(1+\abs b)^{-2})\gamma(A\symdiff H)^2$. Since $H$ is the half-space
$H(A)$ of Eldan when $\int_Ax\,\dd\gamma\ne0$, (iii) gives the inequality of his Corollary~4 without the
logarithmic factor and without the hypothesis $\gamma(A\symdiff H)<e^{-1/\rho}$, with the factor
$2^{-20}\min(\rho,(1+\abs b)^{-2})$, which depends on $\rho$, in place of $c_{\gamma(A)}$. The exponent $2$
is Eldan's, who shows by an example of measure $1/2$ that it cannot be improved
\cite[Section~1.1, p.~7]{Eldan2015}.

Mossel and Neeman's functional form of Borell's inequality states that
$\mathbb E_\rho J(f(X),g(Y);\rho)\le J(\mathbb Ef,\mathbb Eg;\rho)$ for measurable
$f,g\colon\R^n\to[0,1]$, with $J$ and the vectors $X,Y$ as in \cref{sec:intro-mn}
\cite[Theorem~1.2, p.~435]{MosselNeeman2015}; write $\delta_J(f,g)$ for its deficit. For nontrivial
means and positive functional deficit they obtain, for $0<\rho<1$ and measurable
$f,g\colon\R^n\to[0,1]$, a common slope vector $v\in\R^n$ and separate translates $w,w'\in\R^n$ with
\[
\mathbb E\abs{f(X)-\Phi(\ip v{X-w})}\le C(\rho)\,m^{-C(\rho)}\,\delta_J(f,g)^{(1-\rho)(1-\rho^2)/(4(1+3\rho))},
\qquad m=\mathbb Ef(1-\mathbb Ef)\,\mathbb Eg(1-\mathbb Eg),
\]
and likewise for $g$ with $w'$ in place of $w$ \cite[Theorem~1.4, p.~437]{MosselNeeman2015}; for
$f=g=\ind A$ the deficit $\delta_J$ is $\Delta_\rho$ and $m=\gamma(A)^2(1-\gamma(A))^2$. For $f$ of mean
$1/2$ and $\rho$ close to $1$ they bound the $L^1$ distance from $f$ to some $\Phi(\ip v\cdot)$ with $v\in\R^n$ by
$C(\epsilon)\bigl(\delta_J(f,f)/\sqrt{1-\rho}\bigr)^{1/4-\epsilon}$ \cite[Theorem~1.5, p.~438]{MosselNeeman2015}. For the deficit
$\delta_2(f)=J(\mathbb Ef,\mathbb Ef;\rho)-\mathbb E_\rho f(X)f(Y)$ of the inequality
$\mathbb E_\rho f(X)f(Y)\le J(\mathbb Ef,\mathbb Ef;\rho)$ \cite[(1.4), p.~439]{MosselNeeman2015}, which
coincides with $\delta_J(f,f)$ for indicators, and for $f$ of mean $1/2$ and every $0<\rho<1$, they bound
the $L^1$ distance from $f$ to the indicator of some half-space by $C(\rho)\delta_2(f)^c$ with an
unspecified universal constant $c>0$ and an unspecified $C(\rho)$
\cite[Corollary~1.9, p.~439]{MosselNeeman2015}.

Lu proves, for fixed $0<r<1$ and functions $0\le f\le1$ on $\R^n$ of mean $0<a\le1/2$, the bounds
$c_rD(f)^2\le\Delta_r(f)/\Lam(r,a)\le C_rD(f)^{1/(1+r)}$ with constants depending only on $r$, where $\Delta_r(f)$
is the deficit of $f$, $\Lam(r,a)$ is the noise stability of a half-space of measure $a$, and $D(f)$ is the
infimum of the $L^1$ distances from $f$ to the indicators of half-spaces of measure $a$, divided by $a$
\cite[Theorem~15.1, p.~39]{Lu2026}. For $f=\ind A$ with $\gamma(A)\le1/2$ this reads
$\Delta_r\ge c_r\Stab rH\gamma(A)^{-2}\inf_{H'}\gamma(A\symdiff H')^2$, the infimum over half-spaces $H'$
of measure $\gamma(A)$. Lu observes, for sets of a fixed measure in dimension one, that exchanging two
adjacent strips of equal small measure across the threshold shows that the exponent $2$ in his
Theorem~15.1 cannot be lowered \cite[p.~43]{Lu2026}; \cref{prop:layers} uses such an exchange of thin
layers for the constant $2$ of \cref{thm:robust}(ii). Van Rijn proves, for every $k\ge2$, that the
deficit of a balanced measurable $k$-cell partition of $\R^d$, $d\ge k-1$, relative to the partition of a
centred regular simplex is at least $c_k\rho$ times the square of its distance to the orbit of that
partition, for $0<\rho\le\rho_k$, with constants $c_k$ and $\rho_k$ that are not evaluated
\cite[Theorem~1.1, p.~1, and p.~2]{vanRijn2026}; for $k=2$ the simplex partition consists of two
complementary half-spaces through the origin, and the theorem concerns sets of measure $1/2$ and the
half-spaces through the origin. Buhai, Ghoshal, Huang, Kothari, Lee, Makarychev and Makarychev prove,
for fixed $0<t<1$ and functions $F\colon\R^R\to[0,1]$ whose mean lies in a fixed closed subinterval of
$(0,1)$, that a deficit $\Delta\le\delta_0$ gives a threshold function $L$ in the direction of the
first-order Hermite coefficients of $F$ with $\lVert F-L\rVert_1\le C\sqrt\Delta$, with constants
depending on $t$ and the interval
\cite[Lemma~7.4, p.~46, and Appendix~D.1, pp.~59--67]{Buhai2026MaxCut}.

Our estimate controls the half-space selected by the barycentre, with the explicit absolute constant
$2^{-20}$ and an explicit dependence on the measure and on the correlation for every $\rho\in(0,1)$,
whose orders in the correlation are optimal at every fixed measure by the discussion after
\cref{thm:sharp}, and in one statement with the two-sided estimate by $\eta$ at the same correlation.
Lu's estimate controls the distance to the optimal half-space, for $\gamma(A)\le1/2$ and for
$[0,1]$-valued functions, with the coefficient $c_\rho\Stab\rho H\gamma(A)^{-2}$ in place of
$2^{-20}\sqrt{1-\rho}\min(\rho,(1+\abs b)^{-2})$.

\paragraph{The bound by the barycentre deficit.} \Cref{thm:barycentre} bounds $\Delta_\rho$ from below
by $\varepsilon(A)$ with the factor
$2^{-18}e^{-\abs b}(1+\abs b)^{-3}\sqrt{1-\rho}\,\min\bigl(\rho,\lfac{\varepsilon(A)}\bigr)$, for every
measure, every half-space of that measure and every $\rho\in[0,1)$. The lower bound of Eldan's
Theorem~2 has the factor $c_{\gamma(A)}\abs{\log\varepsilon(A)}^{-1}\sqrt{1-\rho}$ with a constant
depending on $\gamma(A)$, under the hypothesis $\varepsilon(A)<e^{-1/\rho}$. \Cref{thm:barycentre} has
the power $-1/2$ of the logarithm, which cannot be improved at any fixed $0<\rho<1$, no hypothesis on
the size of $\varepsilon(A)$, and an explicit dependence on $\rho$ and on $b$. Under the hypotheses of
\cref{thm:barycentre} with $0<\rho<1$ and $0<\varepsilon(A)<e^{-1/\rho}$ it gives
\[
2^{-19}e^{-\abs b}(1+\abs b)^{-3}\sqrt{1-\rho}\,\varepsilon(A)\abs{\log\varepsilon(A)}^{-1}\le\Delta_\rho .
\]
Van Rijn shows for balanced partitions into $k\ge2$ cells that at a fixed correlation $\rho\in(0,1)$
there is no $c(\rho)>0$ such that the deficit is at least $c(\rho)\rho$ times the first-moment deficit of
the partition, even in arbitrarily small neighbourhoods of the simplex partition of $\R^{k-1}$
\cite[Proposition~7.1, p.~9]{vanRijn2026}.

\paragraph{What is new.} Our principal contributions are a comparison valid at all nonnegative
correlations and all Gaussian measures (\cref{thm:comparison}), a uniform two-sided marginal estimate
resolving Eldan's Conjecture~7 (\cref{thm:robust}(i),(ii)), and a lower bound by the barycentre deficit
whose logarithmic loss has the optimal power $-1/2$ (\cref{thm:barycentre}). We give explicit correlation
dependence for the bound by $\gamma(A\symdiff H)^2$ with $H$ in the direction of the barycentre (\cref{thm:robust}(iii)), identify sharp correlation orders
by perturbation (\cref{thm:sharp}), and exhibit limitations of comparisons suggested by Mossel and
Neeman (\cref{thm:counterexample} and \cref{prop:angle-multiple}(iii),(iv)). The upper marginal
estimate is due to Eldan. The fixed-correlation quadratic estimate and the marginal estimate at small
correlation for balanced sets have the predecessors discussed above and at
\cref{prop:small-correlation}.

\subsection{Outline of the proof}\label{sec:intro-outline}

\paragraph{Interpolation and the comparison of deficits.} For measurable $A$, $u_s=\T s\ind A$ and
$0\le s\le\sqrt\rho$ put $\alpha(s)=(\rho-s^2)/(1-s^2)$, so that $s^2+(1-s^2)\alpha(s)=\rho$, and recall
that $u_s(y)=\gamma\bigl(\{w:sy+\sqrt{1-s^2}\,w\in A\}\bigr)$ (\cref{lem:slice}(a)). Replacing this set of
measure $u_s(y)$ by a half-space of the same measure, at the correlation $\alpha(s)$, gives the function
$\Jint\rho A(s)=\int\Lam(\alpha(s),u_s)\,\dd\gamma$ of \cref{def:interpolation}. It runs from
$\Lam(\rho,\gamma(A))$ at $s=0$ to $\Stab\rho A$ at $s=\sqrt\rho$, and if $0<\gamma(A)<1$ and $0<\rho<1$, then for $0<s<\sqrt\rho$ its derivative
is $-2s\sqrt{1-\rho}\int\Iint\rho(s,\cdot)\,\dd\gamma$ with an integrand $\Iint\rho(s,\cdot)\ge0$ that
vanishes for half-spaces (\cref{prop:interpolation-derivative}); this gives Borell's inequality
(\cref{prop:borell}). For $0<s\le\sqrt r$, $r\le\rho<1$ and $0<\gamma(A)<1$, the two integrands
$\Iint r(s,\cdot)$ and $\Iint\rho(s,\cdot)$ contain the same nonnegative gradient-defect factor and
differ only through the factors $\varphi(\ell_\sigma(s)\Phiinv(u_s))$ and $(1+\sigma-2s^2)^{-1/2}$, and
\cref{lem:integrand-comparison}(c) gives $\Iint r(s,y)\sqrt{1-r}/\sqrt{1+\rho-2r}\le\Iint\rho(s,y)$.
Integrating and applying the mean value theorem to $\Jint\rho A/\sqrt{1-\rho}-\Jint rA/\sqrt{1+\rho-2r}$
on $[0,\sqrt r]$, together with the monotonicity of $\Jint\rho A$ on $[\sqrt r,\sqrt\rho]$, proves
\cref{thm:comparison} in \cref{sec:comparison}. Mossel and Neeman interpolate their functional $J$
along the Ornstein--Uhlenbeck semigroup \cite[(1.8), p.~443]{MosselNeeman2015} and compute the
derivative \cite[Lemma~2.2, p.~445]{MosselNeeman2015}; here the two arguments of the profile coincide
and its correlation varies with the smoothing parameter. Eldan writes the noise stability through a
martingale whose quadratic variation is governed by the squared first moment of the conditioned set
\cite[(10), pp.~8--9]{Eldan2015}.

\paragraph{The small-correlation argument.} Replacing $A$, $u$, $b$ by $A^{\mathrm c}$, $-u$, $-b$
leaves $\Delta_\rho$, $\eta_\rho$ and $\gamma(A\symdiff H)$ unchanged, so for \cref{thm:robust} we may
assume $b\ge0$. Let $f=\ind H-\ind A$, let $\Dtr=\int_{A\symdiff H}\min(\abs{\ip ux-b},8(1+b))\,\dd\gamma$
be the truncated first moment and $d=\gamma(A\symdiff H)$, and write $M=\varphi(b)-t$ for the first-moment
loss, so that $\varepsilon=M(\varphi(b)+t)$ and $M=\int\abs f\,\abs{\ip ux-b}\,\dd\gamma$
\eqref{eq:first-moment-loss}. We control $d^2$ and $M^2$ by multiples of $\varphi(b)\Dtr$
(\cref{lem:first-moment}), and $\eta_r$ from both sides by $\Dtr$: on the window $\abs{\ip ux-b}<8(1+b)$
the increment of $\T r\ind H$ across the boundary of $H$ is comparable to $r\varphi(b)\abs{\ip ux-b}$
(\cref{lem:increment-small}), while the Gaussian tail beyond the window contributes to the first moment
only a negligible amount. By the polarisation identity $\Delta_r=2\eta_r-\int f\,\T rf\,\dd\gamma$
(\cref{lem:bilinear}(c)), a lower bound for $\Delta_r$ at small $r$ follows from
$\int f\,\T rf\,\dd\gamma\le\frac32\eta_r$. At the fixed correlation $\sigb=(4(1+b)^2)^{-1}$,
\cref{prop:fixed-correlation} bounds $\int f\,\T{\sigb}f\,\dd\gamma$ by a multiple of
$\sigb\varphi(b)\Dtr$; it splits $f$ into a far part, controlled through the measures of its pieces, and
a near part, controlled by Borell's inequality for an auxiliary set. The barycentre hypothesis fixes the
component of $f$ along linear functions, with coefficient $M$, and the affine spectral estimate
(\cref{prop:spectral-gap}) transports the bound at $\sigb$ down to $r\le\rb=2^{-12}(1+b)^{-2}=2^{-10}\sigb$
with a factor small enough for the quadratic form to fall below $\frac32\eta_r$. This gives the bounds
for $0<\rho\le\rb$ (\cref{prop:small-correlation}), and \cref{thm:comparison}(b) carries them to every
$\rho\in(\rb,1)$ (\cref{sec:robust-proof}), which is where the factors $\sqrt{1-\rho}$ and
$(1+\abs b)^{-2}$ enter. The argument shares its plan with Lu's proof of his Theorem~15.1
\cite[Section~15.4, pp.~42--43]{Lu2026}: the discrepancy is split into a part near the boundary of the
half-space and a far part, the first transverse modes are removed by the choice of direction, and the
remaining modes are controlled spectrally.

For \cref{thm:barycentre}, \cref{lem:truncated-moment} bounds $\eta_r$ from below by the first moment of
$\abs f$ truncated at a free level $R$. At the level $R=b+\sqrt{2\log(e/\varepsilon)}$ the Gaussian
density used to bound the omitted first moment is $\varphi(0)\varepsilon/e$, so the truncation loses at
most half of $M$, and \cref{prop:small-correlation} gives the bound for $r\le\rb$;
\cref{thm:comparison}(b) carries it to every $\rho<1$, which produces the factor $\sqrt{1-\rho}$,
complements treat $b<0$, and a rotation of $H$ to the direction of $\int_Ax\,\dd\gamma$ removes the
hypothesis on that direction. Near correlation zero, \cref{lem:first-order} gives
$\abs{\Delta_r-r\varepsilon(A)}\le r^2(a-a^2)$, $a=\gamma(A)$, from the spectral gap. For $\Abar t$ the
deficit at every correlation in $[0,1)$ is at most $4\Nor((t,\infty))\le4\varphi(t)/t$, while
$\varepsilon(t)\ge\varphi(t)$ for $t\ge2$ (\cref{lem:tail-family}); comparing the two scales, first $t$
large and then $r$ small, gives \cref{thm:counterexample}(b),(c). Parts (a) and (d) compare the lower
estimate of \cref{lem:tail-family} at the correlation $r=1/t$ with the bound
$\Delta_\rho\le2\gamma(A_t\symdiff\hs u0)$.

\paragraph{The geometric examples.} \Cref{sec:sharpness} moves the boundary of
$H=\hs{e_0}b\subseteq\R^2$ by $\varepsilon(x_1^2-1)+c(\varepsilon)$; the second Hermite polynomial is
orthogonal to $1$ and $x_1$, so the measure moves at order $\varepsilon^2$ only, the symmetry $x_1\mapsto-x_1$ keeps the barycentre
on $\R e_0$, and the strict monotonicity and continuity of the measure in $c$ give the centring
(\cref{prop:shift}). Conditioning on the transverse coordinates expresses the stability through
bivariate orthant probabilities (\cref{lem:orthant}) and the remaining quantities through
one-dimensional normal integrals; the second variation of an epigraph (\cref{lem:expansions}) gives
$\eta$, $\Delta$ and $\gamma(A_\varepsilon\symdiff H)$ to leading order and the limits of
\cref{thm:sharp}. For \cref{prop:layers} a small mass of $H$ is moved from just above $b$ to just
below; the measure condition turns $\T\rho(\ind H-\ind A)$ into a second difference that is quadratic
in the widths, while $\eta$ is of the order of the squared widths. \Cref{sec:smallsets} treats $b\ge8$,
and complements treat $b\le-8$; the section takes the union of two orthogonal half-planes and the direction $u$
of its barycentre, so that the hypothesis on the barycentre holds; the set contains a half-plane of
measure $\Phibar(b)(1-1/b)$, which bounds $\Delta$ by an increment of $\Lam(\rho,\cdot)$, and a slab of
it far below the hyperplane $\{\ip ux=b\}$ bounds $\eta$ from below (\cref{prop:small-large-b}).
\Cref{sec:limits} writes $\Stab\sigma{A_t}$ for $A_t\subseteq\R^1$ through orthant functions and, by the
orthant derivative $\partial_\sigma\Orth(\sigma,p,q)=\phitwo(p,q;\sigma)$ (\cref{lem:orthant}(c)), as an
integral whose kernel is expanded near $\sigma=1$ (\cref{prop:ray-expansion}); the sign of the
derivative of the kernel gives the monotonicity near $\sigma=1$ in \cref{prop:near-one}, and a numerical bound at $t=7/10$ gives
\cref{prop:near-one}(d). For \cref{prop:angle-multiple}, points of the Gaussian circle at angle $g$ are
$\cos g$-correlated, which gives a union bound for every set; for balanced half-spaces it is an
equality while $kg\le\pi$, and the deficits of $\Pim m$ are explicit because $\T\sigma$ factorises
(\cref{lem:sign-product}).

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batches \href{https://github.com/clareLab/math/tree/\rev/batches/B0070}{\texttt{B0070}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}),
\href{https://github.com/clareLab/math/tree/\revb/batches/B0130}{\texttt{B0130}} (commit
\href{https://github.com/clareLab/math/tree/\revb}{\texttt{\StrLeft{\revb}{8}}}) and
\href{https://github.com/clareLab/math/tree/\revc/batches/B0129}{\texttt{B0129}} (commit
\href{https://github.com/clareLab/math/tree/\revc}{\texttt{\StrLeft{\revc}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where \cref{thm:comparison}(b) and
\cref{thm:robust} are the results \texttt{R0149} and \texttt{R0150}, \cref{thm:counterexample}(b),(c)
together with the facts on $\Abar t$ in \cref{lem:tail-family}(a),(e) at correlations $0\le\rho<1$, \cref{thm:comparison}(a) and \cref{thm:barycentre} are the
results \texttt{R0318}, \texttt{R0319} and \texttt{R0320}, and \cref{prop:near-one}, \cref{thm:sharp},
\cref{prop:layers}(b), \cref{prop:small-sets} and \cref{prop:angle-multiple} are the results
\texttt{R0313} to \texttt{R0317}, and in the Lake projects
\href{https://github.com/yifen9/math/tree/main/papers/P0016/lean}{\texttt{papers/P0016/lean}},
\href{https://github.com/yifen9/math/tree/main/papers/P0016/lean-barycentre}{\texttt{papers/P0016/lean-barycentre}} and
\href{https://github.com/yifen9/math/tree/main/papers/P0016/lean-sharp}{\texttt{papers/P0016/lean-sharp}}
of \cite{li2026math}, which restate these results and prove the other statements of this section and
the remaining parts of some statements of the later sections.
\Cref{app:lean} lists the declarations of every numbered statement.

\section{Notation and definitions}\label{sec:defs}

This section fixes the notation of the paper and of the main theorems: the normal
distribution, the standard Gaussian measure, the Ornstein--Uhlenbeck operator, noise stability,
half-spaces and the deficits $\Delta$ and $\eta$, together with the notation of the proof of
\cref{thm:robust}. The remaining definitions are given where they are first used. The conventions
for division by zero, square roots of negative numbers and non-integrable functions, under which
some statements are read outside their usual ranges, are listed in \cref{app:lean}.

\subsection{Conventions}\label{sec:conventions}

The natural numbers $\N$ contain $0$. For $n\in\N$, $\R^n$ is the space of functions
$\{0,\dots,n-1\}\to\R$ with the inner product $\ip xy=\sum_{i<n}x_iy_i$, the norm
$\abs x=\ip xx^{1/2}$ and the standard basis $e_0,\dots,e_{n-1}$. Logarithms are natural.
Measurability refers to the Borel $\sigma$-algebra. For a set $A$, $\ind A$ is its indicator
function, $A^{\mathrm c}$ its complement, and $A\symdiff B=(A\setminus B)\cup(B\setminus A)$.

\subsection{The Gaussian measure and noise stability}\label{sec:defs-gaussian}

For $t,z\in\R$ put $\varphi(t)=e^{-t^2/2}/\sqrt{2\pi}$, $\Phi(z)=\int_{(-\infty,z]}\varphi(t)\,\dd t$
and $\Phibar(z)=1-\Phi(z)$. The function $\Phi$ is continuous and strictly increasing, with limits
$0$ at $-\infty$ and $1$ at $+\infty$, so for $q\in(0,1)$ there is a real number $z$ with
$\Phi(z)=q$ by the intermediate value theorem, and it is unique as $\Phi$ is strictly increasing; we write $\Phiinv(q)=z$, and $\Phiinv(q)=0$ for
$q\notin(0,1)$. For $a\in(0,1)$ we write $\Iso(a)=\varphi\bigl(\Phiinv(a)\bigr)$. We write $\Nor$ for the
measure on $\R$ with density $\varphi$ with respect to Lebesgue measure; its distribution function is
$\Phi$. For $n\in\N$, the standard Gaussian measure $\gamma=\gamma_n$ on $\R^n$ is the image of
$\Nor^{\otimes n}$ under $x\mapsto\sum_{i<n}x_if_i$ for an orthonormal basis $(f_i)_{i<n}$ of $\R^n$;
it does not depend on the basis, and it is the measure with density
$\gdens n(x)=\bigl(\sqrt{2\pi}\bigr)^{-n}e^{-\abs x^2/2}$ with respect to Lebesgue measure.

\begin{definition}\label{def:ou}
Let $n\in\N$ and $\gamma=\gamma_n$. For $\rho\in\R$, $f\colon\R^n\to\R$, $x\in\R^n$ and
$A\subseteq\R^n$, the Ornstein--Uhlenbeck operator and the noise stability of $A$ at correlation
$\rho$ are
\[
\T\rho f(x)=\int f\bigl(\rho x+\sqrt{1-\rho^2}\,y\bigr)\,\dd\gamma(y),\qquad
\Stab\rho A=\int\ind A\,\T\rho\ind A\,\dd\gamma .
\]
For $u\in\R^n$ and $b\in\R$, $\hs ub=\{x\in\R^n:\ip ux\ge b\}$.
\end{definition}

\begin{definition}\label{def:deficits}
Let $n\in\N$, $A\subseteq\R^n$, $u\in\R^n$, $b\in\R$ and $H=\hs ub$. For $\sigma\in\R$, the
deficit of $A$ at correlation $\sigma$ is $\Delta_\sigma=\Stab\sigma H-\Stab\sigma A$, and
$\eta_\sigma=\int(\ind H-\ind A)\,\T\sigma\ind H\,\dd\gamma$. For fixed $\rho$ we write
$\Delta=\Delta_\rho$ and $\eta=\eta_\rho$; both depend on $A$, $u$ and $b$, which are clear from the
context.
\end{definition}

\subsection{Notation for the robust inequality}\label{sec:defs-robust}

Let $n\in\N$, let $A\subseteq\R^n$ be measurable, $u\in\R^n$ with $\abs u=1$, $b\in\R$ and
$H=\hs ub$. We write $\theta(x)=\ip ux$ for $x\in\R^n$, $f=\ind H-\ind A$, $p=\Phibar(b)$,
$\eta_r$ and $\Delta_r$ as in \cref{def:deficits}, and, for $r\in\R$,
$L_r(s)=\Phi\bigl((rs-b)/\sqrt{1-r^2}\bigr)$ for $s\in\R$. The following three quantities are used
only for $b\ge0$, which is the case to which the proof of \cref{thm:robust} is reduced by passing
to complements (\cref{sec:robust}). For $b\ge0$ put $B=1+b$ and
\[
\Dtr=\int\abs f\,\min\bigl(\abs{\theta-b},8B\bigr)\,\dd\gamma,\qquad
\sigb=\bigl(4B^2\bigr)^{-1},\qquad
\rb=2^{-12}B^{-2}.
\]

\section{The Gaussian measure and the Ornstein--Uhlenbeck operator}\label{sec:ou}

This section collects the properties of the Gaussian measure and of the operators $\T\rho$ that the
later sections use.

The first-moment bound of \cref{lem:bathtub} holds on every finite-dimensional real inner product space $E$ of dimension
$d$, with its Borel $\sigma$-algebra, whose standard Gaussian measure $\gamma_E$ is the image of
$\Nor^{\otimes d}$ under $x\mapsto\sum_{i<d}x_if_i$ for an orthonormal basis $(f_0,\dots,f_{d-1})$ of
$E$ (\cref{sec:defs-gaussian}); thus $\gamma_{\R^n}=\gamma_n$.

\subsection{First moments of sets of given measure}\label{sec:gaussian-bathtub}

\begin{lemma}\label{lem:bathtub}
Let $E$ be a finite-dimensional real inner product space.
\begin{enumerate}[label=(\alph*)]
\item For every $e\in E$ with $\abs e=1$ and every $c\in\R$,
\[
\int\max\bigl(\ip ew-c,0\bigr)\,\dd\gamma_E(w)=\varphi(c)-c\,\Phibar(c).
\]
\item For every measurable $B\subseteq E$ with $\gamma_E(B)\in(0,1)$ and every $e\in E$ with
$\abs e=1$,
\[
\int_B\ip ew\,\dd\gamma_E(w)\le\Iso\bigl(\gamma_E(B)\bigr).
\]
\item For every measurable $B\subseteq E$ with $\gamma_E(B)\in(0,1)$,
\[
\Bigl\lvert\int_Bw\,\dd\gamma_E(w)\Bigr\rvert\le\Iso\bigl(\gamma_E(B)\bigr).
\]
\end{enumerate}
\end{lemma}

The inequality of (c) is that of Eldan's Claim~12 \cite[(32), p.~14]{Eldan2015}.

\begin{proof}
(a) For $\abs e=1$ the image of $\gamma_E$ under $w\mapsto\ip ew$ is $\Nor$, so the left-hand side
is $\int_{(c,\infty)}(t-c)\varphi(t)\,\dd t$, which equals $\varphi(c)-c\,\Phibar(c)$ since
$\varphi'(t)=-t\varphi(t)$ and $\varphi(t)\to0$ as $t\to\infty$.

(b) The idea is the bathtub principle: compare $\ind B$ with the indicator of the half-space
$\{\ip ew\ge c\}$ of the same measure. Put $q=\gamma_E(B)$ and $c=\Phiinv(1-q)$, so that
$\Phibar(c)=q$. Since $\ind B(w)(\ip ew-c)\le\max(\ip ew-c,0)$ for every $w$ and both sides are
$\gamma_E$-integrable, linear functionals being $\gamma_E$-integrable, integration and (a) give
$\int_B\ip ew\,\dd\gamma_E(w)-cq\le\varphi(c)-cq$. Finally
$\varphi(c)=\Iso(1-q)=\Iso(q)$, as $\Phiinv(1-q)=-\Phiinv(q)$ and $\varphi$ is even.

(c) Put $y=\int_Bw\,\dd\gamma_E(w)$, which exists since the identity is
$x\mapsto\sum_{i<d}\ip{f_i}x\,f_i$ and linear functionals are integrable. If $y=0$ the claim holds
since $\varphi>0$; otherwise (b) with $e=\abs y^{-1}y$ gives
$\abs y=\int_B\ip ew\,\dd\gamma_E(w)\le\Iso(\gamma_E(B))$.
\end{proof}

\subsection{The Ornstein--Uhlenbeck operator}\label{sec:ou-elementary}

In this and the next subsection $n\in\N$ and $\gamma=\gamma_n$. A function $g\colon\R^n\to\R$ has linear
growth if it is measurable and there is a real $C$ with $\abs{g(x)}\le C(1+\abs x)$ for all
$x\in\R^n$; we write $\LG$ for the set of these functions. For a function $h\colon\R^n\to\R$ and
$\tau\in\R$ we write $\chi_h(\tau)=\int h\,\T\tau h\,\dd\gamma$. For $s\in\R$ and $x,z\in\R^n$, the
Mehler kernel is
\[
\Kmeh s(x,z)=\Bigl(\bigl(\sqrt{1-s^2}\bigr)^{n}\Bigr)^{-1}
\exp\Bigl(\frac{2s\ip xz-s^2(\abs x^2+\abs z^2)}{2(1-s^2)}\Bigr).
\]
The next lemma collects the Mehler formula, the standard identities for the operators $\T\rho$ on
$\LG$ and the formula for $\T s\ind H$ on a half-space $H$; these facts are standard.

\begin{lemma}\label{lem:ou-elementary}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $s\in(-1,1)$ and $x\in\R^n$. For every $z\in\R^n$, $\Kmeh s(x,z)>0$,
\[
\Kmeh s(x,z)=\Bigl(\bigl(\sqrt{1-s^2}\bigr)^n\Bigr)^{-1}
\exp\Bigl(\frac{\abs z^2}2-\frac{\abs{z-sx}^2}{2(1-s^2)}\Bigr),\qquad
\gdens n(z)\,\Kmeh s(x,z)=\Bigl(\bigl(\sqrt{1-s^2}\bigr)^n\Bigr)^{-1}\,
\gdens n\Bigl(\frac{z-sx}{\sqrt{1-s^2}}\Bigr).
\]
For every real normed space $V$ and every function $g\colon\R^n\to V$ (Bochner integrals),
\[
\int g\bigl(sx+\sqrt{1-s^2}\,w\bigr)\,\dd\gamma(w)=\int\Kmeh s(x,z)\,g(z)\,\dd\gamma(z);
\]
in particular $\T sg(x)=\int g(z)\Kmeh s(x,z)\,\dd\gamma(z)$ for every $g\colon\R^n\to\R$, and
$\T s\ind A(x)=\int\ind A(z)\Kmeh s(x,z)\,\dd\gamma(z)$ for every $A\subseteq\R^n$. For every
$k\in\N$ and every $\beta\in\R$, the function $z\mapsto(1+\abs z)^ke^{\beta\abs z}$ is
$\gamma$-integrable, and for every $R\in\R$ with $\abs x\le R$ and every $z\in\R^n$,
$\Kmeh s(x,z)\le\bigl((\sqrt{1-s^2})^n\bigr)^{-1}\exp\bigl(R\abs z/(1-s^2)\bigr)$.
\item The following hold.
\begin{enumerate}[label=(\roman*)]
\item For every $k\in\N$, the function $x\mapsto(1+\abs x)^k$ is $\gamma$-integrable and
$(x,y)\mapsto(1+\abs x)^k(1+\abs y)^k$ is $\gamma\otimes\gamma$-integrable. If $f,g\in\LG$, then $f$
and $fg$ are $\gamma$-integrable. The class $\LG$ contains: $\ind B$ for every measurable
$B\subseteq\R^n$; $x\mapsto\ip vx$ for every $v\in\R^n$; every constant function; every measurable
$g$ with $\abs{g(x)}\le C$ for all $x$, for some $C\in\R$; $x\mapsto\abs{\ip ux-b}$ for all
$u\in\R^n$ and $b\in\R$; $x\mapsto\bigl\lvert\Phi\bigl((r\ip ux-b)/c\bigr)-\Phi\bigl((rb-b)/c\bigr)\bigr\rvert$
for all $u\in\R^n$ and $r,b,c\in\R$; and $x\mapsto\abs{\ind B(x)-\ind A(x)}$ for all measurable
$A,B\subseteq\R^n$. If $f,g\in\LG$ and $c\in\R$, then $f+g$, $f-g$ and $cg$ belong to $\LG$, and for
all $a,c\in\R$ and $x\in\R^n$ the function $y\mapsto g(ax+cy)$ belongs to $\LG$ and is
$\gamma$-integrable.
\item Let $\rho,c\in\R$, $v,x\in\R^n$ and $g\colon\R^n\to\R$. If $g$ is measurable, then $\T\rho g$ is
measurable; in particular $\T\rho\ind A$ is measurable for every measurable $A\subseteq\R^n$. Further
$\T1g=g$, $\T0g(x)=\int g\,\dd\gamma$, $\T\rho c=c$ for the constant function $c$,
$\T\rho\ip v\cdot(x)=\rho\ip vx$, and $\T\rho(cg)(x)=c\,\T\rho g(x)$. If $g(y)\ge0$ for all $y$,
then $\T\rho g(x)\ge0$. If $f,g\in\LG$, then $\T\rho(f+g)(x)=\T\rho f(x)+\T\rho g(x)$,
$\T\rho(f-g)(x)=\T\rho f(x)-\T\rho g(x)$, and $f\le g$ pointwise implies
$\T\rho f(x)\le\T\rho g(x)$. For every measurable $B\subseteq\R^n$, $0\le\T\rho\ind B(x)\le1$.
\item If $g\in\LG$ and $\abs\rho\le1$, then $\T\rho g\in\LG$.
\item If $\rho\in(-1,1)$ and $f,g\colon\R^n\to\R$ satisfy $f=g$ $\gamma$-almost everywhere, then
$\T\rho f(x)=\T\rho g(x)$ for every $x\in\R^n$.
\item Let $\rho\in[-1,1]$ and $g\in\LG$. The map
$(x,y)\mapsto\bigl(\rho x+\sqrt{1-\rho^2}\,y,\ \sqrt{1-\rho^2}\,x-\rho y\bigr)$ of $\R^n\times\R^n$
preserves $\gamma\otimes\gamma$, and the image of $\gamma\otimes\gamma$ under
$(x,y)\mapsto\rho x+\sqrt{1-\rho^2}\,y$ is $\gamma$. For all reals $\beta,\beta',\kappa\ge0$ with
$\beta^2+\beta'^2=\kappa^2$, the image of $\gamma\otimes\gamma$ under $(x,y)\mapsto\beta x+\beta'y$
equals the image of $\gamma$ under $x\mapsto\kappa x$. The function
$(x,y)\mapsto g(\rho x+\sqrt{1-\rho^2}\,y)$ is $\gamma\otimes\gamma$-integrable.
\item Let $\rho\in[-1,1]$ and $f,g\in\LG$. Then $\int\T\rho g\,\dd\gamma=\int g\,\dd\gamma$, the
function $(x,y)\mapsto f(x)\,g(\rho x+\sqrt{1-\rho^2}\,y)$ is $\gamma\otimes\gamma$-integrable,
$\int f\,\T\rho g\,\dd\gamma=\int f(x)\,g\bigl(\rho x+\sqrt{1-\rho^2}\,y\bigr)\,\dd(\gamma\otimes\gamma)(x,y)$,
and $\int f\,\T\rho g\,\dd\gamma=\int g\,\T\rho f\,\dd\gamma$.
\item If $g\in\LG$ and $a,b\in[0,1]$, then $\T a(\T bg)=\T{ab}g$ and
$\int\T ag\,\T bg\,\dd\gamma=\int g\,\T{ab}g\,\dd\gamma$. For every $s\in[0,1]$,
$\int g\,\T{s^2}g\,\dd\gamma=\int(\T sg)^2\,\dd\gamma$, and for every $\rho\in[0,1]$,
$\chi_g(\rho)\ge0$.
\end{enumerate}
\item Let $u\in\R^n$ and $b\in\R$. The half-space $\hs ub$ is measurable. If $\abs u=1$, then
$\gamma(\hs ub)=\Phibar(b)$, $0<\gamma(\hs ub)<1$, and for every $s\in(-1,1)$ and $x\in\R^n$
\[
\T s\ind{\hs ub}(x)=\Phi\Bigl(\frac{s\ip ux-b}{\sqrt{1-s^2}}\Bigr).
\]
For every measurable $A\subseteq\R^n$ and every $s\in[0,1]$, $\Stab{s^2}A=\int(\T s\ind A)^2\,\dd\gamma$,
and $\Stab0A=\gamma(A)^2$.
\end{enumerate}
\end{lemma}

In (b)(ii) the statements made for arbitrary $g$ are read with the convention of \cref{app:lean} that
the integral of a non-integrable function is $0$; additivity, subtraction and monotonicity use
integrability.

\subsection{Bilinear identities for noise stability}\label{sec:ou-bilinear}

\begin{lemma}\label{lem:bilinear}
Let $f,g\in\LG$ and $B,C\subseteq\R^n$.
\begin{enumerate}[label=(\alph*)]
\item For every $\rho\in[-1,1]$,
\begin{align*}
\int(f-g)\,\T\rho(f-g)\,\dd\gamma&=\int f\,\T\rho f\,\dd\gamma-2\int g\,\T\rho f\,\dd\gamma+\int g\,\T\rho g\,\dd\gamma,\\
\int(f+g)\,\T\rho(f+g)\,\dd\gamma&=\int f\,\T\rho f\,\dd\gamma+2\int g\,\T\rho f\,\dd\gamma+\int g\,\T\rho g\,\dd\gamma.
\end{align*}
\item For every $\rho\in[0,1]$,
$\int(f+g)\,\T\rho(f+g)\,\dd\gamma\le2\int f\,\T\rho f\,\dd\gamma+2\int g\,\T\rho g\,\dd\gamma$.
\item If $B$ and $C$ are measurable and $\rho\in[-1,1]$, then
\[
\Stab\rho C-\Stab\rho B=2\int(\ind C-\ind B)\,\T\rho\ind C\,\dd\gamma-\int(\ind C-\ind B)\,\T\rho(\ind C-\ind B)\,\dd\gamma .
\]
\item $\ind{B^{\mathrm c}}=1-\ind B$. If $B$ is measurable and $\rho\in[-1,1]$, then
$\Stab\rho{B^{\mathrm c}}=1-2\gamma(B)+\Stab\rho B$.
\item If $B$ and $C$ agree $\gamma$-almost everywhere, that is, $B\symdiff C$ is contained in a
$\gamma$-null set, and $\rho\in(-1,1)$, then $\Stab\rho B=\Stab\rho C$.
\item If $B$ is measurable and $\rho\in[-1,1]$, then $\Stab\rho B\le\gamma(B)$.
\item If $B$ and $C$ are measurable and $\rho\in[0,1]$, then
$\Stab\rho C-\Stab\rho B\le2\int(\ind C-\ind B)\,\T\rho\ind C\,\dd\gamma$.
\item If $B$ and $C$ are measurable and $\rho\in[-1,1]$, then
$\int(\ind C-\ind B)\,\T\rho\ind C\,\dd\gamma\le\gamma(B\symdiff C)$.
\item If $B$ and $C$ are measurable and $\rho\in[0,1]$, then
$\Stab\rho C-\Stab\rho B\le2\gamma(B\symdiff C)$.
\item If $B$ and $C$ are measurable with $\gamma(B)=\gamma(C)$ and $\rho\in[0,1]$, then
$\int(\ind C-\ind B)\,\T\rho\ind C\,\dd\gamma\le\gamma(C\setminus B)$, $\gamma(C\setminus B)=\gamma(B\symdiff C)/2$
and $\Stab\rho C-\Stab\rho B\le\gamma(B\symdiff C)$.
\end{enumerate}
\end{lemma}

These are standard facts on noise stability and the quadratic forms $\chi_h$, and all integrability
and linearity used below is that of \cref{lem:ou-elementary}(b). Item (a) is the polarisation
identity, by linearity and the symmetry $\int f\,\T\rho g\,\dd\gamma=\int g\,\T\rho f\,\dd\gamma$; (b)
follows from (a) and $\chi_{f-g}(\rho)\ge0$; (c) is the first identity of (a) applied to $\ind C$ and
$\ind C-\ind B$; (d) is the first identity of (a) applied to the constant $1$ and $\ind B$; (e)
follows from the invariance of $\T\rho$ under changes on null sets; and (f) from $\T\rho\ind B\le1$.
Item (g) follows from (c), since $\chi_{\ind C-\ind B}(\rho)\ge0$. For (h), the bound
$0\le\T\rho\ind C\le1$ gives pointwise
$(\ind C-\ind B)\,\T\rho\ind C\le\abs{\ind C-\ind B}=\ind{B\symdiff C}$, both sides being
integrable. Item (i) combines (g) and (h). For (j), the same bound gives
$(\ind C-\ind B)\,\T\rho\ind C\le\ind{C\setminus B}$ pointwise, as the left side is at most $0$ off
$C\setminus B$; moreover $\gamma(C\setminus B)=\gamma(C)-\gamma(B\cap C)=\gamma(B\setminus C)$, so
$\gamma(B\symdiff C)=2\gamma(C\setminus B)$, and (g) gives the last claim.

\section{The noise stability profile of half-spaces}\label{sec:profile}

This section defines the profile $\Lam$ of the noise stability of half-spaces and develops its
calculus. The chain rule for $\Lam$ (\cref{lem:profile-calculus}(b)) is the pointwise input to the
derivative of the semigroup interpolation in \cref{sec:borell}; the formula
$\partial_q\Lam(\sigma,q)=2\Phi\bigl(\ell(\sigma)\Phiinv(q)\bigr)$ and its own derivative enter the
integration by parts of \cref{lem:ibp}; the bounds of \cref{lem:profile-calculus}(k) control the
interpolation; and the slope bound of \cref{lem:profile-slope} at the correlation $\sigb$ is used in
\cref{prop:fixed-correlation}. The orthant function (\cref{def:orthant,lem:orthant}) and the values of
the noise stability of half-spaces through the origin (\cref{lem:sheppard}) are used in
\cref{sec:sharpness,sec:limits}.

For $r,z,\sigma\in\R$ put
\[
\psi_r(z)=\frac{e^{-z^2/(1+r)}}{2\pi\sqrt{1-r^2}},\qquad
\PhiTwo(\sigma,z)=\Phi(z)^2+\int_0^\sigma\psi_r(z)\,\dd r,\qquad
\ell(\sigma)=\frac{\sqrt{1-\sigma^2}}{1+\sigma},
\]
and, for $q\in\R$, $\Lam(\sigma,q)=0$ if $q\le0$, $\Lam(\sigma,q)=1$ if $q\ge1$, and
$\Lam(\sigma,q)=\PhiTwo\bigl(\sigma,\Phiinv(q)\bigr)$ if $0<q<1$. By \cref{prop:borell}(b) and
\cref{lem:ou-elementary}(c), for $\sigma\in[0,1)$ the noise stability $\Stab\sigma{\hs ub}$ of a
half-space with $\abs u=1$ equals $\Lam\bigl(\sigma,\gamma(\hs ub)\bigr)$; the results below concern
$\Lam$ as a function of two real variables.

\begin{lemma}\label{lem:profile-calculus}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item For every $\sigma\in\R$: $\Lam(\sigma,q)=\PhiTwo\bigl(\sigma,\Phiinv(q)\bigr)$ for $q\in(0,1)$,
$\Lam(\sigma,q)=0$ for $q\le0$, and $\Lam(\sigma,q)=1$ for $q\ge1$.
\item Let $\alpha,\kappa\colon\R\to\R$ and $t\in\R$, let $\alpha$ and $\kappa$ be differentiable
at $t$ with derivatives $\alpha'$ and $\kappa'$, and let $\alpha(t)\in(-1,1)$ and
$\kappa(t)\in(0,1)$. Then $s\mapsto\Lam\bigl(\alpha(s),\kappa(s)\bigr)$ is differentiable at $t$
with derivative
\[
\psi_{\alpha(t)}\bigl(\Phiinv(\kappa(t))\bigr)\,\alpha'
+2\Phi\Bigl(\ell\bigl(\alpha(t)\bigr)\Phiinv\bigl(\kappa(t)\bigr)\Bigr)\,\kappa' .
\]
\item For $\sigma\in(-1,1)$ and $q\in(0,1)$, the function $\Lam(\sigma,\cdot)$ is differentiable at $q$ with
derivative $2\Phi\bigl(\ell(\sigma)\Phiinv(q)\bigr)$.
\item For every $\sigma\in\R$ and $q\in(0,1)$, the function
$q'\mapsto2\Phi\bigl(\ell(\sigma)\Phiinv(q')\bigr)$ is differentiable at $q$ with derivative
$2\ell(\sigma)\,\varphi\bigl(\ell(\sigma)\Phiinv(q)\bigr)/\Iso(q)$.
\item The map $(\sigma,q)\mapsto\Lam(\sigma,q)$ from $\R^2$ to $\R$ is continuous at every point of
$(-1,1)\times(0,1)$.
\item For every $q\in[0,1]$, $\Lam(0,q)=q^2$.
\item For $r\in(-1,1)$ and $z\in\R$: $1+r>0$ and $0<\psi_r(z)\le1/\bigl(2\pi\sqrt{1-r^2}\bigr)$.
\item For $r\in(-1,1)$ and $z\in\R$:
\[
\varphi(z)\,\varphi\bigl(\ell(r)z\bigr)=\frac{e^{-z^2/(1+r)}}{2\pi},\qquad
\psi_r(z)=\frac{\varphi(z)\,\varphi\bigl(\ell(r)z\bigr)}{\sqrt{1-r^2}} .
\]
\item The map $(r,z)\mapsto\psi_r(z)$ on $\R^2$ is continuous at every $(r,z)$ with $r\in(-1,1)$.
For every $z\in\R$, $r\mapsto\psi_r(z)$ is continuous on $(-1,1)$. For every $\sigma\in(-1,1)$,
$z\mapsto\psi_\sigma(z)$ is continuous on $\R$.
\item For every $\sigma\in(-1,1)$, the closed segment $[\![0,\sigma]\!]$ with endpoints $0$ and $\sigma$
lies in $(-1,1)$. For all $\sigma\in\R$ and $r\in[\![0,\sigma]\!]$, $r^2\le\sigma^2$. For
$\sigma\in(-1,1)$ and $z\in\R$, the functions $r\mapsto\psi_r(z)$ and
$r\mapsto\psi_r(z)\bigl(-2z/(1+r)\bigr)$ are integrable on $[\![0,\sigma]\!]$.
\item Let $\sigma\in(-1,1)$. For every $q\in\R$,
\[
0\le\Lam(\sigma,q)\le1,\qquad\abs{\Lam(\sigma,q)}\le2\abs q,\qquad\abs{1-\Lam(\sigma,q)}\le2\abs{1-q},
\]
and the function $q\mapsto\Lam(\sigma,q)$ is continuous on $\R$.
\end{enumerate}
\end{lemma}

\begin{proof}
Item (a) is the definition. Item (g) holds since $1+r>0$, $1-r^2>0$ and $-z^2/(1+r)\le0$. Since
$\ell(r)^2=(1-r)/(1+r)$, the exponent of $\varphi(z)\varphi(\ell(r)z)$ is
$-\frac{z^2}2\bigl(1+\frac{1-r}{1+r}\bigr)=-z^2/(1+r)$, which gives (h). Item (i) follows from the
continuity of the exponential, the denominator $2\pi\sqrt{1-r^2}$ being independent of $z$ and
continuous and positive for $r\in(-1,1)$. The segment $[\![0,\sigma]\!]$ is $[0,\sigma]$ or
$[\sigma,0]$, so it lies in $(-1,1)$ when $\sigma$ does and $\abs r\le\abs\sigma$ on it; both
functions in (j) are continuous there by (i) and (g), hence integrable.

The remaining items rest on the two partial derivatives of $\PhiTwo$ at a point
$(\sigma,z)\in(-1,1)\times\R$:
\[
\partial_\sigma\PhiTwo(\sigma,z)=\psi_\sigma(z),\qquad
\partial_z\PhiTwo(\sigma,z)=2\varphi(z)\,\Phi\bigl(\ell(\sigma)z\bigr).
\]
The first is the fundamental theorem of calculus, the integrand being continuous on
$(-1,1)\supseteq[\![0,\sigma]\!]$ by (i) and (j). For the second, $\ell$ is differentiable on
$(-1,1)$ with $\ell'(r)=-1/\bigl(\sqrt{1-r^2}\,(1+r)\bigr)$, so by (h) the function
$r\mapsto2\varphi(z)\Phi(\ell(r)z)$ has the derivative
$2\varphi(z)\varphi(\ell(r)z)\ell'(r)z=\psi_r(z)\bigl(-2z/(1+r)\bigr)$, which is the $z$-derivative
of $\psi_r(z)$. Integrating over the segment, with $\ell(0)=1$,
\[
\int_0^\sigma\psi_r(z)\Bigl(-\frac{2z}{1+r}\Bigr)\dd r=2\varphi(z)\bigl(\Phi(\ell(\sigma)z)-\Phi(z)\bigr).
\]
The $z$-derivative may be taken under the integral sign on $\{z:\abs{z-z_0}<1\}$: with
$m=\min(1+\sigma,1)>0$, every $r$ of the segment other than $\min(0,\sigma)$ has $1+r\ge m$ and
$r^2\le\sigma^2$, so by (g) the $z$-derivative of the integrand is bounded there by
$2(\abs{z_0}+1)/\bigl(2\pi m\sqrt{1-\sigma^2}\bigr)$. Adding the derivative $2\Phi(z)\varphi(z)$ of
$\Phi(z)^2$ gives the second formula. Both partial derivatives are continuous at $(\sigma,z)$ by (i)
and the continuity of $\ell$, so $\PhiTwo$ is strictly differentiable at $(\sigma,z)$ with the
derivative $(a_1,a_2)\mapsto\psi_\sigma(z)a_1+2\varphi(z)\Phi(\ell(\sigma)z)a_2$.

(b) Put $Z=\Phiinv(\kappa(t))$. For $s$ near $t$, $\kappa(s)\in(0,1)$ and
$\Lam(\alpha(s),\kappa(s))=\PhiTwo(\alpha(s),\Phiinv(\kappa(s)))$ by (a). The function $\Phiinv$ is
differentiable at $\kappa(t)$ with derivative $1/\Iso(\kappa(t))$, as $\Phi'=\varphi>0$, so the
chain rule with the two partial derivatives gives the derivative, the factor $\varphi(Z)$ of
$\partial_z\PhiTwo$ cancelling against $\Iso(\kappa(t))=\varphi(Z)$.

(c) This is (b) with $\alpha$ the constant $\sigma$, $\alpha'=0$, $\kappa$ the identity and $\kappa'=1$.

(d) By the chain rule, $\Phi'=\varphi$ and $(\Phiinv)'=1/\Iso$ on $(0,1)$, the derivative is
$2\varphi\bigl(\ell(\sigma)\Phiinv(q)\bigr)\cdot\ell(\sigma)\cdot\Iso(q)^{-1}$.

(e) Near $(\sigma,q)$, $\Lam$ is by (a) the composition of $(\sigma',q')\mapsto(\sigma',\Phiinv(q'))$,
continuous as $\Phiinv$ is continuous on $(0,1)$, with $\PhiTwo$, which is differentiable and hence
continuous at $(\sigma,\Phiinv(q))$.

(f) For $0<q<1$ use $\Phi(\Phiinv(q))=q$ and the zero-length integral $\int_0^0=0$. For $q=0$ and
$q=1$ use the two constant branches of the definition.

(k) On the segment $[\![0,\sigma]\!]$ we have $0<1+r<2$ and $r^2\le\sigma^2$, so
$0<\psi_r(z)\le\sqrt{2\pi}\,\varphi(z)/\bigl(2\pi\sqrt{1-\sigma^2}\bigr)$, and integration over the
segment gives $\abs{\PhiTwo(\sigma,z)-\Phi(z)^2}\le\abs\sigma\sqrt{2\pi}\,\varphi(z)/\bigl(2\pi\sqrt{1-\sigma^2}\bigr)$.
As $\varphi(z)\to0$ and $\Phi(z)^2\to0,1$ for $z\to\mp\infty$, $\PhiTwo(\sigma,z)$ tends to $0$ at
$-\infty$ and to $1$ at $+\infty$. By the formula for $\partial_z\PhiTwo$ the functions $z\mapsto\PhiTwo(\sigma,z)$ and
$z\mapsto2\Phi(z)-\PhiTwo(\sigma,z)$ have the nonnegative derivatives $2\varphi(z)\Phi(\ell(\sigma)z)$
and $2\varphi(z)\Phibar(\ell(\sigma)z)$, and both tend to $0$ at $-\infty$ and to $1$ at $+\infty$;
so both take values in $[0,1]$, which gives $0\le\PhiTwo(\sigma,z)\le1$, $\PhiTwo(\sigma,z)\le2\Phi(z)$
and $1-\PhiTwo(\sigma,z)\le2\Phibar(z)$. For $q\le0$ and $q\ge1$ the values $0$ and $1$ satisfy the
inequalities of (k), and for $q\in(0,1)$ they are these bounds at $z=\Phiinv(q)$, where $\Phi(z)=q$.
The function $\Lam(\sigma,\cdot)$ is constant off $[0,1]$, differentiable on $(0,1)$ by (c), and
continuous at $0$ and $1$ by the second and third inequalities.
\end{proof}

The next lemma bounds the increments of $\Lam(\sigma,\cdot)$ at the correlation $\sigma=\sigb$ of
\cref{sec:defs-robust} on the range $[0,2\Phibar(b)]$, twice the Gaussian measure of a half-space
$\hs ub$ with $\abs u=1$.

\begin{lemma}\label{lem:profile-slope}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $\sigma\in(-1,1)$, $0\le q_1\le q_2\le1$ and $C\in\R$ with
$2\Phi\bigl(\ell(\sigma)\Phiinv(q)\bigr)\le C$ for every $q\in(q_1,q_2)$. Then
\[
0\le\Lam(\sigma,q_2)-\Lam(\sigma,q_1)\le C(q_2-q_1).
\]
\item For every $\sigma\in(-1,1)$, $\ell(\sigma)^2=(1-\sigma)/(1+\sigma)$. For every $\sigma\ge0$,
$\ell(\sigma)\le1$.
\item Let $b\ge0$ and $q\in(0,1)$ with $q\le2\Phibar(b)$. Then, with $\sigb=(4(1+b)^2)^{-1}$,
\[
2\Phi\bigl(\ell(\sigb)\Phiinv(q)\bigr)\le16\Phibar(b).
\]
\item Let $b\ge0$ and $0\le q_1\le q_2\le1$ with $q_2\le2\Phibar(b)$. Then
\[
0\le\Lam(\sigb,q_2)-\Lam(\sigb,q_1)\le16\Phibar(b)(q_2-q_1).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $q_1=q_2$, both differences vanish, so assume $q_1<q_2$. The function $\Lam(\sigma,\cdot)$ is
continuous on $[q_1,q_2]$ (\cref{lem:profile-calculus}(k)), and on the interior
$(q_1,q_2)\subseteq(0,1)$ it has the derivative $2\Phi(\ell(\sigma)\Phiinv(q))$, which lies in $[0,C]$
(\cref{lem:profile-calculus}(c)). So $\Lam(\sigma,\cdot)$ is nondecreasing on $[q_1,q_2]$, which is
the first inequality, and the mean value inequality gives the second.

(b) The first claim is $1-\sigma^2=(1-\sigma)(1+\sigma)$; for $\sigma\ge0$, $\sqrt{1-\sigma^2}\le1\le1+\sigma$.

(c) Write $p=\Phibar(b)$, $\sigma=\sigb$ and $\ell=\ell(\sigma)$. Since $(1+b)^2\ge1$, we have
$0<\sigma\le1/4$, so $\ell\ge0$ as a quotient of a nonnegative and a positive number, $\ell\le1$ by
(b), and $p>0$ as $\Phi(b)<1$.

If $p\ge1/8$, then $2\Phi(\ell\Phiinv(q))\le2\le16p$.

Let $p<1/8$ and put $\beta=\Phiinv(1-2p)$, so that $\Phi(\beta)=1-2p$. Since
$\Phi(0)=1/2<1-2p\le1-p=\Phi(b)$, strict monotonicity of $\Phi$ gives $0<\beta\le b$. As
$\Phiinv(2p)=-\Phiinv(1-2p)=-\beta$ and $\Phiinv$ is increasing on $(0,1)$, $q\le2p$ gives
$\Phiinv(q)\le-\beta$. As $\ell\ge0$ and $\Phi(-z)=\Phibar(z)$,
\[
\Phi\bigl(\ell\Phiinv(q)\bigr)\le\Phi(-\ell\beta)=\Phibar(\ell\beta).
\]
Put $x=\ell\beta$ and $y=\beta$. By (b), $1-\ell^2=2\sigma/(1+\sigma)\le2\sigma$, and
$1-\ell\le1-\ell^2$ because $0\le\ell\le1$. Moreover $2\sigma b^2=b^2/(2(1+b)^2)\le1/2$ and
$2\sigma b(1+b)=b/(2(1+b))\le1/2$. Hence, using $0<\beta\le b$, $0\le x\le y$ and
\[
y^2-x^2=(1-\ell^2)\beta^2\le2\sigma b^2\le\tfrac12,\qquad
(y-x)(1+y)=(1-\ell)\beta(1+\beta)\le2\sigma b(1+b)\le\tfrac12 .
\]
Since $e^{1/4}\le13/10$, $\varphi(x)=\varphi(y)e^{(y^2-x^2)/2}\le\frac{13}{10}\varphi(y)$. The mean
value theorem and the monotonicity of $\varphi$ on $[0,\infty)$ give
$\Phi(y)-\Phi(x)\le(y-x)\varphi(x)$, and with the lower Mills bound $\varphi(y)\le(1+y)\Phibar(y)$ for
$y\ge0$ this is at most $\frac{13}{10}(y-x)(1+y)\Phibar(y)\le\frac{13}{20}\Phibar(y)$. Hence
$\Phibar(\ell\beta)=\Phibar(y)+\Phi(y)-\Phi(x)\le\frac{33}{20}\Phibar(y)=\frac{33}{20}\cdot2p$, and therefore
$2\Phi(\ell\Phiinv(q))\le\frac{33}{5}p\le16p$.

(d) This is (a) with $\sigma=\sigb\in(-1,1)$ and $C=16\Phibar(b)$, whose hypothesis holds by (c) since
every $q\in(q_1,q_2)$ lies in $(0,1)$ and below $2\Phibar(b)$.
\end{proof}

For $\sigma\in\R$ we write $s_\sigma=\sqrt{1-\sigma^2}$.

\begin{definition}\label{def:orthant}
For $\sigma,p,q\in\R$ put
\[
\phitwo(p,q;\sigma)=\frac{\exp\bigl(-(p^2-2\sigma pq+q^2)/(2(1-\sigma^2))\bigr)}{2\pi\sqrt{1-\sigma^2}},\qquad
\Orth(\sigma,p,q)=\int_{[p,\infty)}\Phi\Bigl(\frac{\sigma x-q}{\sqrt{1-\sigma^2}}\Bigr)\varphi(x)\,\dd x .
\]
\end{definition}

\begin{lemma}\label{lem:orthant}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item For all $\sigma,p,q\in\R$, $\phitwo(-p,-q;\sigma)=\phitwo(p,q;\sigma)=\phitwo(q,p;\sigma)$. If $\sigma\in(-1,1)$,
then for all $p,q,x\in\R$
\[
\frac{\varphi(x)\,\varphi\bigl((\sigma x-q)/s_\sigma\bigr)}{s_\sigma}=\phitwo(x,q;\sigma),\qquad
0<\phitwo(p,q;\sigma)\le\frac1{2\pi s_\sigma}.
\]
\item If $\sigma\in(-1,1)$ and $p,q\in\R$, then
$\int_{[p,\infty)}\phitwo(x,q;\sigma)\,\frac{x-\sigma q}{1-\sigma^2}\,\dd x=\phitwo(p,q;\sigma)$.
\item If $\sigma_0\in(-1,1)$ and $p,q\in\R$, then $\sigma\mapsto\Orth(\sigma,p,q)$ is differentiable at $\sigma_0$ with
derivative $\phitwo(p,q;\sigma_0)$.
\item For all $p,q\in\R$, $\Orth(\sigma,p,q)\to\Phibar(\max(p,q))$ as $\sigma\to1$ with $\sigma<1$.
\item If $\sigma\in(-1,1)$ and $p,q\in\R$, then in $\R^1$, with $\gamma=\gamma_1$,
$\int\ind{\hs{e_0}p}\,\T\sigma\ind{\hs{e_0}q}\,\dd\gamma=\Orth(\sigma,p,q)$.
\item If $\sigma\in(-1,1)$, then $\Orth(\sigma,p,q)=\Orth(\sigma,q,p)$ for all $p,q\in\R$. For all
$\sigma,p,p_1,p_2,q\in\R$, $\abs{\Orth(\sigma,p,q)}\le1$ and
$\Orth(\sigma,p_1,q)-\Orth(\sigma,p_2,q)=\int_{p_1}^{p_2}\Phi\bigl((\sigma t-q)/s_\sigma\bigr)\varphi(t)\,\dd t$, and
the function $(p,q)\mapsto\Orth(\sigma,p,q)$ on $\R\times\R$ is measurable.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The symmetries are visible in the exponent. The identity is the completion of the square
$x^2/2+(\sigma x-q)^2/(2(1-\sigma^2))=(x^2-2\sigma xq+q^2)/(2(1-\sigma^2))$, and the bounds hold because the quadratic
form equals $(p-\sigma q)^2+(1-\sigma^2)q^2\ge0$.

(b) The integrand is the derivative of $x\mapsto-\phitwo(x,q;\sigma)$; by (a) it is bounded by a multiple of
$(\abs x+\abs q)\varphi(x)$, hence integrable, and $\phitwo(x,q;\sigma)\to0$ as $x\to\infty$ by (a), as
$\varphi(x)\to0$. The fundamental theorem of calculus on $(p,\infty)$ gives the claim.

(c) On $[\sigma_0-\delta,\sigma_0+\delta]$ with $\delta=(1-\abs{\sigma_0})/2$ we have $1-\sigma^2\ge\delta$, and the
$\sigma$-derivative of the integrand of $\Orth$, namely $\varphi((\sigma x-q)/s_\sigma)\,(x-\sigma q)\,s_\sigma^{-3}\varphi(x)$,
is dominated by $(\abs x+\abs q)\varphi(x)\delta^{-3/2}$, since $\varphi\le1$. So the derivative may be taken
under the integral sign, and at $\sigma_0$, by (a) and $s_{\sigma_0}^3=s_{\sigma_0}(1-\sigma_0^2)$, the resulting
integral is the left-hand side of (b), which equals $\phitwo(p,q;\sigma_0)$.

(d) For $x\ne q$ the argument $(\sigma x-q)/s_\sigma$ tends to $+\infty$ or $-\infty$ according to the sign of $x-q$, so
by dominated convergence with the dominating function $\varphi$ the limit is
$\int_{[p,\infty)\cap(q,\infty)}\varphi=\Phibar(\max(p,q))$.

(e) By \cref{lem:ou-elementary}(c), $\T\sigma\ind{\hs{e_0}q}(x)=\Phi((\sigma x_0-q)/s_\sigma)$; push the integral
forward to $\Nor$, the image of $\gamma_1$ under $x\mapsto x_0$.

(f) The symmetry follows from (e) and the symmetry of $\T\sigma$ in \cref{lem:ou-elementary}(b). The bound holds
since $0\le\Phi\le1$, and the difference is the difference of two integrals over half-lines. Measurability follows
by integration of the jointly Borel function $\ind{\{x\ge p\}}\Phi((\sigma x-q)/s_\sigma)\varphi(x)$.
\end{proof}

The last lemma of this section gives the noise stability of a half-space through the origin.

\begin{lemma}\label{lem:sheppard}
Let $n\in\N$, $u\in\R^n$ with $\abs u=1$, and $H=\hs u0$.
\begin{enumerate}[label=(\alph*)]
\item For every measurable $A\subseteq\R^n$, $\Stab1A=\gamma(A)$.
\item For all $\tau\in\R$, $g\colon\R^n\to\R$ and $x\in\R^n$, $\T{-\tau}g(x)=\T\tau g(-x)$; and
$\int F(-x)\,\dd\gamma(x)=\int F\,\dd\gamma$ for every $F\colon\R^n\to\R$.
\item For $\tau\in[0,1]$, $\Stab{-\tau}H=\gamma(H)-\Stab\tau H$. For $\sigma\in[-1,1]$,
$\Stab\sigma H=\dfrac14+\dfrac{\arcsin\sigma}{2\pi}$.
\item For $0\le\theta\le\pi$, $\dfrac12-\Stab{\cos\theta}H=\dfrac{\theta}{2\pi}$.
\item For $b\in\R$, $\gamma(\hs ub)=1/2$ if and only if $b=0$.
\end{enumerate}
\end{lemma}

Kindler and O'Donnell define the rotation sensitivity $\mathrm{RS}_f(\epsilon)$ of $f\colon\R^d\to\{-1,1\}$ as the probability that $f(X)\ne f(Y)$ for $\cos\epsilon$-correlated standard Gaussian vectors $X,Y$, and call the formula $\mathrm{RS}_H(\epsilon)=\epsilon/\pi$ for a half-space $H$ through the origin Sheppard's Formula \cite[Definition~2.2, p.~2]{KindlerODonnell2012}.

\begin{proof}
(a) $\T1\ind A=\ind A$ (\cref{lem:ou-elementary}(b)) and $\ind A\ind A=\ind A$, so
$\Stab1A=\int\ind A\,\dd\gamma=\gamma(A)$.

(b) Since $(-\tau)x=\tau(-x)$ and $(-\tau)^2=\tau^2$, the integrands defining $\T{-\tau}g(x)$ and
$\T\tau g(-x)$ coincide. The map $x\mapsto-x$ preserves $\gamma$ and is a measurable bijection with
measurable inverse, so it preserves the Bochner integral of every function.

(c) Let $\tau\in[0,1]$. By (b), $\Stab{-\tau}H=\int\ind H(-x)\,\T\tau\ind H(x)\,\dd\gamma(x)$, and
$\{x:-x\in H\}=\hs{-u}0$ agrees with $H^{\mathrm c}$ up to the hyperplane $\{x:\ip ux=0\}$, a null set.
Hence $\Stab{-\tau}H=\int(1-\ind H)\,\T\tau\ind H\,\dd\gamma=\gamma(H)-\Stab\tau H$ by
\cref{lem:ou-elementary}(b). For $\sigma\in[0,1)$, \cref{prop:borell}(b), \cref{lem:profile-calculus}(a),
$\gamma(H)=\Phibar(0)=1/2$ (\cref{lem:ou-elementary}(c)) and $\Phiinv(1/2)=0$ give
$\Stab\sigma H=\PhiTwo(\sigma,0)=\frac14+\int_0^\sigma\psi_r(0)\,\dd r$, and
$\int_0^\sigma\psi_r(0)\,\dd r=\arcsin(\sigma)/(2\pi)$ by the fundamental theorem of calculus, since
$\psi_r(0)=1/(2\pi\sqrt{1-r^2})$ is the derivative of $r\mapsto\arcsin(r)/(2\pi)$ on $[0,\sigma]$ and is
integrable there (\cref{lem:profile-calculus}(j)). For $\sigma=1$ the formula is (a) with
$\gamma(H)=1/2$ and $\arcsin1=\pi/2$. For $\sigma\in[-1,0)$ apply the first claim with $\tau=-\sigma$
and use $\arcsin(-\tau)=-\arcsin\tau$.

(d) This is (c) at $\sigma=\cos\theta$, since $\arcsin(\cos\theta)=\pi/2-\theta$ for $\theta\in[0,\pi]$.

(e) $\gamma(\hs ub)=\Phibar(b)$ (\cref{lem:ou-elementary}(c)), and $\Phi$ is strictly increasing with
$\Phi(0)=1/2$.
\end{proof}

\section{Space and time derivatives of the smoothed indicator}\label{sec:derivatives}

This section studies the smoothed indicator $u_s=\T s\ind A$ of $A\subseteq\R^n$ as a function of
$y\in\R^n$ and $s\in(-1,1)$. Differentiating the Mehler kernel in
$u_s(y)=\int\ind A\,\Kmeh s(y,\cdot)\,\dd\gamma$ (\cref{lem:ou-elementary}(a)) gives integrals which,
for measurable $A$, are the derivatives of $u_s$ and satisfy the Ornstein--Uhlenbeck equation
(\cref{lem:differentiation}). The gradient bound
$\gradsq{u_s}y\le\frac{s^2}{1-s^2}\Iso(u_s(y))^2$ when $u_s(y)\in(0,1)$, with equality for half-spaces
$\hs ub$ with $\abs u=1$ when $s\in(0,1)$ (\cref{prop:gradient-bound}), is the input of the
derivative of the interpolation in \cref{sec:borell}.

\subsection{Differentiation under the integral sign}\label{sec:derivatives-differentiation}

Let $n\in\N$ and $A\subseteq\R^n$, and write $u_s=\T s\ind A$ for $s\in\R$. For $s\in\R$ and
$y,z\in\R^n$ put
\[
\vs s(y,z)=\frac{s}{1-s^2}(z-sy),\qquad
k_s(y,z)=\frac{ns}{1-s^2}+\frac{\ip{z-sy}y}{1-s^2}-\frac{s\abs{z-sy}^2}{(1-s^2)^2}.
\]
For $s\in\R$ and $y,e\in\R^n$,
\begin{align*}
\pd e u_s(y)&=\int\ind A(z)\,\Kmeh s(y,z)\,\ip{\vs s(y,z)}e\,\dd\gamma(z),\\
\pdd e u_s(y)&=\int\ind A(z)\,\Kmeh s(y,z)\Bigl(\ip{\vs s(y,z)}e^2-\frac{s^2}{1-s^2}\Bigr)\dd\gamma(z),\\
\pd s u_s(y)&=\int\ind A(z)\,\Kmeh s(y,z)\,k_s(y,z)\,\dd\gamma(z),
\end{align*}
and $\gradsq{u_s}y=\sum_{i<n}\bigl(\pd{e_i}u_s(y)\bigr)^2$,
$\Lap y u_s(y)=\sum_{i<n}\pdd{e_i}u_s(y)$. For another set $H$ we write $\pd e(\T s\ind H)(y)$,
and so on. By \cref{lem:differentiation}, for measurable $A$ and $s\in(-1,1)$ these integrals are
the directional derivative of $u_s$ along $e$, the second directional derivative of $u_s$ along $e$
when $\abs e=1$ (the only case in which we read $\pdd e u_s(y)$ so), and the derivative of $u_s(y)$
in $s$.

The following facts on the range, the continuity, the measurability and the time derivative of
$u_s$ are used in \cref{sec:borell} for domination; here $A$ is measurable. If $\gamma(A)>0$,
$s\in(-1,1)$ and $y\in\R^n$, then $u_s(y)>0$, and if moreover $\gamma(A)<1$, then $u_s(y)\in(0,1)$.
Indeed $u_s(y)=\int\ind A(z)\Kmeh s(y,z)\,\dd\gamma(z)$ by \cref{lem:ou-elementary}(a), and the
integrand is integrable by the kernel bound there. The integrand is strictly positive precisely on
$A$, so its integral is positive when $\gamma(A)>0$. If moreover $\gamma(A)<1$, then
$\gamma(A^{\mathrm c})>0$, so $\T s\ind{A^{\mathrm c}}(y)>0$, and $u_s(y)+\T s\ind{A^{\mathrm c}}(y)=\T s1(y)=1$
by \cref{lem:ou-elementary}(b) gives $u_s(y)<1$. For $z\in\R^n$ and $(s,y)$ with $s\in(-1,1)$, the
functions $(s',y')\mapsto\Kmeh{s'}(y',z)$ and $(s',y')\mapsto\T{s'}\ind A(y')$ on $\R\times\R^n$ are
continuous at $(s,y)$. The first is a product of $\bigl((\sqrt{1-s'^2})^n\bigr)^{-1}$ and the
exponential of a quotient whose denominator $2(1-s'^2)$ does not vanish at $s$. For the second, set
$\varepsilon=(1-\abs s)/2$, $\sigma=(1+\abs s)/2$, $m_\sigma=1-\sigma^2>0$ and $R=\abs y+1$; for
$\abs{s'-s}<\varepsilon$ and $\abs{y'-y}<1$ we have $1-s'^2\ge m_\sigma$ and $\abs{y'}\le R$, so by
\cref{lem:ou-elementary}(a)
\[
0\le\ind A(z)\Kmeh{s'}(y',z)\le\bigl((\sqrt{m_\sigma})^n\bigr)^{-1}\exp\bigl(R\abs z/m_\sigma\bigr),
\]
a $\gamma$-integrable function of $z$, and dominated convergence gives the continuity. For every
$s\in\R$ and $e\in\R^n$, the functions $y\mapsto\pd e u_s(y)$, $y\mapsto\pdd e u_s(y)$ and
$y\mapsto\pd s u_s(y)$ are measurable, as integrals in $z$ of measurable functions of $(y,z)$, the
kernel $\Kmeh s$ being continuous. Finally, if $s\in(0,1)$, $y\in\R^n$ and $u_s(y)\in(0,1)$, then
\[
\abs{\pd s u_s(y)}\le\frac{n\abs y}{\sqrt{1-s^2}}+\frac{2ns}{1-s^2}:
\]
by \cref{lem:differentiation}(d), $s\,\pd s u_s(y)=\sum_{i<n}\ip{e_i}y\,\pd{e_i}u_s(y)-\Lap y u_s(y)$,
where $\abs{\ip{e_i}y}\le\abs y$, $\abs{\pd{e_i}u_s(y)}\le s/\sqrt{1-s^2}$ by
\cref{prop:gradient-bound}(b) and $\Iso(u_s(y))\le\varphi(0)\le\frac12$, and
$\abs{\pdd{e_i}u_s(y)}\le2s^2/(1-s^2)$ by \cref{lem:slice}(c); summing and dividing by $s>0$ gives the
bound.

\begin{lemma}\label{lem:differentiation}
Let $n\in\N$, let $A\subseteq\R^n$ be measurable, $s\in(-1,1)$ and $y\in\R^n$, and write
$u_{s'}=\T{s'}\ind A$ for $s'\in\R$.
\begin{enumerate}[label=(\alph*)]
\item For every $e\in\R^n$, the function $\theta\mapsto u_s(y+\theta e)$ has derivative
$\pd e u_s(y)$ at $\theta=0$.
\item For every $e\in\R^n$ with $\abs e=1$, the function $\theta\mapsto\pd e u_s(y+\theta e)$ has
derivative $\pdd e u_s(y)$ at $\theta=0$.
\item The function $s'\mapsto u_{s'}(y)$ has derivative $\pd s u_s(y)$ at $s$.
\item $s\,\pd s u_s(y)=\sum_{i<n}\ip{e_i}y\,\pd{e_i}u_s(y)-\Lap y u_s(y)$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first record four facts on the kernel, for $y,z,e\in\R^n$ and $\theta\in\R$. By
\cref{lem:ou-elementary}(a) and $\bigl((\sqrt{1-s^2})^n\bigr)^{-1}=\exp\bigl(-\frac n2\log(1-s^2)\bigr)$,
\[
\Kmeh s(y,z)=\exp\Bigl(-\frac n2\log(1-s^2)+\frac{\abs z^2}2-\frac{\abs{z-sy}^2}{2(1-s^2)}\Bigr).
\]
By the chain rule for $\exp$, the function $\theta'\mapsto\Kmeh s(y+\theta'e,z)$ has derivative
$\Kmeh s(y+\theta e,z)\,\ip{\vs s(y+\theta e,z)}e$ at $\theta$, since the derivative of
$-\abs{z-s(y+\theta'e)}^2/(2(1-s^2))$ at $\theta'=\theta$ is $\ip{\vs s(y+\theta e,z)}e$; and
$s'\mapsto\Kmeh{s'}(y,z)$ has derivative $\Kmeh s(y,z)\,k_s(y,z)$ at $s$, since by the quotient rule
the derivative of the exponent in $s'$ at $s$ is
$ns/(1-s^2)+\ip{z-sy}y/(1-s^2)-s\abs{z-sy}^2/(1-s^2)^2=k_s(y,z)$. The function
$\theta'\mapsto\ip{\vs s(y+\theta'e,z)}e$ is affine with slope $-s^2\abs e^2/(1-s^2)$, which is
$-s^2/(1-s^2)$ when $\abs e=1$. Finally, with $v=\vs s(y,z)$, since $(e_i)_{i<n}$ is an
orthonormal basis,
\[
s\,k_s(y,z)=\sum_{i<n}\ip{e_i}y\ip v{e_i}-\sum_{i<n}\Bigl(\ip v{e_i}^2-\frac{s^2}{1-s^2}\Bigr),
\]
as the right-hand side is $\ip vy-\abs v^2+ns^2/(1-s^2)$, which is $s\,k_s(y,z)$ on inserting
$v=\frac s{1-s^2}(z-sy)$.

Parts (a)--(c) are instances of the theorem on differentiation of a parametric integral under a
dominating function. If $F(\theta,\cdot)$ is measurable for every $\theta$, $F'(\theta_0,\cdot)$ is
measurable, and for $\abs{\theta-\theta_0}<\varepsilon$ the function $\theta'\mapsto F(\theta',z)$
has derivative $F'(\theta,z)$ at $\theta$, with $\abs{F(\theta_0,z)}$ and $\abs{F'(\theta,z)}$ at
most $C(1+\abs z)^me^{\beta\abs z}$, which is $\gamma$-integrable by \cref{lem:ou-elementary}(a), then
$\theta\mapsto\int\ind A(z)F(\theta,z)\,\dd\gamma(z)$ has derivative
$\int\ind A(z)F'(\theta_0,z)\,\dd\gamma(z)$ at $\theta_0$. Measurability holds since $\Kmeh s$ is
continuous, and the bounds come from $\abs{\vs s(x,z)}\le(1-s^2)^{-1}(\abs z+\abs x)$ (since
$\abs s\le1$ and $\abs{z-sx}\le\abs z+\abs s\abs x$) and from the kernel bound of
\cref{lem:ou-elementary}(a): $\abs x\le R$ implies $\Kmeh s(x,z)\le c_0\exp\bigl(R\abs z/(1-s^2)\bigr)$
with $c_0=\bigl((\sqrt{1-s^2})^n\bigr)^{-1}$.

In (a) and (b) take $\theta_0=0$, $\varepsilon=1$ and $R=\abs y+\abs e$, so that
$\abs{y+\theta e}\le R$, and use $u_s(x)=\int\ind A\,\Kmeh s(x,\cdot)\,\dd\gamma$
(\cref{lem:ou-elementary}(a)). In (a), $F(\theta,z)=\Kmeh s(y+\theta e,z)$ with the derivative found
above, $\beta=R/(1-s^2)$, $m=1$ and $C=c_0(1-s^2)^{-1}(1+R)(1+\abs e)$. In (b),
$F(\theta,z)=\Kmeh s(y+\theta e,z)\ip{\vs s(y+\theta e,z)}e$, whose derivative
$\Kmeh s(y+\theta e,z)\bigl(\ip{\vs s(y+\theta e,z)}e^2-s^2/(1-s^2)\bigr)$ comes from the product
rule and the two derivatives in $\theta'$ found above, with $\beta=R/(1-s^2)$, $m=2$ and
$C=2c_0M^2(1+R)^2$, $M=(1-s^2)^{-1}$, using $\abs e=1$. In (c), take $\theta_0=s$,
$\varepsilon=(1-\abs s)/2$ and $F(s',z)=\Kmeh{s'}(y,z)$ with the derivative in $s'$ found above. For
$\abs{s'-s}<\varepsilon$ we have $\abs{s'}\le\sigma=(1+\abs s)/2$, so with $M=(1-\sigma^2)^{-1}$ and
$c_1=\bigl((\sqrt{1-\sigma^2})^n\bigr)^{-1}$ we get $\Kmeh{s'}(y,z)\le c_1e^{M\abs y\abs z}$ and
$\abs{k_{s'}(y,z)}\le(n+2)M^2(1+\abs y)^2(1+\abs z)^2$ (as $\abs{z-s'y}\le\abs z+\abs y$), so the rule
applies with $\beta=M\abs y$, $m=2$ and $C=c_1(n+2)M^2(1+\abs y)^2$; and $u_{s'}(y)$ equals the
integral for these $s'$ by \cref{lem:ou-elementary}(a).

(d) By the kernel bound of \cref{lem:ou-elementary}(a), $z\mapsto\ind A(z)\Kmeh s(y,z)F(z)$ is
$\gamma$-integrable for every measurable $F$ with $\abs{F(z)}\le C(1+\abs z)^m$. Since
$\abs{\ip{\vs s(y,z)}e}\le(1-s^2)^{-1}(1+\abs y)\abs e(1+\abs z)$, this applies to each of the $2n$
terms of the identity for $s\,k_s(y,z)$ above, with $m\le2$. Multiplying that identity by
$\ind A(z)\Kmeh s(y,z)$ and integrating term by term gives (d) by the definitions of $\pd s u_s$,
$\pd{e_i}u_s$ and $\Lap y u_s$.
\end{proof}

\subsection{The slice representation}\label{sec:derivatives-slices}

\begin{lemma}\label{lem:slice}
Let $n\in\N$, $A\subseteq\R^n$, $s\in\R$ and $y,e\in\R^n$, write $u_s=\T s\ind A$, and put
$B_{s,y}=\{w\in\R^n:sy+\sqrt{1-s^2}\,w\in A\}$.
\begin{enumerate}[label=(\alph*)]
\item If $A$ is measurable, then $u_s(y)=\gamma(B_{s,y})$.
\item If $s\in(-1,1)$, then
\[
\pd e u_s(y)=\frac{s}{\sqrt{1-s^2}}\int\ind A\bigl(sy+\sqrt{1-s^2}\,w\bigr)\ip we\,\dd\gamma(w).
\]
If $A$ is measurable, then for every $s\in\R$,
$\int\ind A\bigl(sy+\sqrt{1-s^2}\,w\bigr)\ip we\,\dd\gamma(w)=\ip{\int_{B_{s,y}}w\,\dd\gamma(w)}e$.
\item If $s\in(-1,1)$, then
\[
\pdd e u_s(y)=\frac{s^2}{1-s^2}\int\ind A\bigl(sy+\sqrt{1-s^2}\,w\bigr)\bigl(\ip we^2-1\bigr)\dd\gamma(w),
\]
and if moreover $\abs e=1$, then $\abs{\pdd e u_s(y)}\le2s^2/(1-s^2)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $B_{s,y}$ is the preimage of $A$ under a continuous map, and
$u_s(y)=\int\ind{B_{s,y}}\,\dd\gamma$ by \cref{def:ou}.

(b) Apply \cref{lem:ou-elementary}(a) to $g(z)=\ind A(z)\ip{\vs s(y,z)}e$ and use
$\vs s(y,z)=\frac s{\sqrt{1-s^2}}\,w$ for $z=sy+\sqrt{1-s^2}\,w$. For measurable $A$ the integrand
of the second identity is $\ip{\ind{B_{s,y}}(w)\,w}e$, and the integral commutes with $\ip\cdot e$
since $w\mapsto w$ is $\gamma$-integrable.

(c) As in (b), since $\ip{\vs s(y,z)}e^2-\frac{s^2}{1-s^2}=\frac{s^2}{1-s^2}\bigl(\ip we^2-1\bigr)$
for $z=sy+\sqrt{1-s^2}\,w$. For $\abs e=1$ the integrand is dominated by $\ip we^2+1$, whose
integral is $2$, as $\int\ip we^2\,\dd\gamma(w)=\abs e^2=1$. If the integrand is not integrable, its integral is zero
by convention; otherwise the bound follows by domination.
\end{proof}

\subsection{The gradient bound}\label{sec:derivatives-gradient}

\begin{proposition}\label{prop:gradient-bound}
Let $n\in\N$, let $A\subseteq\R^n$ be measurable, $y\in\R^n$, and write $u_s=\T s\ind A$.
\begin{enumerate}[label=(\alph*)]
\item If $s\in(-1,1)$ and $u_s(y)\in(0,1)$, then
$\gradsq{u_s}y\le\frac{s^2}{1-s^2}\,\Iso(u_s(y))^2$.
\item If $s\in(-1,1)$, $s\ge0$ and $u_s(y)\in(0,1)$, then
$\abs{\pd{e_i}u_s(y)}\le\frac{s}{\sqrt{1-s^2}}\,\Iso(u_s(y))$ for every $i<n$.
\item If $s\in(0,1)$ and $u_s(y)\in(0,1)$, then
\[
\frac{(1-s^2)\,\gradsq{u_s}y}{s^2\,\Iso(u_s(y))}\le\Iso(u_s(y)).
\]
\item Let $u\in\R^n$ with $\abs u=1$, $b\in\R$, $H=\hs ub$ and $s\in(0,1)$. Then
\[
\sum_{i<n}\bigl(\pd{e_i}(\T s\ind H)(y)\bigr)^2=\frac{s^2}{1-s^2}\,\Iso\bigl(\T s\ind H(y)\bigr)^2 .
\]
\end{enumerate}
\end{proposition}

For $s\in(0,1)$, the pointwise bound of (a) is a case of Mossel and Neeman's Lemma~3.2
\cite[p.~446]{MosselNeeman2015}, which they state for functions with values in $[0,1]$ and whose proof
they attribute to Bakry and Ledoux.

\begin{proof}
(a) Let $B=B_{s,y}$ be the set of \cref{lem:slice} and $v=\int_Bw\,\dd\gamma(w)$. By
\cref{lem:slice}(b), $\pd{e_i}u_s(y)=\frac s{\sqrt{1-s^2}}\ip v{e_i}$ for every $i$, so, since
$(e_i)_{i<n}$ is an orthonormal basis,
\[
\gradsq{u_s}y=\frac{s^2}{1-s^2}\sum_{i<n}\ip v{e_i}^2=\frac{s^2}{1-s^2}\abs v^2 .
\]
By \cref{lem:slice}(a), $\gamma(B)=u_s(y)\in(0,1)$, and $B$ is measurable, so
$\abs v\le\Iso(u_s(y))$ by the Gaussian first-moment bound \cref{lem:bathtub}(c). Squaring gives (a).

(b) and (c) follow from (a): in (b) take square roots, using $s\ge0$; in (c) divide by
$s^2\Iso(u_s(y))>0$, as $\varphi>0$.

(d) Put $Z=(s\ip uy-b)/\sqrt{1-s^2}$. By \cref{lem:ou-elementary}(c),
$\T s\ind H(x)=\Phi\bigl((s\ip ux-b)/\sqrt{1-s^2}\bigr)$, so $\T s\ind H(y)=\Phi(Z)$ and
$\Iso(\T s\ind H(y))=\varphi(Z)$, as $\Phiinv(\Phi(Z))=Z$. By $\Phi'=\varphi$
and \cref{lem:differentiation}(a), applicable as $H$ is measurable (\cref{lem:ou-elementary}(c)), $\pd{e_i}(\T s\ind H)(y)=\varphi(Z)\,s\ip u{e_i}/\sqrt{1-s^2}$,
and $\sum_{i<n}\ip u{e_i}^2=\abs u^2=1$.
\end{proof}

\section{A spectral gap for functions orthogonal to affine functions}\label{sec:spectral}

This section recalls the spectral gap of the Ornstein--Uhlenbeck semigroup for the quadratic form
$\chi_h(\tau)=\int h\,\T\tau h\,\dd\gamma$, where $n\in\N$ and $\gamma=\gamma_n$, and expands noise
stability to first order in the correlation. Part (b) of \cref{prop:spectral-gap} is the form applied
to $f=\ind H-\ind A$ in the proof of \cref{prop:small-correlation}.

\begin{proposition}\label{prop:spectral-gap}
Let $f\in\LG$ with $\int f\,\dd\gamma=0$.
\begin{enumerate}[label=(\alph*)]
\item Suppose that $\int\ip vx\,f(x)\,\dd\gamma(x)=0$ for every $v\in\R^n$. Then for every
$\tau\in[0,1]$, $\int f\,\T\tau f\,\dd\gamma\le\tau^2\int f^2\,\dd\gamma$, and for all $\rho,\sigma$
with $0\le\rho\le\sigma\le1$,
\[
\int f\,\T\rho f\,\dd\gamma\le\Bigl(\frac\rho\sigma\Bigr)^2\int f\,\T\sigma f\,\dd\gamma .
\]
\item Let $u\in\R^n$ with $\abs u=1$ and $M\in\R$, and suppose that
$\int\ip vx\,f(x)\,\dd\gamma(x)=M\ip vu$ for every $v\in\R^n$. Then for all $\rho,\sigma$ with
$0\le\rho\le\sigma\le1$,
\[
\int f\,\T\rho f\,\dd\gamma\le\rho M^2+\Bigl(\frac\rho\sigma\Bigr)^2\Bigl(\int f\,\T\sigma f\,\dd\gamma-\sigma M^2\Bigr)
\le\rho M^2+\Bigl(\frac\rho\sigma\Bigr)^2\int f\,\T\sigma f\,\dd\gamma ,
\]
and $\int f\,\T rf\,\dd\gamma\le r\int f^2\,\dd\gamma$ for every $r\in[0,1]$.
\end{enumerate}
\end{proposition}

Part (a) is the classical spectral gap of the Ornstein--Uhlenbeck semigroup on the orthogonal
complement of the affine functions, for functions of linear growth and with no dependence on the
dimension.

\begin{proof}[Proof of (b)]
The function $h=f-M\ip u\cdot$ lies in $\LG$ and, by $\int\ip vx\ip ux\,\dd\gamma(x)=\ip vu$ and the
vanishing mean of linear functionals, satisfies the hypotheses of (a). Since
$\T\tau f=\T\tau h+\tau M\ip u\cdot$ (\cref{lem:ou-elementary}(b)), the symmetry of $\T\tau$, the
hypothesis on $f$ with $v=u$ and $\abs u=1$, and $\int\ip ux\,h(x)\,\dd\gamma(x)=0$ give
$\chi_f(\tau)=\chi_h(\tau)+\tau M^2$ for $\tau\in[0,1]$. Hence, by (a) for $h$,
$\chi_f(\rho)\le\rho M^2+(\rho/\sigma)^2\bigl(\chi_f(\sigma)-\sigma M^2\bigr)\le\rho M^2+(\rho/\sigma)^2\chi_f(\sigma)$.
For the last claim take $\rho=r$ and $\sigma=1$: $\T1f=f$, so the first bound reads
$\chi_f(r)\le rM^2+r^2\bigl(\int f^2\,\dd\gamma-M^2\bigr)$. By the hypothesis with $v=u$,
$M=\int\ip ux\,f(x)\,\dd\gamma(x)$, and $\int\ip ux^2\,\dd\gamma(x)=1$, so $M^2\le\int f^2\,\dd\gamma$ by
the Cauchy--Schwarz inequality. As $0\le r^2\le r$, this gives
$\chi_f(r)\le rM^2+r\bigl(\int f^2\,\dd\gamma-M^2\bigr)=r\int f^2\,\dd\gamma$.
\end{proof}

\begin{lemma}\label{lem:first-order}
Let $n\in\N$, let $A\subseteq\R^n$ be measurable, $a=\gamma(A)$, and for $B\subseteq\R^n$ write
$z_B=\int_Bx\,\dd\gamma$.
\begin{enumerate}[label=(\alph*)]
\item For $0\le r\le1$,
$a^2+r\abs{z_A}^2\le\Stab rA\le a^2+r\abs{z_A}^2+r^2\bigl(a-a^2-\abs{z_A}^2\bigr)$.
\item Let $u\in\R^n$ and $b\in\R$ with $\gamma(\hs ub)=a$, put $H=\hs ub$ and
$\varepsilon(A)=\abs{z_H}^2-\abs{z_A}^2$, and let $0\le r\le1$. Then
$\abs{\Delta_r-r\,\varepsilon(A)}\le r^2(a-a^2)$.
\item Under the hypotheses of (b) on $A$, $u$ and $b$, $\Delta_r/r\to\varepsilon(A)$ as $r\to0^+$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $m=z_A$. We first show that for every $c\in\R$ and $v\in\R^n$,
\[
\int\ip vx\bigl(\ind A(x)-c\bigr)\,\dd\gamma(x)=\ip vm .
\]
Both products $\ip v\cdot\,\ind A$ and $c\ip v\cdot$ are integrable (\cref{lem:ou-elementary}(b)). The
integral of the first is $\ip vm$, since the Bochner integral commutes with the continuous linear map
$\ip v\cdot$, and that of the second is $c\int\ip vx\,\dd\gamma(x)=0$, linear functionals having mean $0$ under $\gamma$.

Put $g=\ind A-a$ and $h=g-\ip m\cdot$; both lie in $\LG$ by \cref{lem:ou-elementary}(b). Since $\abs r\le1$,
the polarisation identity of \cref{lem:bilinear}(a), applied to $\ind A$ and the constant $a$, gives
\[
\chi_g(r)=\Stab rA-2\int a\,\T r\ind A\,\dd\gamma+\int a\,\T ra\,\dd\gamma .
\]
By the symmetry of $\T r$ and $\T ra=a$ (\cref{lem:ou-elementary}(b)),
$\int a\,\T r\ind A\,\dd\gamma=\int\ind A\,\T ra\,\dd\gamma=a^2$, and $\int a\,\T ra\,\dd\gamma=a^2$. Hence
$\Stab rA=a^2+\chi_g(r)$.

By \cref{lem:ou-elementary}(b), $\T rg=\T rh+\T r\ip m\cdot=\T rh+r\ip m\cdot$, so for every $p\in\LG$
\[
\int p\,\T rg\,\dd\gamma=\int p\,\T rh\,\dd\gamma+r\int\ip mx\,p(x)\,\dd\gamma(x),
\]
all products being integrable. By the identity of the first paragraph with
$c=a$ and $v=m$, $\int\ip mx\,g(x)\,\dd\gamma(x)=\abs m^2$. For every $v\in\R^n$,
that identity and the covariance identity $\int\ip vx\ip mx\,\dd\gamma(x)=\ip vm$ give
$\int\ip vx\,h(x)\,\dd\gamma(x)=\ip vm-\ip vm=0$, and $\int h\,\dd\gamma=a-a-0=0$. Applying the last display to $p=g$, then the symmetry of $\T r$, then the last display to $p=h$, we obtain
\[
\chi_g(r)=\int h\,\T rg\,\dd\gamma+r\abs m^2=\chi_h(r)+r\int\ip mx\,h(x)\,\dd\gamma(x)+r\abs m^2=\chi_h(r)+r\abs m^2 .
\]
Pointwise
$g^2=(1-2a)\ind A+a^2$, so $\int g^2\,\dd\gamma=a-a^2$; and $h^2=g^2-\ip m\cdot\,g-\ip m\cdot\,h$, so
$\int h^2\,\dd\gamma=a-a^2-\abs m^2$. Finally $0\le\chi_h(r)$ by \cref{lem:ou-elementary}(b), and
$\chi_h(r)\le r^2\int h^2\,\dd\gamma$ by \cref{prop:spectral-gap}(a), whose hypotheses on $h$ were just
verified. Together, $\Stab rA=a^2+r\abs m^2+\chi_h(r)$ with
$0\le\chi_h(r)\le r^2(a-a^2-\abs m^2)$.

(b) The half-space $H$ is measurable (\cref{lem:ou-elementary}(c)) and $\gamma(H)=a$, so (a) applies to $H$
and to $A$ with the same $a$. The upper bound for $H$ and the lower bound for $A$ give
$\Delta_r-r\varepsilon(A)\le r^2(a-a^2-\abs{z_H}^2)\le r^2(a-a^2)$, and the lower bound for $H$ and the
upper bound for $A$ give $\Delta_r-r\varepsilon(A)\ge-r^2(a-a^2-\abs{z_A}^2)\ge-r^2(a-a^2)$.

(c) For $0<r<1$, (b) divided by $r$ gives
$\varepsilon(A)-r(a-a^2)\le\Delta_r/r\le\varepsilon(A)+r(a-a^2)$; both bounds tend to
$\varepsilon(A)$ as $r\to0^+$.
\end{proof}

\section{Semigroup interpolation and Borell's inequality}\label{sec:borell}

For a measurable set $A$ with $0<\gamma(A)<1$ and $\rho\in(0,1)$, the function $\Jint\rho A$ of \cref{def:interpolation}
interpolates between $\Jint\rho A(0)=\Lam(\rho,\gamma(A))$, the noise stability of a half-space of
measure $\gamma(A)$, and $\Jint\rho A(\sqrt\rho)=\Stab\rho A$. For $0<s<\sqrt\rho$, the derivative is
$-2s\sqrt{1-\rho}$ times the integral of the nonnegative integrand $\Iint\rho(s,\cdot)$, which vanishes
for half-spaces (\cref{prop:interpolation-derivative}); this gives Borell's inequality
(\cref{prop:borell}). The exact form of the derivative is used again in \cref{sec:comparison}, where two
interpolations at different correlations are compared.

Throughout this section $\ell$ and $\psi_r$ are as in \cref{sec:profile}.

\subsection{The interpolation}\label{sec:borell-alpha}

\begin{definition}\label{def:interpolation}
Let $n\in\N$ and $A\subseteq\R^n$, and write $u_s=\T s\ind A$. For $\rho,s\in\R$ put
$\alpha(s)=(\rho-s^2)/(1-s^2)$, $\ell_\rho(s)=\sqrt{1-\rho}\big/\sqrt{1+\rho-2s^2}$ and
\[
\Jint\rho A(s)=\int\Lam\bigl(\alpha(s),u_s(y)\bigr)\,\dd\gamma(y).
\]
For $\rho,s\in\R$ and $y\in\R^n$, with $Z=\Phiinv\bigl(u_s(y)\bigr)$,
\[
\Iint\rho(s,y)=\frac{\varphi\bigl(\ell_\rho(s)Z\bigr)\Bigl(\varphi(Z)-\dfrac{(1-s^2)\,\gradsq{u_s}y}{s^2\varphi(Z)}\Bigr)}
{(1-s^2)\sqrt{1+\rho-2s^2}} .
\]
\end{definition}

The function $\alpha$ depends on $\rho$, and $\Iint\rho(s,y)$ depends on $A$; each is written out
where the context does not fix it. Let $\rho\in(0,1)$ and $s\in[0,\sqrt\rho]$. Then $s^2\le\rho<1$, so
$\sqrt\rho<1$ and $s\in(-1,1)$, and $\alpha(s)\in[0,\rho]\subseteq(-1,1)$, as $\alpha(s)\le\rho$ is
equivalent to $\rho s^2\le s^2$. For every $\rho\in\R$, the function $\alpha$ has derivative
$-2s(1-\rho)/(1-s^2)^2$ at every $s\in(-1,1)$, by the quotient rule. Let moreover $A$ be measurable.
Since $\alpha(0)=\rho$ and $u_0\equiv\gamma(A)$ (\cref{lem:ou-elementary}(b)), $\Jint\rho A(0)=\Lam(\rho,\gamma(A))$
for every $\rho\in\R$. For $\rho\in(0,1)$ we have $\alpha(\sqrt\rho)=0$ and $u_{\sqrt\rho}(y)\in[0,1]$
(\cref{lem:ou-elementary}(b)), so $\Lam(0,u_{\sqrt\rho}(y))=u_{\sqrt\rho}(y)^2$ (\cref{lem:profile-calculus}(f)),
and $\Jint\rho A(\sqrt\rho)=\int u_{\sqrt\rho}^2\,\dd\gamma=\Stab\rho A$ by \cref{lem:ou-elementary}(c) with
$s=\sqrt\rho\in[0,1]$.

\begin{lemma}\label{lem:alpha}
Let $n\in\N$, let $A\subseteq\R^n$ be measurable with $0<\gamma(A)<1$, let $\rho\in(0,1)$, and write
$u_s=\T s\ind A$.
\begin{enumerate}[label=(\alph*)]
\item The function $\Jint\rho A$ is continuous on $[0,\sqrt\rho]$.
\item Let $s_0\in(0,\sqrt\rho)$, and put $\alpha_0=\alpha(s_0)$ and $Z(y)=\Phiinv(u_{s_0}(y))$. Then
$\Jint\rho A$ has derivative
\[
\int\Bigl(\psi_{\alpha_0}(Z(y))\cdot\frac{-2s_0(1-\rho)}{(1-s_0^2)^2}
+2\Phi\bigl(\ell(\alpha_0)Z(y)\bigr)\,\pd s u_s(y)\big|_{s=s_0}\Bigr)\dd\gamma(y)
\]
at $s_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
We use the facts on $\alpha$ stated after \cref{def:interpolation}, and the facts of the domination
paragraph of \cref{sec:derivatives-differentiation}: for $s\in(-1,1)$, $u_s(y)\in(0,1)$ for every $y$, the
function $(s,y)\mapsto u_s(y)$ is continuous, the space and time derivatives of $u_s$ are measurable in
$y$, and $\abs{\pd s u_s(y)}\le n\abs y/\sqrt{1-s^2}+2ns/(1-s^2)$ for $s\in(0,1)$.

(a) The integrand $y\mapsto\Lam(\alpha(s),u_s(y))$ is measurable with values in $[0,1]$
(\cref{lem:profile-calculus}(k), \cref{lem:ou-elementary}(b)). For fixed $y$ it is continuous in
$s\in[0,\sqrt\rho]$, since $s\mapsto(\alpha(s),u_s(y))$ is continuous with values in
$(-1,1)\times(0,1)$, where $\Lam$ is continuous (\cref{lem:profile-calculus}(e)). Dominated convergence
with the bound $1$ gives (a).

(b) For $s\in(0,\sqrt\rho)$ we have $s\in(-1,1)$, $s^2\le\rho$, $\alpha(s)\in[0,\rho]$ and
$u_s(y)\in(0,1)$ for every $y$. So for every $y$ the function $s\mapsto\Lam(\alpha(s),u_s(y))$ has
derivative the integrand of (b) with $s$ in place of $s_0$, by the chain rule
\cref{lem:profile-calculus}(b) together with the derivative of $\alpha$ and \cref{lem:differentiation}(c);
the function itself is measurable with values in $[0,1]$ as in (a), and at $s_0$ its derivative is
measurable in $y$, by \cref{lem:profile-calculus}(i), the continuity of $\Phi$, the Borel measurability of
$\Phiinv$ and the measurability of $y\mapsto\pd s u_s(y)$.
For the domination, $0\le\alpha(s)\le\rho$ and $s^2\le\rho$ give $0<\psi_{\alpha(s)}\le1/(2\pi\sqrt{1-\rho^2})$
(\cref{lem:profile-calculus}(g)) and $\abs{2s(1-\rho)/(1-s^2)^2}\le2/(1-\rho)^2$, and the bound on
$\pd s u_s$ with $1-\rho\le1-s^2$ and $s(1-\rho)\le1-s^2$ gives
$\abs{\pd s u_s(y)}\le n\abs y/\sqrt{1-\rho}+2n/(1-\rho)$. With $\abs{2\Phi}\le2$ the derivative is bounded by
$K+L\abs y$ with
\[
K=\frac1{2\pi\sqrt{1-\rho^2}}\cdot\frac2{(1-\rho)^2}+\frac{4n}{1-\rho},\qquad
L=\frac{2n}{\sqrt{1-\rho}},
\]
which is $\gamma$-integrable (\cref{lem:ou-elementary}(b)), and differentiation under the integral
sign gives (b).
\end{proof}

\subsection{The derivative of the interpolation}\label{sec:borell-derivative}

\begin{lemma}\label{lem:ibp}
Let $n\in\N$, let $A\subseteq\R^n$ be measurable with $0<\gamma(A)<1$, $s\in(0,1)$ and
$\sigma\in[0,1)$. Put $u_s=\T s\ind A$, $\ell=\ell(\sigma)$ and $Z(y)=\Phiinv(u_s(y))$. Then
\[
s\int2\Phi\bigl(\ell Z(y)\bigr)\,\pd s u_s(y)\,\dd\gamma(y)
=\int\frac{2\ell\,\varphi(\ell Z(y))}{\varphi(Z(y))}\,\gradsq{u_s}y\,\dd\gamma(y).
\]
\end{lemma}

\begin{proof}
Write $G_i(y)=\pd{e_i}u_s(y)$ for $i<n$, and put
\[
P(y)=2\Phi(\ell Z(y)),\qquad R(y)=\frac{2\ell\,\varphi(\ell Z(y))}{\varphi(Z(y))},\qquad
C=\frac s{\sqrt{1-s^2}} .
\]
Here $0\le\ell$, as $\ell(\sigma)=\sqrt{1-\sigma^2}/(1+\sigma)$ with $1+\sigma>0$, and $\ell\le1$
(\cref{lem:profile-slope}(b)); $u_s(y)\in(0,1)$, and $P$, $R$, $G_i$ and $\pdd{e_i}u_s$ are measurable, as
$\Phiinv$ is Borel measurable, by \cref{lem:ou-elementary}(b) and by the domination paragraph of
\cref{sec:derivatives-differentiation}. We have $\abs P\le2$, $\abs{G_i(y)}\le C\varphi(Z(y))\le C$ by
\cref{prop:gradient-bound}(b) and $\varphi\le\varphi(0)\le1/2$, and $\abs{\pdd{e_i}u_s(y)}\le2s^2/(1-s^2)$ by \cref{lem:slice}(c). The coefficient
$R$ can be unbounded where $\varphi(Z)$ is small, but the gradient bound supplies the factor
$\varphi(Z)^2$ that cancels it:
\[
0\le R(y)G_i(y)^2\le R(y)C^2\varphi(Z(y))^2=2\ell\,\varphi(\ell Z(y))\varphi(Z(y))C^2\le2C^2.
\]

Integration by parts along $e_i$. Fix $i<n$ and $y$. By \cref{lem:profile-calculus}(d) the function
$q\mapsto2\Phi(\ell\Phiinv(q))$ has derivative $2\ell\varphi(\ell\Phiinv(q))/\Iso(q)$ at
$q=u_s(y)\in(0,1)$, and $\theta\mapsto u_s(y+\theta e_i)$ has derivative $G_i(y)$ at $0$
(\cref{lem:differentiation}(a)); so $\theta\mapsto P(y+\theta e_i)$ has derivative $R(y)G_i(y)$
at $0$. Since $\theta\mapsto G_i(y+\theta e_i)$ has derivative $\pdd{e_i}u_s(y)$ at $0$
(\cref{lem:differentiation}(b), $\abs{e_i}=1$), the product rule shows that $\theta\mapsto(PG_i)(y+\theta e_i)$ has
derivative $R(y)G_i(y)^2+P(y)\pdd{e_i}u_s(y)$ at $0$. The function $PG_i$ is bounded by $2C$ and
this derivative by $2C^2+4s^2/(1-s^2)$. Gaussian integration by parts along a unit vector $e$ states
that $\int\ip ey\,F(y)\,\dd\gamma(y)=\int G\,\dd\gamma$ for bounded measurable $F,G$ such that
$\theta\mapsto F(y+\theta e)$ has derivative $G(y)$ at $0$ for every $y$; with $e=e_i$ it gives
\[
\int\ip{e_i}y\,P(y)G_i(y)\,\dd\gamma(y)=\int\bigl(R(y)G_i(y)^2+P(y)\pdd{e_i}u_s(y)\bigr)\dd\gamma(y).\tag{$\ast$}
\]

Summation. Multiplying the Ornstein--Uhlenbeck equation \cref{lem:differentiation}(d) by $P(y)$ gives,
for every $y$,
\[
s\,P(y)\,\pd s u_s(y)=\sum_{i<n}\ip{e_i}yP(y)G_i(y)-P(y)\Lap y u_s(y),\qquad
\Lap y u_s(y)=\sum_{i<n}\pdd{e_i}u_s(y).
\]
Every term on the right is $\gamma$-integrable: $\abs{\ip{e_i}yP(y)G_i(y)}\le2C\abs{\ip{e_i}y}$,
which is integrable as $\ip{e_i}\cdot$ is $\gamma$-integrable, and $P\,\pdd{e_i}u_s$ and $RG_i^2$ are measurable and
bounded. Integrating, using ($\ast$) for each $i$ and cancelling the terms
$\int P\,\pdd{e_i}u_s\,\dd\gamma$, we obtain
\[
s\int P(y)\,\pd s u_s(y)\,\dd\gamma(y)=\int R(y)\sum_{i<n}G_i(y)^2\,\dd\gamma(y)
=\int R(y)\,\gradsq{u_s}y\,\dd\gamma(y).\qedhere
\]
\end{proof}

\begin{proposition}\label{prop:interpolation-derivative}
Let $n\in\N$.
\begin{enumerate}[label=(\alph*)]
\item Let $A\subseteq\R^n$ be measurable with $0<\gamma(A)<1$, $\rho\in(0,1)$ and
$s\in(0,\sqrt\rho)$. Then $\Jint\rho A$ has derivative
\[
-2s\sqrt{1-\rho}\int\Iint\rho(s,y)\,\dd\gamma(y)
\]
at $s$.
\item Let $A\subseteq\R^n$ be measurable with $0<\gamma(A)<1$, $\rho\in\R$, $s\in(0,1)$ with
$1+\rho-2s^2>0$, and $y\in\R^n$. Then $\Iint\rho(s,y)\ge0$.
\item Let $u\in\R^n$ with $\abs u=1$, $b\in\R$, $\rho\in\R$, $s\in(0,1)$ and $y\in\R^n$. Then
$\Iint\rho(s,y)=0$ for the set $A=\hs ub$.
\end{enumerate}
\end{proposition}

\begin{proof}
We first record an algebraic identity. Let $\rho<1$, $s>0$, $s^2<1$, $1+\rho-2s^2>0$, and let
$Z,L,\Gamma\in\R$ with $\varphi(Z)>0$. Put $\alpha=\alpha(s)$. Then
\[
\frac{\varphi(Z)L}{\sqrt{1-\alpha^2}}\cdot\frac{-2s(1-\rho)}{(1-s^2)^2}
+\frac{2\ell_\rho(s)\,L\,\Gamma}{\varphi(Z)\,s}
=-2s\sqrt{1-\rho}\;\frac{L\bigl(\varphi(Z)-(1-s^2)\Gamma/(s^2\varphi(Z))\bigr)}{(1-s^2)\sqrt{1+\rho-2s^2}} .\tag{$\ast\ast$}
\]
Indeed, $(1-s^2)^2-(\rho-s^2)^2=(1-\rho)(1+\rho-2s^2)$ gives
$\sqrt{1-\alpha^2}=\sqrt{1-\rho}\sqrt{1+\rho-2s^2}/(1-s^2)$, and with this both sides expand to the same
two terms. With $1+\alpha=(1+\rho-2s^2)/(1-s^2)$ it also gives
$\ell(\alpha)=\sqrt{1-\alpha^2}/(1+\alpha)=\ell_\rho(s)$.

(a) Here $s^2<\rho<1$, so $\alpha=\alpha(s)\in[0,1)$ (\cref{sec:borell-alpha}) and
$\ell(\alpha)=\ell_\rho(s)$. Write $u_s=\T s\ind A$, $Z(y)=\Phiinv(u_s(y))$ and
$\Gamma(y)=\gradsq{u_s}y$. By \cref{lem:alpha}(b) the derivative of $\Jint\rho A$ at $s$ is
$\int(D_1+D_2)\,\dd\gamma$ with
\[
D_1(y)=\psi_\alpha(Z(y))\,\frac{-2s(1-\rho)}{(1-s^2)^2},\qquad
D_2(y)=2\Phi\bigl(\ell(\alpha)Z(y)\bigr)\,\pd s u_s(y),
\]
both integrable: they are measurable as in the proof of \cref{lem:alpha}(b), $D_1$ is bounded by
\cref{lem:profile-calculus}(g), and $\abs{D_2(y)}\le4ns/(1-s^2)+2n\abs y/\sqrt{1-s^2}$ by the bound on
the time derivative in the domination paragraph of \cref{sec:derivatives-differentiation}. With $R$ as in the
proof of \cref{lem:ibp} for $\sigma=\alpha$, \cref{lem:ibp} gives
$\int D_2\,\dd\gamma=\frac1s\int R\Gamma\,\dd\gamma$, where $R\Gamma$ is bounded by that proof. By
\cref{lem:profile-calculus}(h), $\psi_\alpha(Z)=\varphi(Z)\varphi(\ell_\rho(s)Z)/\sqrt{1-\alpha^2}$,
so with $Z=Z(y)$, $L=\varphi(\ell_\rho(s)Z)$ and $\Gamma=\Gamma(y)$ the functions $D_1(y)$ and
$R(y)\Gamma(y)/s$ are the two terms on the left of ($\ast\ast$), whose right side is
$-2s\sqrt{1-\rho}\,\Iint\rho(s,y)$ by \cref{def:interpolation}.

(b) Since $u_s(y)\in(0,1)$ (domination paragraph of \cref{sec:derivatives-differentiation}), we have $\Iso(u_s(y))=\varphi(Z)$, and
\cref{prop:gradient-bound}(c) says that the bracket in \cref{def:interpolation} is nonnegative; the
other factors are nonnegative and the denominator is positive.

(c) Let $H=\hs ub$ and $Z=\Phiinv(\T s\ind H(y))$. Since $0<\gamma(H)<1$ (\cref{lem:ou-elementary}(c)),
$\T s\ind H(y)\in(0,1)$ as in (b), so $\Iso(\T s\ind H(y))=\varphi(Z)$ and
\cref{prop:gradient-bound}(d) gives
$\gradsq{\T s\ind H}y=\frac{s^2}{1-s^2}\varphi(Z)^2$. As $\varphi(Z)>0$ and $s\neq0$, the bracket in
\cref{def:interpolation} is $\varphi(Z)-\varphi(Z)=0$.
\end{proof}

\subsection{Borell's inequality}\label{sec:borell-inequality}

Part (c) of the next proposition is Borell's noise stability inequality for one set
(\cref{sec:intro-context}); the proof given here derives it from
\cref{prop:interpolation-derivative}. For $\rho\in[0,1)$, part (b) identifies $\Lam(\rho,q)$ with
the noise stability of a half-space of measure $q$.

\begin{proposition}\label{prop:borell}
Let $n\in\N$.
\begin{enumerate}[label=(\alph*)]
\item Let $A\subseteq\R^n$ be measurable with $0<\gamma(A)<1$ and $\rho\in(0,1)$. Then
$\Jint\rho A$ is nonincreasing on $[0,\sqrt\rho]$, and $\Stab\rho A\le\Lam(\rho,\gamma(A))$.
\item Let $u\in\R^n$ with $\abs u=1$ and $b\in\R$. For $\rho\in(0,1)$,
$\Jint\rho{\hs ub}(\sqrt\rho)=\Jint\rho{\hs ub}(0)$. For $\rho\in[0,1)$,
$\Stab\rho{\hs ub}=\Lam\bigl(\rho,\Phibar(b)\bigr)$.
\item Let $A\subseteq\R^n$ be measurable, $u\in\R^n$ with $\abs u=1$, $b\in\R$ with
$\gamma(\hs ub)=\gamma(A)$, and $\rho\in[0,1)$. Then $\Stab\rho A\le\Stab\rho{\hs ub}$.
\item Let $B\subseteq\R^n$ be measurable and $\sigma\in(0,1)$. Then
$\Stab\sigma B\le\Lam(\sigma,\gamma(B))$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By \cref{lem:alpha} and \cref{prop:interpolation-derivative}(a),(b), $\Jint\rho A$ is
continuous on $[0,\sqrt\rho]$ with nonpositive derivative on $(0,\sqrt\rho)$, where $s\in(0,1)$ and
$1+\rho-2s^2>0$. By the mean value theorem it is nonincreasing, and
$\Stab\rho A=\Jint\rho A(\sqrt\rho)\le\Jint\rho A(0)=\Lam(\rho,\gamma(A))$ by the values at the
endpoints in \cref{sec:borell-alpha}.

(b) Let $H=\hs ub$; then $\gamma(H)=\Phibar(b)\in(0,1)$ (\cref{lem:ou-elementary}(c)). For
$\rho\in(0,1)$, \cref{prop:interpolation-derivative}(a),(c), applicable since
$s\in(0,\sqrt\rho)\subseteq(0,1)$, give derivative $0$ on $(0,\sqrt\rho)$, so $\Jint\rho H$ is
constant on $[0,\sqrt\rho]$ (\cref{lem:alpha}(a), mean value theorem), and
$\Stab\rho H=\Lam(\rho,\Phibar(b))$ by the values at the endpoints in \cref{sec:borell-alpha}. For
$\rho=0$, $\Stab0H=\gamma(H)^2=\Lam(0,\Phibar(b))$ by \cref{lem:ou-elementary}(c) and
\cref{lem:profile-calculus}(f).

(c) By \cref{lem:ou-elementary}(c), $\gamma(A)=\gamma(\hs ub)=\Phibar(b)\in(0,1)$, and by (b),
$\Stab\rho{\hs ub}=\Lam(\rho,\gamma(A))$. For $\rho=0$, $\Stab0A=\gamma(A)^2=\Lam(0,\gamma(A))$ by
\cref{lem:ou-elementary}(c) and \cref{lem:profile-calculus}(f); for $\rho>0$ the claim is (a).

(d) By \cref{lem:bilinear}(f), $\Stab\sigma B\le\gamma(B)$. If $0<\gamma(B)<1$, the claim is (a). If
$\gamma(B)\in\{0,1\}$, then $\Lam(\sigma,\gamma(B))=\gamma(B)$ by \cref{lem:profile-calculus}(a).
\end{proof}

\section{Proof of the comparison of deficits}\label{sec:comparison}

This section proves \cref{thm:comparison} by comparing the interpolations $\Jint\rho A$ and
$\Jint rA$ of \cref{def:interpolation} on $[0,\sqrt r]$. Their derivatives are $-2s\sqrt{1-\sigma}$ times the integrals of
$\Iint\sigma(s,\cdot)$, $\sigma\in\{\rho,r\}$ (\cref{prop:interpolation-derivative}(a)), whose integrands are built
from the same function $u_s=\T s\ind A$ and are compared pointwise in \cref{lem:integrand-comparison}.

\begin{lemma}\label{lem:integrand-comparison}
Let $n\in\N$ and let $A\subseteq\R^n$ be measurable.
\begin{enumerate}[label=(\alph*)]
\item For all $\rho,s\in\R$, the function $y\mapsto\Iint\rho(s,y)$ is measurable.
\item Let $0<\gamma(A)<1$, $\rho\in\R$ and $s\in(0,1)$ with $1+\rho-2s^2>0$. Then
\[
\Iint\rho(s,y)\le\frac1{(1-s^2)\sqrt{1+\rho-2s^2}}
\]
for every $y\in\R^n$, and $\Iint\rho(s,\cdot)$ is $\gamma$-integrable.
\item Let $0<\gamma(A)<1$, $r,\rho\in\R$ with $r\le\rho<1$, and $s\in(0,1)$ with $s^2\le r$. Then for every $y\in\R^n$,
\[
\frac{\Iint r(s,y)\sqrt{1-r}}{\sqrt{1+\rho-2r}}\le\Iint\rho(s,y).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
As in \cref{def:interpolation}, $u_s=\T s\ind A$ and $Z(y)=\Phiinv(u_s(y))$.

(a) The functions $u_s$, $\Phiinv$ and $y\mapsto\gradsq{u_s}y$ are measurable
(\cref{lem:ou-elementary}(b), the Borel measurability of $\Phiinv$, and the domination paragraph of
\cref{sec:derivatives-differentiation}) and $\varphi$ is continuous; $\Iint\rho(s,\cdot)$ is obtained from them by arithmetic operations.

(b) The subtracted term in the bracket of \cref{def:interpolation} is nonnegative, so the numerator
of $\Iint\rho(s,y)$ is at most $\varphi(\ell_\rho(s)Z(y))\varphi(Z(y))\le\varphi(0)^2\le1$,
as $\varphi\le\varphi(0)\le1/2$, and the denominator is positive. As $\Iint\rho(s,\cdot)\ge0$
(\cref{prop:interpolation-derivative}(b)), it is a bounded measurable function by (a), hence
$\gamma$-integrable.

(c) Since $0<s^2\le r\le\rho<1$, we have $1+\rho-2s^2\ge1+r-2s^2\ge1-s^2>0$. By
\cref{def:interpolation}, $\Iint r(s,y)$ and $\Iint\rho(s,y)$ contain the same $Z(y)$ and the same
bracket
\[
P=\varphi(Z(y))-\frac{(1-s^2)\,\gradsq{u_s}y}{s^2\varphi(Z(y))},
\]
which is nonnegative by \cref{prop:gradient-bound}(c), applicable because $u_s(y)\in(0,1)$
(domination paragraph of \cref{sec:derivatives-differentiation}). The correlation enters only through the factors
$\varphi(\ell_\sigma(s)Z(y))$ and $(1+\sigma-2s^2)^{-1/2}$, $\sigma\in\{r,\rho\}$, so it suffices to
compare these. First, $0\le\ell_\rho(s)\le\ell_r(s)$, because $\sqrt{1-\rho}\le\sqrt{1-r}$ and
$\sqrt{1+r-2s^2}\le\sqrt{1+\rho-2s^2}$; hence $\abs{\ell_\rho(s)Z(y)}\le\abs{\ell_r(s)Z(y)}$ and
$\varphi(\ell_r(s)Z(y))\le\varphi(\ell_\rho(s)Z(y))$, as $\varphi(y')\le\varphi(x')$ whenever $\abs{x'}\le\abs{y'}$. Second, put
$K=\sqrt{(1+\rho-2r)/(1-r)}$, where $1-r>0$ and $1+\rho-2r\ge1-r$. Here $s^2\le r$ is used again:
\[
(1+\rho-2r)(1+r-2s^2)-(1+\rho-2s^2)(1-r)=2(\rho-r)(r-s^2)\ge0,
\]
so $(1+r-2s^2)^{-1/2}\le K\,(1+\rho-2s^2)^{-1/2}$. Multiplying the two inequalities, which have
nonnegative sides, and then by $P/(1-s^2)\ge0$ gives $\Iint r(s,y)\le K\,\Iint\rho(s,y)$, which is the
claim, as $K=\sqrt{1+\rho-2r}/\sqrt{1-r}$.
\end{proof}

Integrating the derivative of \cref{prop:interpolation-derivative}(a) over $[0,\sqrt\rho]$ represents the
deficit itself. Let $A\subseteq\R^n$ be measurable with $0<\gamma(A)<1$, $u\in\R^n$ with $\abs u=1$,
$b\in\R$ with $\gamma(\hs ub)=\gamma(A)$, and $0\le\rho<1$. Then, with $H=\hs ub$,
\[
\frac{\Stab\rho H-\Stab\rho A}{\sqrt{1-\rho}}=\int_0^{\sqrt\rho}2s\int\Iint\rho(s,y)\,\dd\gamma(y)\,\dd s .
\]
Indeed, for $\rho=0$ both sides are $0$ by \cref{lem:ou-elementary}(c). For $\rho>0$, $\Jint\rho A$ is
continuous on $[0,\sqrt\rho]$ with $\Jint\rho A(0)=\Lam(\rho,\gamma(A))=\Stab\rho H$ and
$\Jint\rho A(\sqrt\rho)=\Stab\rho A$ (\cref{sec:borell-alpha} and \cref{prop:borell}(b)); its derivative on
$(0,\sqrt\rho)$ is given by \cref{prop:interpolation-derivative}(a) and is nonpositive by
\cref{prop:interpolation-derivative}(b), hence integrable, and the fundamental theorem of calculus gives
the identity after division by $-\sqrt{1-\rho}$.

\begin{proof}[Proof of \cref{thm:comparison}(a)]
By \cref{lem:ou-elementary}(c), $H=\hs ub$ is measurable and $\gamma(A)=\gamma(H)=\Phibar(b)\in(0,1)$,
and $\Delta_\rho\ge0$ by \cref{prop:borell}(c). If $r=0$, then $\Delta_0=\gamma(H)^2-\gamma(A)^2=0$
by \cref{lem:ou-elementary}(c), and the claim follows.

Let $r>0$, put $a=\sqrt{1-\rho}$, $c=\sqrt{1+\rho-2r}>0$ and
$\Theta=\Jint\rho A/a-\Jint rA/c$ on $[0,\sqrt r]\subseteq[0,\sqrt\rho]$. By \cref{lem:alpha}(a),
$\Theta$ is continuous. For $s\in(0,\sqrt r)$, \cref{prop:interpolation-derivative}(a) at $\rho$ and
at $r$ gives
\[
\Theta'(s)=-2s\Bigl(\int\Iint\rho(s,y)\,\dd\gamma(y)-\frac{\sqrt{1-r}}{\sqrt{1+\rho-2r}}\int\Iint r(s,y)\,\dd\gamma(y)\Bigr)\le0,
\]
where the integrals exist by \cref{lem:integrand-comparison}(b) and the sign follows by integrating
\cref{lem:integrand-comparison}(c). By the mean value theorem $\Theta(\sqrt r)\le\Theta(0)$. Here
$\Theta(0)=\Stab\rho H/a-\Stab rH/c$ by the value at $0$ in \cref{sec:borell-alpha} and
\cref{prop:borell}(b), and $\Theta(\sqrt r)\ge\Stab\rho A/a-\Stab rA/c$, because
$\Jint rA(\sqrt r)=\Stab rA$ by the value at $\sqrt r$ in \cref{sec:borell-alpha}, and
$\Jint\rho A$ is nonincreasing on $[0,\sqrt\rho]\ni\sqrt r$ (\cref{prop:borell}(a)), so
$\Jint\rho A(\sqrt r)\ge\Jint\rho A(\sqrt\rho)=\Stab\rho A$. Hence
$\Delta_r/c\le\Delta_\rho/a$; multiply by $ac>0$.
\end{proof}

\begin{proof}[Proof of \cref{thm:comparison}(b),(c)]
By \cref{prop:borell}(c), $\Delta_\rho\ge0$. (b) Since $\rho<1$, $1+\rho-2r\le2(1-r)$, so
$\sqrt{1+\rho-2r}\le\sqrt2\,\sqrt{1-r}$, and (b) follows from (a). (c) Since
$(1-r)^2-(1-\rho)(1+\rho-2r)=(\rho-r)^2$, we have $\sqrt{1-\rho}\,\sqrt{1+\rho-2r}\le1-r$. Multiplying
(a) by $\sqrt{1-\rho}$ and using $\Delta_\rho\ge0$ gives $(1-\rho)\Delta_r\le(1-r)\Delta_\rho$; divide by
$(1-r)(1-\rho)>0$. The last claim of (c) is the first for all $0\le r\le\rho<1$.
\end{proof}

\section{Increments of the half-space profile along the normal direction}\label{sec:increments}

By \cref{lem:ou-elementary}(c), for $r\in(-1,1)$, $\abs u=1$ and $H=\hs ub$, the smoothed indicator
$\T r\ind H$ takes at $x$ the value $L_r(\ip ux)$, with $L_r$ as in \cref{sec:defs-robust}.
\Cref{lem:increment-small} bounds the increments $\abs{L_r(\theta)-L_r(b)}$ along the normal direction
from above for every $r\in[0,1)$ (part (a)), from below for $0<r\le\rb$ (part (b)) and linearly from above
at $r=\sigb$ (part (c)), the last two at the scale $8(1+b)$ of the truncated first moment $\Dtr$; they are
used in \cref{sec:robust}.

\begin{lemma}\label{lem:increment-small}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $\rho\in[0,1)$, $W\ge1$ and $b,\theta\in\R$. Then
\[
\bigl\lvert L_\rho(\theta)-L_\rho(b)\bigr\rvert\le\frac{\min\bigl(\abs{\theta-b},W\bigr)}{\sqrt{1-\rho}} .
\]
\item Let $b\ge0$, $0<\rho\le\rb=2^{-12}(1+b)^{-2}$ and $\theta\in\R$. Then
\[
\frac{127}{128}\,\rho\,\varphi(b)\,\min\bigl(\abs{\theta-b},8(1+b)\bigr)\le\bigl\lvert L_\rho(\theta)-L_\rho(b)\bigr\rvert .
\]
\item Let $b\ge0$, $\sigma=\sigb=(4(1+b)^2)^{-1}$ and $\theta\in\R$ with $\abs{\theta-b}\le8(1+b)$. Then
\[
\bigl\lvert L_\sigma(\theta)-L_\sigma(b)\bigr\rvert\le42\,\sigma\,\varphi(b)\,\abs{\theta-b}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Since $\Phi'=\varphi$ and $0<\varphi\le\varphi(0)\le1/2$, the mean value inequality gives
$\abs{\Phi(x)-\Phi(y)}\le\abs{x-y}/2$ for all $x,y\in\R$. For all $\rho,b,c\in\R$ with $c>0$, the chain rule
shows that $\theta\mapsto\Phi((\rho\theta-b)/c)$ has derivative $(\rho/c)\,\varphi((\rho\theta-b)/c)$ at every
$\theta$, and this function is nondecreasing if $\rho\ge0$, as $\Phi$ is increasing. We use
$\varphi(y)=\varphi(b)e^{(b^2-y^2)/2}$ for $y,b\in\R$.

(a) Put $c=\sqrt{1-\rho^2}$, so that $c\ge\sqrt{1-\rho}>0$. If $\abs{\theta-b}\le W$, the arguments of
$\Phi$ in $L_\rho(\theta)$ and $L_\rho(b)$ differ by $\rho(\theta-b)/c$, so the increment is at most
$\rho\abs{\theta-b}/(2c)\le\abs{\theta-b}/\sqrt{1-\rho}$. If $\abs{\theta-b}\ge W$, the increment is
at most $1\le W/\sqrt{1-\rho}$, since $L_\rho$ takes values in $[0,1]$.

(b) Put $W=8(1+b)$, $c=\sqrt{1-\rho^2}$ and $k=\frac{127}{128}\rho\varphi(b)$. Here
$\rho\le\rho(1+b)^2\le2^{-12}$, so $1/2\le c^2\le1$. Let $t\in[b-W,b+W]$; then $-8(1+b)\le t\le9(1+b)$.
The number $(\rho t-b)^2-b^2(1-\rho^2)$ equals $\rho^2t^2-2\rho bt+\rho^2b^2$, and by $t^2\le81(1+b)^2$,
$-t\le8(1+b)$ and $b\le1+b$ its three terms are at most $81\cdot2^{-24}$, $2^{-8}$ and $2^{-24}$; as
$82\cdot2^{-24}+2^{-8}<2^{-7}$, it is at most $1/128$. For $y=(\rho t-b)/c$ this gives
$y^2-b^2=\bigl((\rho t-b)^2-b^2c^2\bigr)/c^2\le1/(128c^2)\le1/64$, so $e^x\ge1+x$ gives
$\varphi(y)\ge\frac{127}{128}\varphi(b)$, and the derivative $(\rho/c)\varphi(y)$ of $L_\rho$ at $t$ is at
least $k$, as $\rho/c\ge\rho$. By the mean value theorem $\abs{L_\rho(\theta)-L_\rho(b)}\ge k\abs{\theta-b}$
for $\abs{\theta-b}\le W$. If $\abs{\theta-b}>W$, then since $L_\rho$ is nondecreasing, the increment is
at least the increment from $b$ to the endpoint $b\pm W$ on the side of $\theta$, which is at least $kW$.

(c) Here $\sigma\le1/4$, so $c=\sqrt{1-\sigma^2}$ satisfies $c^2\ge15/16$, hence $c\ge1/2$. Let
$t\in[b-8(1+b),b+8(1+b)]$, so that $t\le9(1+b)$. Then
$b^2(1-\sigma^2)-(\sigma t-b)^2=2\sigma tb-(\sigma t)^2-(\sigma b)^2\le2\sigma tb$, and $tb\le9(1+b)^2$
(trivially if $t<0$), so this number is at most $18\sigma(1+b)^2=9/2$. For $y=(\sigma t-b)/c$ it follows
that $(b^2-y^2)/2=\bigl(b^2c^2-(\sigma t-b)^2\bigr)/(2c^2)\le\frac92\cdot\frac8{15}=\frac{12}5\le3$ when the
numerator is positive, so $e^3<21$ gives $\varphi(y)\le21\varphi(b)$, and the derivative $(\sigma/c)\varphi(y)$
of $L_\sigma$ at $t$ lies in $[0,42\sigma\varphi(b)]$, as $\sigma/c\le2\sigma$. The interval
$[b-8(1+b),b+8(1+b)]$ contains $\theta$ and $b$, and the mean value inequality gives the claim.
\end{proof}

\section{Proof of the robust inequality}\label{sec:robust}

This section proves \cref{thm:robust} in the notation of \cref{sec:defs-robust}, with $\gamma=\gamma_n$.
For $b\ge0$ and $u\in\R^n$ we write
\[
\omega(x)=\min\bigl(\abs{\ip ux-b},\,8B\bigr)\qquad(x\in\R^n),
\]
so that $\Dtr=\int\abs f\,\omega\,\dd\gamma$.

All scalar products integrated below are integrable by the linear-growth estimates of
\cref{lem:ou-elementary}(b). The vector-valued first moments exist by Gaussian integrability of the identity map.

We first reduce \cref{thm:robust} to sets of measure at most $1/2$. Let $A$, $u$, $t$, $b$ and $\rho$
satisfy the hypotheses of \cref{thm:robust} with $\gamma(A)>1/2$, and put $A'=A^{\mathrm c}$, $u'=-u$,
$b'=-b$ and $H'=\hs{u'}{b'}$. Since $\int x\,\dd\gamma=0$, we have $\int_{A'}x\,\dd\gamma=t\,u'$, and
$\gamma(H')=\Phibar(-b)=\Phi(b)=\gamma(A')<1/2$ by \cref{lem:ou-elementary}(c). The half-space
$H'=\{x:\ip ux\le b\}$ differs from $H^{\mathrm c}$ only on the hyperplane $\{x:\ip ux=b\}$, which is
$\gamma$-null as $\ip u\cdot$ has the law $\Nor$, so $\ind{H'}-\ind{A'}=-f$ almost everywhere and
$\T\rho\ind{H'}=1-\T\rho\ind H$ (\cref{lem:ou-elementary}(b) and \cref{lem:bilinear}(d)). Hence
$\gamma(A'\symdiff H')=\gamma(A\symdiff H)$, because $\abs{\ind C-\ind E}=\ind{C\symdiff E}$ for all
sets $C,E$; the deficits agree by $\Stab\rho{C^{\mathrm c}}=1-2\gamma(C)+\Stab\rho C$
(\cref{lem:bilinear}(e),(d)) and $\gamma(H)=\gamma(A)$; and the integrand defining $\eta$ for $A'$ is
$f\,\T\rho\ind H-f$ almost everywhere, so the two values of $\eta$ agree because
$\int f\,\dd\gamma=\gamma(H)-\gamma(A)=0$. As $\min(\gamma(A),1-\gamma(A))$ and $\abs b$ are unchanged as well,
\cref{thm:robust} for $A$ follows from \cref{thm:robust} for $A'$, a set of measure less than $1/2$; for
such sets it is proved in \cref{sec:robust-proof}.

\subsection{The truncated first moment}\label{sec:robust-moments}

\begin{lemma}\label{lem:first-moment}
Let $n\in\N$, $u\in\R^n$ with $\abs u=1$, and $b\ge0$. Put $F=\{x:8B\le\abs{\ip ux-b}\}$. In (b) and (d), let
$h\colon\R^n\to\R$ be measurable with $\abs{h(x)}\le1$ for all $x$.
\begin{enumerate}[label=(\alph*)]
\item For every $w\ge0$ with $bw\le1$,
$\gamma\bigl(\{x:\ip ux\in[b-w,b+w]\}\bigr)\le2e\,w\,\varphi(b)$.
\item If $d=\int\abs h\,\dd\gamma$ satisfies $d\le4\varphi(b)/B$, then
\[
d^2\le22\,\varphi(b)\int\abs{h(x)}\,\omega(x)\,\dd\gamma(x).
\]
\item $\displaystyle\int\ind F(x)\,(\ip ux-b)^2\,\dd\gamma(x)\le2^{-19}B\,\varphi(b)$.
\item If $M=\int\abs{h(x)}\,\abs{\ip ux-b}\,\dd\gamma(x)$ satisfies $M\le\varphi(b)$, then
\[
M^2\le\frac98\,\varphi(b)\int\abs{h(x)}\,\omega(x)\,\dd\gamma(x).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Throughout, $\ip u\cdot$ has the law $\Nor$, whose density is $\varphi$, and
$\varphi(y)=\varphi(x)e^{(x^2-y^2)/2}$ for $x,y\in\R$.

(a) The left side is $\int_{b-w}^{b+w}\varphi$. On this interval
$b^2-x^2=2b(b-x)-(b-x)^2\le2bw\le2$, so $\varphi(x)\le e\,\varphi(b)$.

(b) This is a layer-cake argument at the width $w=d/(11\varphi(b))$. The hypothesis gives $wB\le4/11$,
so $w\le8B$ and $bw\le1$. With $S=\{x:\ip ux\in[b-w,b+w]\}$ we have
$w\abs h-w\ind S\le\abs h\,\omega$ pointwise, since $\abs h\le1$ on $S$ and $\omega\ge w$ off $S$.
Integrating, and using (a) with $2e\le11/2$, which gives $\gamma(S)\le d/2$, we get
$w\,d/2\le\int\abs h\,\omega\,\dd\gamma$; multiplying by $22\varphi(b)$ gives the claim.

(c) The integral equals $\int_{\{x:8B\le\abs{x-b}\}}(x-b)^2\varphi(x)\,\dd x$. For $c\ge1$,
$\int_{(c,\infty)}x^2\varphi(x)\,\dd x=c\varphi(c)+\Phibar(c)\le(c+1)\varphi(c)$, by integration by parts and
Mills' inequality $\Phibar(c)\le2\varphi(c)/(1+c)$. Put $T=b+8B$ and $T'=8B-b=8+7b$, both at least $1$;
the domain is $(-\infty,b-8B]\cup[T,\infty)$. On $[T,\infty)$ we have $0\le x-b\le x$, so this part is at
most $(T+1)\varphi(T)=9B\varphi(T)$. The reflection $x\mapsto-x$ turns the other part into
$\int_{(T',\infty)}(x+b)^2\varphi(x)\,\dd x$, and $(x+b)^2\le2x^2$ for $x\ge T'\ge7b$, so it is at most
$2(T'+1)\varphi(T')\le18B\varphi(T')$. As $T^2-b^2\ge64$ and $T'^2-b^2\ge64$, we have
$\varphi(T),\varphi(T')\le e^{-24}\varphi(b)\le2^{-24}\varphi(b)$, and $27\cdot2^{-24}\le2^{-19}$.

(d) The weight $\omega$ agrees with $\abs{\ip u\cdot-b}$ off $F$, and the truncation level $8B$ is large
enough that the Gaussian tail beyond it contributes to $M$ only a negligible amount, measured by (c).
Write $\Dtr_h=\int\abs h\,\omega\,\dd\gamma$ and
$M_F=\int\ind F(x)\abs{h(x)}\abs{\ip ux-b}\,\dd\gamma(x)\ge0$. Off $F$, $\abs{\ip ux-b}=\omega(x)$, so
$0\le M-M_F\le\Dtr_h$; with $M-M_F\le M\le\varphi(b)$ this gives $(M-M_F)^2\le\varphi(b)\Dtr_h$. By
the Cauchy--Schwarz inequality for $\ind F\abs h$ and $\ind F\abs{\ip u\cdot-b}$ and by (c),
$M_F^2\le2^{-19}B\varphi(b)\int\ind F\abs h^2\,\dd\gamma\le2^{-22}\varphi(b)\Dtr_h$, since on $F$ we have
$\abs h^2\le\abs h$ and $\omega=8B$. By $(x+y)^2\le\frac{1025}{1024}x^2+1025y^2$,
\[
M^2\le\frac{1025}{1024}(M-M_F)^2+1025M_F^2\le\Bigl(\frac{1025}{1024}+\frac{1025}{2^{22}}\Bigr)\varphi(b)\Dtr_h
\le\frac98\varphi(b)\Dtr_h .
\qedhere
\]
\end{proof}

\subsection{The first-moment loss and the increments of the half-space profile}\label{sec:robust-increments}

Let $A\subseteq\R^n$ be measurable, $u\in\R^n$ with $\abs u=1$ and $b\in\R$, with $H=\hs ub$, $\theta$ and $f$
as in \cref{sec:defs-robust}. For every nondecreasing $g\colon\R\to\R$,
\[
f\,\bigl(g\circ\theta-g(b)\bigr)=\abs f\,\bigl\lvert g\circ\theta-g(b)\bigr\rvert ,
\]
because both factors on the left are $\ge0$ on $H$ and $\le0$ off $H$. Suppose that $\gamma(H)=\gamma(A)$,
so that $\int f\,\dd\gamma=0$, and let $0\le r<1$. Since $\T r\ind H=L_r\circ\theta$ (\cref{lem:ou-elementary}(c))
and $L_r$ is nondecreasing, the identity with $g=L_r$ gives
\begin{equation}\label{eq:eta-abs}
\eta_r=\int\abs{f(x)}\,\bigl\lvert L_r(\theta(x))-L_r(b)\bigr\rvert\,\dd\gamma(x).
\end{equation}
Let now $t\in\R$ with $\int_Ax\,\dd\gamma(x)=t\,u$, and drop the hypothesis $\gamma(H)=\gamma(A)$ for a
moment. The Bochner integral commutes with $\ip v\cdot$, and $\int_Hx\,\dd\gamma=\varphi(b)\,u$; hence for every
$v\in\R^n$,
\begin{equation}\label{eq:eta-pairing}
\int\ip vx\bigl(\ind H(x)-\ind A(x)\bigr)\,\dd\gamma(x)=\bigl(\varphi(b)-t\bigr)\ip vu .
\end{equation}
If $\gamma(H)=\gamma(A)$, the identity with $g$ the identity map gives $\abs f\,\abs{\theta-b}=\theta f-b f$,
and integrating with \eqref{eq:eta-pairing} at $v=u$ and $\int f\,\dd\gamma=0$ shows that the
first-moment loss $M=\varphi(b)-t$ of $A$ is the first moment of $\abs f$ about the hyperplane $\{\theta=b\}$:
\begin{equation}\label{eq:first-moment-loss}
M=\varphi(b)-t=\int\abs{\ind H(x)-\ind A(x)}\,\abs{\ip ux-b}\,\dd\gamma(x).
\end{equation}
In particular $t\le\varphi(b)$, and $\varphi(b)^2-t^2=M(\varphi(b)+t)$. Moreover $t=\varphi(b)$ if and
only if $\abs f\,\abs{\theta-b}=0$ almost everywhere, that is, as the hyperplane $\{\theta=b\}$ is
$\gamma$-null, if and only if $\gamma(A\symdiff H)=0$.

Finally, let $h\colon\R^n\to\R$ be measurable with $\abs{h(x)}\le1$ for all $x$, let $u\in\R^n$ and $b\ge0$.
Multiplying the pointwise bounds of \cref{lem:increment-small}(a) with $W=8B$ and (b) at $\theta=\ip ux$ by
$\abs{h(x)}$ and integrating gives, for $0\le r<1$ and for $0<r\le\rb$ respectively,
\[
\int\abs h\,\bigl\lvert L_r(\ip u\cdot)-L_r(b)\bigr\rvert\,\dd\gamma\le\frac1{\sqrt{1-r}}\int\abs h\,\omega\,\dd\gamma,
\qquad
\frac{127}{128}\,r\,\varphi(b)\int\abs h\,\omega\,\dd\gamma\le\int\abs h\,\bigl\lvert L_r(\ip u\cdot)-L_r(b)\bigr\rvert\,\dd\gamma .
\]

\subsection{The fixed correlation}\label{sec:robust-fixed}

\begin{proposition}\label{prop:fixed-correlation}
Let $n\in\N$, $b\ge0$, $\sigma=\sigb$ and $p=\Phibar(b)$. For every measurable $A\subseteq\R^n$ and every
$u\in\R^n$ with $\abs u=1$ and $\gamma(H)=\gamma(A)$,
\[
\int f\,\T\sigma f\,\dd\gamma\le232\,\sigma\,\varphi(b)\,\Dtr .
\]
Moreover:
\begin{enumerate}[label=(\alph*)]
\item For every $m\in\R$ with $0\le p-m\le1$ and $p-m\le2p$,
\[
\Lam(\sigma,p-m)-\Lam(\sigma,p)+m\cdot2\Phi\bigl(\ell(\sigma)\Phiinv(p)\bigr)\le16\,p\,\abs m .
\]
\item For every $A\subseteq\R^n$, every $u\in\R^n$ and every $x\in\R^n$ with $\abs{\ip ux-b}<8B$,
with $H=\hs ub$,
\[
\Bigl\lvert\bigl(\ind H(x)-\ind A(x)\bigr)\bigl(L_\sigma(\ip ux)-L_\sigma(b)\bigr)\Bigr\rvert
\le42\,\sigma\,\varphi(b)\,\abs{\ind H(x)-\ind A(x)}\,\omega(x).
\]
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of (a)]
By \cref{lem:profile-slope}(c) at $q=p$, the slope $2\Phi(\ell(\sigma)\Phiinv(p))$ lies in $[0,16p]$. If
$m\ge0$, \cref{lem:profile-slope}(d) with $q_1=p-m$, $q_2=p$ shows that the difference of values of
$\Lam(\sigma,\cdot)$ is at most $0$ and the slope term at most $16pm$; if $m\le0$, the same with
$q_1=p$, $q_2=p-m\le2p$ shows that the difference is at most $16p\abs m$ and the slope term at most $0$.
\end{proof}

\begin{proof}[Proof of (b)]
Multiply the bound $\abs{L_\sigma(\ip ux)-L_\sigma(b)}\le42\sigma\varphi(b)\abs{\ip ux-b}$ of
\cref{lem:increment-small}(c) by $\abs{\ind H(x)-\ind A(x)}$; here $\abs{\ip ux-b}=\omega(x)$.
\end{proof}

\begin{proof}[Proof of the main inequality]
Since $4B^2\ge4$, we have $0<\sigma\le1/4$. By \cref{lem:ou-elementary}(c), $p=\gamma(H)=\gamma(A)$.
Let
\[
F=\{x:8B\le\abs{\theta(x)-b}\},\quad P=(H\setminus A)\cap F,\quad Q=(A\setminus H)\cap F,\quad
R=(H\cap F)\cup(A\setminus F),
\]
all measurable, and put $f_1=\ind P-\ind Q$ and $f_0=f-f_1$. Checking the eight cases for the membership
of $x$ in $H$, $A$ and $F$ gives, for every $x$:
\begin{itemize}
\item $\ind R(x)=\ind H(x)-f_0(x)$;
\item $f_0(x)=0$ if $x\in F$, and $f_0(x)=f(x)$ if $x\notin F$;
\item $8B\bigl(\ind P(x)+\ind Q(x)\bigr)\le\abs{f(x)}\,\omega(x)$ (on $F$, $\omega(x)=8B$ and
$\abs f=1$ on $P\cup Q$; off $F$ the left side vanishes).
\end{itemize}
All of $f$, $f_0$, $f_1$, $\ind H$, $\ind P$, $\ind Q$ have linear growth.

The far part $f_1$ lives where $\omega$ takes its largest value $8B$, so its contribution is bounded by
the measures of $P$ and $Q$ alone (Step 2). The near part $f_0$ satisfies $\ind H-f_0=\ind R$, so Borell's
inequality for $R$ turns $\int f_0\,\T\sigma f_0\,\dd\gamma$ into a difference of values of $\Lam(\sigma,\cdot)$
(Step 3), which part (a) controls together with the slope term, while part (b) controls the increment of
$L_\sigma$ across the window $\abs{\theta-b}<8B$ (Step 4).

Step 1. Since $f=f_0+f_1$ and $\sigma\in[0,1]$, \cref{lem:bilinear}(b) gives
\[
\int f\,\T\sigma f\,\dd\gamma\le2\int f_0\,\T\sigma f_0\,\dd\gamma+2\int f_1\,\T\sigma f_1\,\dd\gamma .
\]

Step 2 (the far part). By \cref{lem:bilinear}(a) for $\ind P$ and $\ind Q$,
\[
\int f_1\,\T\sigma f_1\,\dd\gamma=\Stab\sigma P-2\int\ind Q\,\T\sigma\ind P\,\dd\gamma+\Stab\sigma Q
\le\Stab\sigma P+\Stab\sigma Q,
\]
since $\ind Q\ge0$ and $\T\sigma\ind P\ge0$ (\cref{lem:ou-elementary}(b)). As $\gamma(P),\gamma(Q)\le p$,
Borell's inequality (\cref{prop:borell}(d)) and \cref{lem:profile-slope}(d) with $q_1=0$, together with
$\Lam(\sigma,0)=0$, give $\Stab\sigma P\le\Lam(\sigma,\gamma(P))\le16p\,\gamma(P)$, and likewise for $Q$. Hence
\[
\int f_1\,\T\sigma f_1\,\dd\gamma\le16p\bigl(\gamma(P)+\gamma(Q)\bigr).
\]

Step 3 (the near part as a deficit). By \cref{lem:bilinear}(a) for $\ind H$ and $f_0$, and since
$\ind H-f_0=\ind R$,
\[
\Stab\sigma R=\Stab\sigma H-2\int f_0\,\T\sigma\ind H\,\dd\gamma+\int f_0\,\T\sigma f_0\,\dd\gamma .
\]
Here $\Stab\sigma H=\Lam(\sigma,p)$ by \cref{prop:borell}(b), and $\Stab\sigma R\le\Lam(\sigma,\gamma(R))$ by
\cref{prop:borell}(d). Put $m=\int f_0\,\dd\gamma$. Then $\gamma(R)=p-m$, and $m=\gamma(Q)-\gamma(P)$
since $\int f\,\dd\gamma=0$. As $R\subseteq H\cup A$, $0\le p-m\le\min(1,2p)$, so part (a) applies to $m$.

Step 4. By \cref{lem:ou-elementary}(c), $\T\sigma\ind H=L_\sigma\circ\theta$, so
\[
\int f_0\,\T\sigma\ind H\,\dd\gamma=\int f_0\,\bigl(L_\sigma\circ\theta-L_\sigma(b)\bigr)\,\dd\gamma+L_\sigma(b)\,m ,
\]
and $2L_\sigma(b)=2\Phi(\ell(\sigma)\Phiinv(p))$: indeed $p=\Phibar(b)=\Phi(-b)$ and $\Phiinv(\Phi(-b))=-b$,
so the right side is $2\Phi(-\ell(\sigma)b)$, and with $c=\sqrt{1-\sigma^2}>0$ we have
$\ell(\sigma)=c/(1+\sigma)=(1-\sigma)/c$, hence $-\ell(\sigma)b=(\sigma b-b)/c$. Since $f_0=0$ on $F$ and
$f_0=f$ off $F$, part (b) gives $f_0\,(L_\sigma\circ\theta-L_\sigma(b))\le42\sigma\varphi(b)\abs f\,\omega$
pointwise, hence $\int f_0(L_\sigma\circ\theta-L_\sigma(b))\,\dd\gamma\le42\sigma\varphi(b)\Dtr$. With Step 3
and part (a),
\begin{align*}
\int f_0\,\T\sigma f_0\,\dd\gamma
&=\Stab\sigma R-\Stab\sigma H+2\int f_0\,\T\sigma\ind H\,\dd\gamma\\
&\le\Lam(\sigma,p-m)-\Lam(\sigma,p)+m\cdot2\Phi\bigl(\ell(\sigma)\Phiinv(p)\bigr)
+2\int f_0\,\bigl(L_\sigma\circ\theta-L_\sigma(b)\bigr)\,\dd\gamma\\
&\le16p\abs m+84\,\sigma\varphi(b)\Dtr .
\end{align*}

Step 5. We have $\abs m\le\gamma(P)+\gamma(Q)$, and integrating the third pointwise fact above gives
$8B(\gamma(P)+\gamma(Q))\le\Dtr$. With Mills' inequality $p\le2\varphi(b)/B$ this yields
$p(\gamma(P)+\gamma(Q))\le\varphi(b)\Dtr/(4B^2)=\sigma\varphi(b)\Dtr$.

Step 6. By Steps 1, 2, 4 and 5,
\[
\int f\,\T\sigma f\,\dd\gamma\le64\,p\bigl(\gamma(P)+\gamma(Q)\bigr)+168\,\sigma\varphi(b)\Dtr\le232\,\sigma\varphi(b)\Dtr .
\qedhere
\]
\end{proof}

\subsection{Small correlations}\label{sec:robust-small}

\begin{proposition}\label{prop:small-correlation}
Let $n\in\N$, let $A\subseteq\R^n$ be measurable, $u\in\R^n$ with $\abs u=1$, $t\ge0$ with
$\int_Ax\,\dd\gamma(x)=t\,u$, $b\ge0$ with $\gamma(H)=\gamma(A)$, and $0<r\le\rb$. Then
\begin{enumerate}[label=(\alph*)]
\item $\displaystyle\int f\,\T rf\,\dd\gamma\le\frac32\,\eta_r$;
\item $\eta_r/2\le\Delta_r$ and $\frac{127}{256}\,r\,\varphi(b)\,\Dtr\le\Delta_r$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $\sigma=\sigb$, so that $r/\sigma=4rB^2\le2^{-10}$ and $0<r\le\sigma<1$, and let $M=\varphi(b)-t$ be
the first-moment loss. Since $f\in\LG$ (\cref{lem:ou-elementary}(b)), $\int f\,\dd\gamma=0$ and
$\int\ip vxf(x)\,\dd\gamma(x)=M\ip vu$ for every $v$ by \eqref{eq:eta-pairing}, \cref{prop:spectral-gap}(b) gives
\[
\int f\,\T rf\,\dd\gamma\le rM^2+\Bigl(\frac r\sigma\Bigr)^2\int f\,\T\sigma f\,\dd\gamma .
\]
By \eqref{eq:first-moment-loss} and $t\ge0$, $M=\int\abs f\,\abs{\theta-b}\,\dd\gamma\le\varphi(b)$, so
\cref{lem:first-moment}(d) gives $M^2\le\frac98\varphi(b)\Dtr$. By \cref{prop:fixed-correlation} and
$r/\sigma\le2^{-10}$, the second term is at most $232\,(r/\sigma)\,r\varphi(b)\Dtr\le\frac{232}{1024}r\varphi(b)\Dtr$.
Hence $\int f\,\T rf\,\dd\gamma\le\frac{1384}{1024}r\varphi(b)\Dtr$. On the other hand, \eqref{eq:eta-abs} and
the integrated lower increment bound of \cref{sec:robust-increments} for $h=f$ give
\[
\eta_r\ge\frac{127}{128}\,r\varphi(b)\Dtr ,
\]
so $\frac32\eta_r\ge\frac{1524}{1024}r\varphi(b)\Dtr\ge\int f\,\T rf\,\dd\gamma$.

(b) By the polarisation identity $\Delta_r=2\eta_r-\int f\,\T rf\,\dd\gamma$ (\cref{lem:bilinear}(c))
and (a), $\Delta_r\ge\eta_r/2$, and $\eta_r/2\ge\frac{127}{256}r\varphi(b)\Dtr$ by the lower bound for
$\eta_r$ above.
\end{proof}

For balanced partitions into $k\ge2$ cells near the simplex partition, van Rijn bounds the deficit below by
$c$ times his score loss for every $0<c<2/k$ at correlations $0<\rho\le\rho_0$, with $\rho_0$ and the size of
the neighbourhood depending on $k$ and $c$ and not evaluated \cite[Proposition~6.1, p.~8]{vanRijn2026}.
\Cref{prop:small-correlation} gives the explicit scale $\rb$ and holds for sets of every measure.

\subsection{Proof of the robust inequality}\label{sec:robust-proof}

\begin{proof}[Proof of \cref{thm:robust}]
By the reduction at the beginning of this section we may assume $\gamma(A)\le1/2$. Let $A$, $u$, $t$, $b$
and $\rho$ be as in \cref{thm:robust} with $a=\gamma(A)\in(0,1/2]$, and put $\Delta=\Delta_\rho$ and
$\eta=\eta_\rho$.

Step 1. Since $\gamma(H)=\Phibar(b)=a\le1/2$ (\cref{lem:ou-elementary}(c)) and $\Phibar(0)=1/2$, with $\Phi$
increasing, we have $b\ge0$, $1+\abs b=B$ and $\min(a,1-a)=a=p$.

Step 2 (proof of (ii)). This is \cref{lem:bilinear}(g), as $\rho\in[0,1]$.

Step 3. By \eqref{eq:eta-abs} and the integrated upper increment bound of \cref{sec:robust-increments}
for $h=f$, $0\le\eta\le\Dtr/q$ with $q=\sqrt{1-\rho}$.

Step 4. Let $d=\gamma(A\symdiff H)=\int\abs f\,\dd\gamma$. Since $d\le2p\le4\varphi(b)/B$ by Mills' inequality,
\cref{lem:first-moment}(b) for $h=f$ gives $d^2\le22\varphi(b)\Dtr$.

It remains to prove (i) and (iii), which by Step 1 read
$2^{-20}pB^{-1}(1-\rho)\eta\le\Delta$ and $2^{-20}q\min(\rho,B^{-2})d^2\le\Delta$.

Step 5 (the case $\rho\le\rb$). By \cref{prop:small-correlation}(b) with $r=\rho$,
$\eta/2\le\Delta$ and $\frac{127}{256}\rho\varphi(b)\Dtr\le\Delta$. As $pB^{-1}(1-\rho)\le1$, (i) follows
from the first bound. As $q\min(\rho,B^{-2})\le\rho$, Step 4 gives
$2^{-20}q\min(\rho,B^{-2})d^2\le2^{-20}\cdot22\,\rho\varphi(b)\Dtr$, and (iii) follows from the second bound.

Step 6 (the case $\rho>\rb$). Here $0<\rb<\rho<1$. The bound is taken at the small correlation $\rb$,
where \cref{prop:small-correlation} applies, and carried up to $\rho$ by \cref{thm:comparison}(b), at the cost
of the factor $\sqrt{1-\rho}$ and of the factor $\rb$, which is of order $B^{-2}$. By \cref{prop:small-correlation}(b)
with $r=\rb$, $\frac{127}{256}\rb\varphi(b)\Dtr\le\Delta_{\rb}$. By \cref{thm:comparison}(b) with $r=\rb$, and as
$\Delta\ge0$ (\cref{prop:borell}(c)) and $\sqrt2\sqrt{1-\rb}\le\frac32$,
$q\,\Delta_{\rb}\le\frac32\Delta$. Multiplying the first inequality by $q$ and using $\rb=2^{-12}B^{-2}$, we obtain
\[
K\,q\,B^{-2}\varphi(b)\Dtr\le\Delta,\qquad K=\frac23\cdot\frac{127}{256}\cdot2^{-12}.
\]
For (i): by Mills' inequality, $pB^{-1}\le2\varphi(b)B^{-2}$, and with $q\eta\le\Dtr$ (Step 3),
$2^{-20}pB^{-1}(1-\rho)\eta=2^{-20}pB^{-1}q\,(q\eta)\le2^{-19}qB^{-2}\varphi(b)\Dtr$. For (iii): by
$\min(\rho,B^{-2})\le B^{-2}$ and Step 4, $2^{-20}q\min(\rho,B^{-2})d^2\le22\cdot2^{-20}qB^{-2}\varphi(b)\Dtr$.
Both right sides are at most $K\,qB^{-2}\varphi(b)\Dtr\le\Delta$, since $K=127/(3\cdot2^{19})\ge22\cdot2^{-20}$.
\end{proof}

\section{The barycentre deficit}\label{sec:barycentre}

This section proves \cref{thm:barycentre} and the optimality of its power of the logarithm, with
$\gamma=\gamma_n$. Throughout, $n\in\N$ and $A\subseteq\R^n$ is measurable; for $u\in\R^n$ and $b\in\R$ we
use $H=\hs ub$, $\theta$, $f$, $L_r$, $\eta_r$ and $\Delta_r$ as in \cref{sec:defs-robust}, each statement
saying whether it assumes $\abs u=1$, and for measurable $B\subseteq\R^n$ we write $z_B=\int_Bx\,\dd\gamma$.
If $\abs u=1$, then $z_H=\varphi(b)\,u$, so that $\varepsilon(A)=\abs{z_H}^2-\abs{z_A}^2=\varphi(b)^2-\tau^2$
whenever $z_A=\tau u$ with $\tau\in\R$.

The proof bounds $\eta_r$ from below by the first moment of $\abs f$ about the hyperplane $\{\theta=b\}$,
truncated at a free level $R$ (\cref{lem:truncated-moment}). The level is chosen from the barycentre deficit
itself, so that the part of the first moment beyond it is at most half of the whole, and
\cref{prop:small-correlation}(b) turns the bound on $\eta_r$ into one on $\Delta_r$ for $r\le\rb$.
\Cref{thm:comparison}(b) carries it to every $\rho<1$, complements give $b<0$, and a rotation of $H$ to the
direction of $z_A$ removes the hypothesis on that direction. The tail sets $\Abar t$ of the second part of
\cref{thm:barycentre} are collected in \cref{lem:tail-family}, which is used again in \cref{sec:counterexample}.

\begin{lemma}\label{lem:truncated-moment}
\begin{enumerate}[label=(\alph*)]
\item For all $u\in\R^n$, $b\in\R$ and $R\ge0$, the function $x\mapsto\abs{f(x)}\min(\abs{\ip ux-b},R)$ has
linear growth. If moreover $\abs u=1$, $b\ge0$, $\gamma(H)=\gamma(A)$, $0<r<1$ and $R>0$, then
\[
\varphi(b+1)\,\min(r,R^{-1})\int\abs f\,\min(\abs{\theta-b},R)\,\dd\gamma\le\eta_r .
\]
\item If $\abs u=1$ and $0\le b\le R$, then
$\int\abs f\,\abs{\theta-b}\,\dd\gamma\le\int\abs f\,\min(\abs{\theta-b},R)\,\dd\gamma+2\varphi(R-b)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The function is measurable, as $\abs f\in\LG$ (\cref{lem:ou-elementary}(b)) and
$x\mapsto\min(\abs{\ip ux-b},R)$ is continuous, and bounded by $R$, as $\abs f\le1$ and
$0\le\min(\abs{\ip ux-b},R)\le R$ for $R\ge0$; so it lies in $\LG$ by \cref{lem:ou-elementary}(b).

For the inequality we first bound the increments of $\Phi$ and of $L_r$ from below on a window of width $1$.
Let $y_0\in\R$ with $\abs{y_0}\le b$. Every point $x$ of $I=[y_0-1,y_0+1]$ has $\abs x\le b+1$, so
$\Phi'(x)=\varphi(x)\ge\varphi(b+1)$, and the mean value inequality gives
$\varphi(b+1)(x'-x)\le\Phi(x')-\Phi(x)$ for all $x\le x'$ in $I$. Applying this to $y_0$ and $y$ in their
order if $\abs{y-y_0}\le1$, and to $y_0$ and $y_0\pm1$ otherwise, as $\Phi$ is increasing, we obtain
$\varphi(b+1)\min(\abs{y-y_0},1)\le\abs{\Phi(y)-\Phi(y_0)}$ for every $y\in\R$. Now put
$c=\sqrt{1-r^2}\in(0,1]$ and $y_0=(rb-b)/c$, so that $L_r(b)=\Phi(y_0)$ and $L_r(s)=\Phi(y)$ with
$y=(rs-b)/c$. Since $(1-r)^2\le1-r^2$, we have $1-r\le c$ and $\abs{y_0}=(1-r)b/c\le b$. Moreover
$\abs{y-y_0}=r\abs{s-b}/c\ge r\abs{s-b}$, so for every $s\in\R$
\[
\varphi(b+1)\min(r\abs{s-b},1)\le\abs{L_r(s)-L_r(b)} .
\]

Under the further hypotheses, $\eta_r=\int\abs f\,\abs{L_r(\theta)-L_r(b)}\,\dd\gamma$ by \eqref{eq:eta-abs}.
Pointwise, $\min(r,R^{-1})\min(\abs{\theta-b},R)\le\min(r\abs{\theta-b},1)$, since the product on the left is
at most $r\abs{\theta-b}$ and at most $R^{-1}R=1$. By the last display at $s=\theta(x)$, $\varphi(b+1)$
times the right side is at most $\abs{L_r(\theta)-L_r(b)}$. Multiplying by $\abs f$ and integrating, all
integrands being in $\LG$ by the first claim and \cref{lem:ou-elementary}(b), gives the inequality.

(b) Put $c=R-b\ge0$. Pointwise $\abs{\theta-b}\le R+(\theta-c)^++(-\theta-c)^+$: for $\theta\ge b$,
$\theta-b-R=\theta-c-2b\le\theta-c$, and for $\theta<b$, $b-\theta-R=-\theta-c$. Hence, as $0\le\abs f\le1$,
\[
\abs f\,\abs{\theta-b}\le\abs f\,\min(\abs{\theta-b},R)+(\theta-c)^++(-\theta-c)^+ ,
\]
trivially where $\abs{\theta-b}\le R$, and where $\abs{\theta-b}>R$ because then
$\abs f\,\abs{\theta-b}\le\abs fR+(\abs{\theta-b}-R)$. Integrating, by \cref{lem:bathtub}(a) for $u$ and for
$-u$ each of the two positive parts has integral $\varphi(c)-c\,\Phibar(c)\le\varphi(c)$, as $c\ge0$.
\end{proof}

\begin{lemma}\label{lem:tail-family}
Let $\Hz$, $\Abar t$ and $\varepsilon(t)$ be as in \cref{thm:barycentre}, with $\gamma=\gamma_1$, and for
$\sigma,t\in\R$ put $\Delta_\sigma(t)=\Stab\sigma\Hz-\Stab\sigma{\Abar t}$. For $n\in\N$, $u\in\R^n$ with
$\abs u=1$ and $t>0$ let $A_t$ and $\Delta_\sigma(A_t)$ be as in \cref{sec:intro-mn}.
\begin{enumerate}[label=(\alph*)]
\item For every $t\in\R$, $\Abar t$ is measurable. Let $t>0$. Then $\gamma(\Hz)=\gamma(\Abar t)=1/2$, and
$A_t$ is measurable with $\gamma_n(A_t)=1/2$. For $n=1$ and $u=e_0$,
$\Abar t\symdiff A_t=\{x\in\R^1:x_0=t\}$, $\gamma_1(\Abar t\symdiff A_t)=0$, and
$\Delta_\sigma(t)=\Delta_\sigma(A_t)$ for every $\sigma\in\R$.
\item Let $t>0$. Then $\int_{\Hz}x\,\dd\gamma=\varphi(0)\,e_0$,
$\int_{\Abar t}x\,\dd\gamma=\bigl(\varphi(0)-2\varphi(t)\bigr)\,e_0$,
$\int_{A_t}x\,\dd\gamma_n=\bigl(\varphi(0)-2\varphi(t)\bigr)\,u$ and
$\varepsilon(t)=4\varphi(t)\bigl(\varphi(0)-\varphi(t)\bigr)$. If $t\ge2$, then
$\varphi(t)\le\varepsilon(t)\le2\varphi(t)$.
\item Let $t>0$. Then $\Abar t\symdiff\Hz=\{x:x_0\in(t,\infty)\cup(-\infty,-t]\}$,
$\gamma(\Abar t\symdiff\Hz)=2\,\Nor\bigl((t,\infty)\bigr)$ and $\Nor\bigl((t,\infty)\bigr)\le\varphi(t)/t$; and
$A_t\symdiff\hs u0=\hs ut\cup\hs{-u}t$ with $\gamma_n(A_t\symdiff\hs u0)=2\bigl(1-\Phi(t)\bigr)$.
\item For $t>0$ and $0\le r<1$,
$\Delta_r(A_t)\ge2\bigl(1-\Phi(t)\bigr)\bigl(2\Phi(rt)-1-r\bigr)$. For $t\ge2$ and $0\le r\le2\varphi(t)$,
$r\varphi(t)/2\le\Delta_r(t)$.
\item Let $t>0$. For $0\le\rho\le1$, $\Delta_\rho(t)\le4\,\Nor\bigl((t,\infty)\bigr)$, and
$\Delta_r(t)/r\to\varepsilon(t)$ as $r\to0^+$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $x\in\R^1$ we have $\ip{e_0}x=x_0$ and $\abs{e_0}=1$, so $\Hz=\{x:x_0\ge0\}$ and, for measurable
$S\subseteq\R$, $\gamma\{x:x_0\in S\}=\Nor(S)$, as $\ip{e_0}\cdot$ has the law $\Nor$; in particular
hyperplanes $\{x:x_0=c\}$ are $\gamma$-null. Recall $\int_{\hs vc}x\,\dd\gamma_n=\varphi(c)\,v$ and
$\gamma_n(\hs vc)=\Phibar(c)$ for $\abs v=1$ and $c\in\R$ (\cref{lem:ou-elementary}(c)).

(a) $\Abar t=\{x:x_0\in S\}$ for the Borel set $S=[0,t]\cup(-\infty,-t]$. Let $t>0$. A point of
$\hs{-u}t$ has $\ip ux\le-t<0$, so it is not in $\hs u0$, and $\hs ut\subseteq\hs u0$. So $A_t$ is the
disjoint union of $\hs u0\setminus\hs ut$ and $\hs{-u}t$, it is measurable, and
$\gamma_n(A_t)=\Phibar(0)-\Phibar(t)+\Phibar(t)=1/2$. For $n=1$ and $u=e_0$,
$A_t=\{x:x_0\in[0,t)\cup(-\infty,-t]\}$, so $\Abar t\symdiff A_t=\{x:x_0=t\}$, which is null; hence
$\gamma(\Abar t)=\gamma_1(A_t)=1/2=\Phibar(0)=\gamma(\Hz)$. For $\sigma\in(-1,1)$ the noise stabilities of
$\Abar t$ and $A_t$ agree by \cref{lem:bilinear}(e). Otherwise $1-\sigma^2\le0$, so
$\sqrt{1-\sigma^2}=0$ under the conventions of \cref{app:lean} and $\T\sigma g(x)=g(\sigma x)$ by
\cref{def:ou}, and the integrands $\ind B(x)\ind B(\sigma x)$ for $B=\Abar t$
and $B=A_t$ agree outside the null set $\{x:x_0\in\{t,t/\sigma\}\}$.

(b) The first identity is the formula recalled above. For $A_t$, additivity over the disjoint unions of (a)
gives $\int_{A_t}x\,\dd\gamma_n=\varphi(0)u-\varphi(t)u+\varphi(t)(-u)$. For $n=1$ and $u=e_0$ the null set
$\Abar t\symdiff A_t$ does not change the integral, and $\abs{ce_0}^2=c^2$ gives
$\varepsilon(t)=\varphi(0)^2-\bigl(\varphi(0)-2\varphi(t)\bigr)^2=4\varphi(t)\bigl(\varphi(0)-\varphi(t)\bigr)$.
Let $t\ge2$. Since $\pi\le4$, $\varphi(0)=1/\sqrt{2\pi}\ge1/3$, and
$\varphi(t)=\varphi(0)e^{-t^2/2}\le\varphi(0)e^{-2}\le\varphi(0)/4$. Hence
$\varphi(0)-\varphi(t)\ge3\varphi(0)/4\ge1/4$, and $\varphi(0)-\varphi(t)\le\varphi(0)\le1/2$; multiply by
$4\varphi(t)>0$.

(c) A point with $x_0\in[0,t]$ lies in both $\Abar t$ and $\Hz$; a point of $\Abar t$ outside $\Hz$ has
$x_0\le-t$, and every point with $x_0\le-t$ is such a point; a point of $\Hz$ outside $\Abar t$ has
$x_0>t$, and conversely. The sets $(t,\infty)$ and $(-\infty,-t]$ are disjoint, and
$\Nor\bigl((-\infty,-t]\bigr)=\Phi(-t)=\Phibar(t)=\Nor\bigl((t,\infty)\bigr)$. Moreover
$t\,\Nor\bigl((t,\infty)\bigr)=\int_{(t,\infty)}t\varphi(s)\,\dd s\le\int_{(t,\infty)}s\varphi(s)\,\dd s=\varphi(t)$,
as $(-\varphi)'(s)=s\varphi(s)$ and $\varphi(s)\to0$ as $s\to\infty$. In the same way a point lies in exactly
one of $A_t$ and $\hs u0$ if and only if $\ip ux\ge t$ or $\ip ux\le-t$; these two half-spaces are
disjoint, and each has measure $\Phibar(t)=1-\Phi(t)$.

(d) Let $t>0$, $0\le r<1$, $H=\hs u0$, $f=\ind H-\ind{A_t}$, $\eta_r=\int f\,\T r\ind H\,\dd\gamma_n$ and
$Q=1-\Phi(t)$. First, $(\Phi(rt)-1/2)\,\gamma_n(A_t\symdiff H)\le\eta_r$. Indeed, by (a) and
\eqref{eq:eta-abs} with $b=0$, $\eta_r=\int\abs f\,\abs{L_r(\ip ux)-1/2}\,\dd\gamma_n$ with
$L_r(s)=\Phi(rs/\sqrt{1-r^2})$, and $\abs f=\ind{A_t\symdiff H}$. Let $c_r=\sqrt{1-r^2}\in(0,1]$. If
$\ip ux\ge t$, then $r\ip ux/c_r\ge rt$, so $L_r(\ip ux)-1/2\ge\Phi(rt)-1/2$. If $\ip ux\le-t$, then
$r\ip ux/c_r\le-rt$ and $1/2-L_r(\ip ux)\ge1/2-\Phi(-rt)=\Phi(rt)-1/2$. By (c) the integrand is at least
$(\Phi(rt)-1/2)\ind{A_t\symdiff H}$ at every point; integrate. Next, $\int f\,\dd\gamma_n=0$ by (a), $f\in\LG$
(\cref{lem:ou-elementary}(b)), and by (b) and \eqref{eq:eta-pairing} with $b=0$,
$\int\ip vx\,f(x)\,\dd\gamma_n(x)=2\varphi(t)\ip vu$ for every $v\in\R^n$. Since $f^2=\ind{A_t\symdiff H}$,
the last claim of \cref{prop:spectral-gap}(b) and (c) give $\int f\,\T rf\,\dd\gamma_n\le r\gamma_n(A_t\symdiff H)=2rQ$.
By \cref{lem:bilinear}(c), $\Delta_r(A_t)=2\eta_r-\int f\,\T rf\,\dd\gamma_n$, and by the first step and (c),
$\eta_r\ge2(\Phi(rt)-1/2)Q$. Hence $\Delta_r(A_t)\ge4(\Phi(rt)-1/2)Q-2rQ=2Q(2\Phi(rt)-1-r)$.

For the second claim let $t\ge2$ and $0\le r\le2\varphi(t)$. Then $r\le2\varphi(0)\le1$, and by (a) and (b),
\cref{lem:first-order}(b) applies to $\Abar t$, $u=e_0$ and $b=0$ with $a=1/2$ and gives
$\Delta_r(t)\ge r\varepsilon(t)-r^2/4$. By (b), $r\varepsilon(t)\ge r\varphi(t)$, and $r^2/4\le r\varphi(t)/2$ as
$r\le2\varphi(t)$.

(e) Let $0\le\rho\le1$. By (a) and \cref{lem:bilinear}(i) with $B=\Abar t$ and $C=\Hz$,
$\Delta_\rho(t)\le2\gamma(\Abar t\symdiff\Hz)$, and (c) gives the bound. By (a),
$\gamma(\Hz)=\gamma(\Abar t)$, so \cref{lem:first-order}(c) with $A=\Abar t$, $u=e_0$ and $b=0$ gives
$\Delta_r(t)/r\to\varepsilon(t)$ as $r\to0^+$.
\end{proof}

\begin{proof}[Proof of \cref{thm:barycentre}]
First part. Write $z_A=\tau v$ with $\abs v=1$ and $\tau\ge0$: if $z_A=0$, take $v=u$ and $\tau=0$, and
otherwise $v=z_A/\abs{z_A}$ and $\tau=\abs{z_A}$. Put $H_v=\hs vb$. Then
$\gamma(H_v)=\Phibar(b)=\gamma(H)=\gamma(A)$, $\abs{z_{H_v}}^2=\varphi(b)^2=\abs{z_H}^2$, and
$\Stab\rho{H_v}=\Lam(\rho,\Phibar(b))=\Stab\rho H$ by \cref{prop:borell}(b). So both sides of the inequality
are unchanged when $u$ is replaced by $v$, and we may assume $z_A=\tau u$ with $\tau\ge0$; then
$\varepsilon(A)=\varphi(b)^2-\tau^2$. If $\rho=0$, the left side is $0$, as $\lfac{\varepsilon(A)}\ge0$ and so
$\min\bigl(0,\lfac{\varepsilon(A)}\bigr)=0$, and the right side is $\ge0$ by \cref{prop:borell}(c). Let $0<\rho<1$.

Next we may assume $b\ge0$. If $b<0$, put $A'=A^{\mathrm c}$, $u'=-u$, $b'=-b>0$ and $H'=\hs{u'}{b'}$. As in
the reduction at the beginning of \cref{sec:robust}: $z_{A'}=\tau u'$, since $z_A+z_{A'}=\int x\,\dd\gamma=0$;
$\gamma(H')=\Phibar(-b)=\Phi(b)=1-\gamma(H)=\gamma(A')$; and $H'$ agrees with $H^{\mathrm c}$ up to the
$\gamma$-null hyperplane $\{\theta=b\}$, so that by \cref{lem:bilinear}(e),(d) and $\gamma(H)=\gamma(A)$,
\[
\Stab\rho{H'}-\Stab\rho{A'}=\bigl(1-2\gamma(H)+\Stab\rho H\bigr)-\bigl(1-2\gamma(A)+\Stab\rho A\bigr)=\Delta_\rho .
\]
As $\varphi(b')=\varphi(b)$, $e^{-b'}=e^{-\abs b}$ and $1+b'=1+\abs b$, the claim for $A'$, $u'$, $\tau$, $b'$ is
the claim for $A$, $u$, $\tau$, $b$.

So let $b\ge0$, put $\varepsilon=\varphi(b)^2-\tau^2$, and let $M=\varphi(b)-\tau$ be the first-moment loss. By
\eqref{eq:first-moment-loss}, $M=\int\abs f\,\abs{\theta-b}\,\dd\gamma\ge0$, so $0\le\tau\le\varphi(b)$,
$\varepsilon\ge0$ and $\varepsilon=M(\varphi(b)+\tau)\le2\varphi(b)M$; and $\Delta_\rho\ge0$ by
\cref{prop:borell}(c). If $\varepsilon=0$, the left side is $0$. Let $\varepsilon>0$, put $\ell=\log(e/\varepsilon)$
and $K_0=e^{-b-1/2}/(16(1+b))$. As $\varepsilon\le\varphi(b)^2\le\varphi(0)^2\le1/4$, we have $\ell\ge1$ and
$\lfac{\varepsilon}=\ell^{-1/2}$.

Step 1 (small correlations). Let $0<r\le\rb=2^{-12}(1+b)^{-2}$; we show
$K_0\min(r,\ell^{-1/2})\,\varepsilon\le\Delta_r$. Note $r<1$. Put $R=b+\sqrt{2\ell}>0$. Then
$\varphi(R-b)=\varphi(0)e^{-\ell}=\varphi(0)\,\varepsilon/e$: at this level the Gaussian density used to bound
the omitted first moment is $\varphi(0)\varepsilon/e$. Let $P=\int\abs f\,\min(\abs{\theta-b},R)\,\dd\gamma$. By
\cref{lem:truncated-moment}(b), $M\le P+2\varphi(0)\varepsilon/e$. Since $e\ge2$, $\varepsilon\le2\varphi(b)M$ and
$\varphi(0)\varphi(b)\le\varphi(0)^2\le1/4$,
\[
2\varphi(0)\,\varepsilon/e\le\varphi(0)\,\varepsilon\le2\varphi(0)\varphi(b)M\le M/2 ,
\]
so $P\ge M/2$: the truncation loses at most half of the first moment. As $\sqrt{2\ell}\le2\sqrt\ell$ and
$b\le b\sqrt\ell$, we have $R\le2(1+b)\sqrt\ell$. Let $m=\min(r,\ell^{-1/2})\ge0$. Then
$m/(2(1+b))\le r$ and $m/(2(1+b))\le(2(1+b)\sqrt\ell)^{-1}\le R^{-1}$, so $m/(2(1+b))\le\min(r,R^{-1})$. By
\cref{lem:truncated-moment}(a) with this $R$, $\varphi(b+1)\min(r,R^{-1})\,P\le\eta_r$, and by
\cref{prop:small-correlation}(b), which applies as $\tau\ge0$ and $r\le\rb$, $\eta_r/2\le\Delta_r$. Finally
$\varphi(b+1)=\varphi(b)e^{-b-1/2}$, and with $\varepsilon\le2\varphi(b)M$,
\[
K_0\,m\,\varepsilon
\le\frac12\,\varphi(b+1)\,\frac m{2(1+b)}\,\frac M2
\le\frac12\,\varphi(b+1)\min(r,R^{-1})\,P\le\frac{\eta_r}2\le\Delta_r .
\]

Step 2 (every correlation). Put $x=\ell^{-1/2}$ and $r_0=\rb\in(0,1]$. Then
$K_0r_0/\sqrt2=e^{-b}e^{-1/2}(1+b)^{-3}/(2^{16}\sqrt2)$, and $2^{-18}\cdot2^{16}\sqrt2=\sqrt2/4\le1/2\le e^{-1/2}$,
the last by $1+s\le e^s$; hence $2^{-18}e^{-b}(1+b)^{-3}\le K_0r_0/\sqrt2$, and it suffices to show
$K_0r_0\sqrt{1-\rho}\,\min(\rho,x)\,\varepsilon/\sqrt2\le\Delta_\rho$. If $\rho\le r_0$, Step 1 with $r=\rho$
gives $K_0\min(\rho,x)\,\varepsilon\le\Delta_\rho$, and $K_0r_0\sqrt{1-\rho}/\sqrt2\le K_0$. If $\rho>r_0$, the
bound is taken at the small correlation $r_0$ and carried up to $\rho$. Step 1 with $r=r_0$ gives
$K_0\min(r_0,x)\,\varepsilon\le\Delta_{r_0}$, and $r_0\min(\rho,x)\le\min(r_0,x)$ since $\min(\rho,x)\le\rho<1$
and $r_0\le1$; so $K_0r_0\min(\rho,x)\,\varepsilon\le\Delta_{r_0}$. By \cref{thm:comparison}(b) with $r=r_0$, and
as $\Delta_\rho\ge0$, $\sqrt{1-\rho}\,\Delta_{r_0}\le\sqrt2\,\sqrt{1-r_0}\,\Delta_\rho\le\sqrt2\,\Delta_\rho$.
Multiplying the previous bound by $\sqrt{1-\rho}$ and dividing by $\sqrt2$ gives the claim; this step is the
source of the factor $\sqrt{1-\rho}$.

Second part. We use \cref{lem:tail-family}. Let $t\ge2$. By \cref{lem:tail-family}(a), $\Abar t$ is
measurable and $\gamma_1(\Abar t)=1/2$, and by (b), $\varepsilon(t)\ge\varphi(t)>0$. Let $0\le\rho<1$. By (e),
(c) and (b),
\[
\Stab\rho\Hz-\Stab\rho{\Abar t}\le4\,\Nor\bigl((t,\infty)\bigr)\le4\varphi(t)/t\le4\,\varepsilon(t)/t .
\]
It remains to show $t^{-1}\le\lfac{\varepsilon(t)}$. Since $2\pi<6.3<e^2$, by $\pi<3.15$ and $e>2.718$, we
have $\sqrt{2\pi}\le e$ and hence $\varphi(t)\ge e^{-1-t^2/2}$. Then
$e^{t^2}\varepsilon(t)\ge e^{t^2}\varphi(t)\ge e^{t^2/2-1}\ge e$, as $t^2\ge4$, that is,
$\log(e/\varepsilon(t))\le t^2$. On the other hand $\varepsilon(t)\le2\varphi(t)\le2\varphi(0)\le1<e$ by (b), so
$\log(e/\varepsilon(t))>0$, and $0<\sqrt{\log(e/\varepsilon(t))}\le t$ gives $t^{-1}\le\lfac{\varepsilon(t)}$.
Finally, for $t>0$, $\varepsilon(t)=4\varphi(t)\bigl(\varphi(0)-\varphi(t)\bigr)$ by (b), which tends to $0$ as
$t\to\infty$ because $\varphi(t)\to0$.
\end{proof}

\begin{proof}[Proof of the optimality of the power $-1/2$]
Let $\alpha<1/2$, $c>0$ and $0\le\rho<1$. For $t\ge2$ put $\ell(t)=\log\bigl(e/\varepsilon(t)\bigr)$. By
\cref{lem:tail-family}(b), $0<\varepsilon(t)\le2\varphi(t)=2\varphi(0)e^{-t^2/2}\le e^{-t^2/2}$, so
$e/\varepsilon(t)\ge e^{t^2/2}$ and $\ell(t)\ge t^2/2\ge2$. Hence $\ell(t)\to\infty$ as $t\to\infty$, and, as
$1/2-\alpha>0$, there is $T\ge2$ with $\ell(t)^{1/2-\alpha}>4/c$ for all $t\ge T$. For such $t$, since
$\ell(t)>0$, $\ell(t)^{1/2-\alpha}=\sqrt{\ell(t)}\,\ell(t)^{-\alpha}$, so $4<c\sqrt{\ell(t)}\,\ell(t)^{-\alpha}$;
multiplying by $\varepsilon(t)/\sqrt{\ell(t)}>0$ and using the upper bound of \cref{thm:barycentre},
\[
\Stab\rho\Hz-\Stab\rho{\Abar t}\le4\,\varepsilon(t)\,\lfac{\varepsilon(t)}=\frac{4\,\varepsilon(t)}{\sqrt{\ell(t)}}
<c\,\varepsilon(t)\,\ell(t)^{-\alpha}.
\qedhere
\]
\end{proof}

\subsection{The tail example and the failure of comparison}\label{sec:counterexample}

This subsection proves \cref{thm:counterexample}. Parts (a) and (d) concern the sets $A_t$ of
\cref{sec:intro-mn} and parts (b) and (c) the sets $\Abar t$ of \cref{thm:barycentre}; we use the notation and
the facts of \cref{lem:tail-family}, by whose part (a) the two families have the same deficits for $n=1$ and
$u=e_0$. Both proofs bound the deficit at a small correlation $r$ from below by \cref{lem:tail-family}(d) and the
deficit at a fixed larger correlation from above by a multiple of the tail mass $\Nor((t,\infty))$. In (a) the
two bounds are of the same order and $k(r)\to0$ decides; in (b) and (c) the upper bound $4\varphi(t)/t$ is
smaller than the lower bound $\Delta_r(t)/r\ge\varphi(t)/2$ by a factor of order $t$.

\begin{proof}[Proof of \cref{thm:counterexample}]
(a) Let $H=\hs u0$ and $Q=1-\Phi(t)$ for $t>0$. Put $\rho=\min(\delta/2,1/2)$, so that $0<\rho<\delta$,
$\rho\le1/2$ and $k(\rho)>0$. Put $c=\Phi(1)-1/2$, which is positive as $\Phi$ is strictly increasing with
$\Phi(0)=1/2$, and $\varepsilon=c\,k(\rho)/(4(\abs K+1))>0$. Since $k(r)\to0$ as $r\to0^+$ and $k>0$ on
$(0,\delta)$, there is $\delta'\in(0,\delta]$ with $0<k(r)<\varepsilon$ for every $r\in(0,\delta')$. Put
$r=\min(\delta'/2,\rho/2,c)$ and $t=r^{-1}$. Then $0<r<\delta'$, $r<\rho<1$, $r\le c$, $rt=1$, and $t\ge2$
because $r\le\rho/2\le1/4$. By \cref{lem:tail-family}(a) and \cref{prop:borell}(c), $\Delta_\rho(A_t)\ge0$, and
by \cref{lem:bilinear}(i) and \cref{lem:tail-family}(c), $\Delta_\rho(A_t)\le2\gamma(A_t\symdiff H)=4Q$. By
\cref{lem:tail-family}(d) with $rt=1$, $\Delta_r(A_t)\ge2Q(2c-r)\ge2cQ$. Hence
\[
K\Delta_\rho(A_t)\,k(r)\le(\abs K+1)\Delta_\rho(A_t)\,k(r)\le4(\abs K+1)Q\,k(r)<4(\abs K+1)Q\varepsilon
=cQ\,k(\rho)<2cQ\,k(\rho)\le\Delta_r(A_t)\,k(\rho),
\]
and dividing by $k(r)\,k(\rho)>0$ gives the first claim. For the second, take $K=1$: if the function were
nondecreasing on $(0,1)$, then $r<\rho$ would give $\Delta_r(A_t)/k(r)\le\Delta_\rho(A_t)/k(\rho)$.

(b) Since $k(r)=O(r)$ as $r\to0^+$ and $k(r)>0$ for all sufficiently small $r>0$, there are $K>0$ and
$r_0>0$ with $0<k(r)\le Kr$ for every $r\in(0,r_0)$. Put $M=\abs{C/k(\rho)}$ and $T=\max(2,8MK+1)$, and let
$t\ge T$; then $t\ge2$ and $t>8MK$. By \cref{lem:tail-family}(a), $\Abar t$ is measurable with
$\gamma(\Abar t)=\gamma(\hs{e_0}0)$, and $\abs{e_0}=1$, so \cref{prop:borell}(c) gives $\Delta_\rho(t)\ge0$. By
\cref{lem:tail-family}(e),(c), $\Delta_\rho(t)\le4\varphi(t)/t$. Hence, as $\varphi(t)>0$ and
$8MK\varphi(t)<t\varphi(t)$,
\[
\frac{C\Delta_\rho(t)}{k(\rho)}=\frac C{k(\rho)}\,\Delta_\rho(t)\le M\Delta_\rho(t)\le\frac{4M\varphi(t)}t
<\frac{\varphi(t)}{2K}.
\]
Put $r_1=\min\bigl(r_0,2\varphi(t)\bigr)>0$ and let $r\in(0,r_1)$. By \cref{lem:tail-family}(d),
$\Delta_r(t)\ge r\varphi(t)/2>0$, and $0<k(r)\le Kr$, so $\Delta_r(t)/k(r)\ge(r\varphi(t)/2)/(Kr)=\varphi(t)/(2K)$.
Together with the display this proves (b).

(c) Since $k(r)/r\to1$ as $r\to0^+$, there is $r_0>0$ with $1/2<k(r)/r<2$, hence $0<k(r)<2r$, for every
$r\in(0,r_0)$. Thus $k(r)>0$ for all sufficiently small $r>0$ and $k(r)=O(r)$ as $r\to0^+$. Choose $\rho$
with $0<\rho<\min(\delta,1,r_0)$; then $k(\rho)>0$. Part (b) with $C=1$ gives $T$ such that for every
$t\ge T$ there is $r_1>0$ with $\Delta_\rho(t)/k(\rho)<\Delta_r(t)/k(r)$ for every $r\in(0,r_1)$. Let
$t\ge T$ and take $r\in\bigl(0,\min(r_1,\rho)\bigr)$. Then $0<r<\rho<\delta$, and if
$\sigma\mapsto\Delta_\sigma(t)/k(\sigma)$ were nondecreasing on $(0,\delta)$, we would have
$\Delta_r(t)/k(r)\le\Delta_\rho(t)/k(\rho)$, a contradiction.

(d) Suppose $k$ and $K$ have the three properties. The second at $a=1/2$, with the constant $1/2$ in the
definition of $o(\rho)$, gives $\delta>0$ with $\abs{k(r,1/2)-r}\le r/2$ for $r\in(0,\delta)$, hence
$0<r/2\le k(r,1/2)\le2r$ there; in particular $k(r,1/2)\to0$ as $r\to0^+$. Let $u=e_0\in\R^1$. Part (a)
with $n=1$ and the function $r\mapsto k(r,1/2)$ gives $t\ge2$ and $0<r<\rho<1$ with
$K\cdot\bigl(\Delta_\rho(A_t)/k(\rho,1/2)\bigr)<\Delta_r(A_t)/k(r,1/2)$. For $\sigma\in[0,1)$,
$\Lam(\sigma,1/2)=\Stab\sigma{\hs u0}$ by \cref{prop:borell}(b) and \cref{lem:sheppard}(e), and
$A_t\subseteq\R^1$ is measurable with $\gamma_1(A_t)=1/2$ by \cref{lem:tail-family}(a); so the third property
with $a=1/2$ and $m=1$ gives the opposite inequality. The first property is not used. If $k$ has the first
two properties and the quotients of the last claim are nondecreasing on $(0,1)$, then $k$ and $K=1$ have the
three properties, which proves the last claim.
\end{proof}

\section{Sharpness at every Gaussian measure}\label{sec:sharpness}

This section proves \cref{thm:sharp}, the sharpness statements stated after it, and \cref{prop:layers}. For
$\sigma\in\R$ we write $s_\sigma=\sqrt{1-\sigma^2}$, and $N_2=\Nor\otimes\Nor$ is the product measure on $\R\times\R$.

\subsection{Epigraphs in the plane}

The sets $A(\varepsilon,c)$ of \cref{thm:sharp} are epigraphs over the coordinate $x_1$ of $\R^2$, where
$\gamma=\gamma_2$. For a continuous $p\colon\R\to\R$ let $E_p=\{x\in\R^2:p(x_1)\le x_0\}$. For $b\in\R$ and
$\rho\in(-1,1)$ put $I_b(v)=\int_b^v\Phi\bigl((\rho t-b)/s_\rho\bigr)\varphi(t)\,\dd t$ for $v\in\R$ (an oriented
integral; $I_b$ depends on $\rho$, which is fixed whenever $I_b$ is used). For $\varepsilon,c\in\R$ let
$q_{\varepsilon,c}(y)=\varepsilon(y^2-1)+c$, so that $A(\varepsilon,c)=E_p$ with $p=b+q_{\varepsilon,c}$. The next
lemma reduces every quantity of \cref{thm:sharp} for an epigraph to integrals over $\Nor$ and $N_2$ and expands them to
second order.

\begin{lemma}\label{lem:expansions}
Let $b\in\R$ and $H=\hs{e_0}b\subseteq\R^2$.
\begin{enumerate}[label=(\alph*)]
\item Let $p\colon\R\to\R$ be continuous. Then $E_p$ is measurable,
\begin{gather*}
\gamma(E_p)=\int\Phibar(p(y))\,\dd\Nor(y),\qquad
\int_{E_p}x_0\,\dd\gamma(x)=\int\varphi(p(y))\,\dd\Nor(y),\\
\int_{E_p}x_1\,\dd\gamma(x)=\int\Phibar(p(y))\,y\,\dd\Nor(y),\qquad
\gamma(E_p\symdiff H)=\int\abs{\Phi(p(y))-\Phi(b)}\,\dd\Nor(y),
\end{gather*}
and if $\rho\in(-1,1)$, then $\int(\ind H-\ind{E_p})\,\T\rho\ind H\,\dd\gamma=\int I_b(p(y))\,\dd\Nor(y)$.
\item Let $\rho\in(-1,1)$ and $s=s_\rho$, let $h\colon\R\to\R$ be continuous with $\abs h^3$ $\Nor$-integrable, and let
$E=\{x\in\R^2:b+h(x_1)\le x_0\}$. Then $\Stab\rho H-\Stab\rho E=2\int I_b(b+h(y))\,\dd\Nor(y)-\mathcal B$, where
\[
\mathcal B=\int\int_b^{b+h(\rho y+sz)}\Bigl(\Phi\Bigl(\frac{\rho t-b}s\Bigr)-\Phi\Bigl(\frac{\rho t-b-h(y)}s\Bigr)\Bigr)
\varphi(t)\,\dd t\,\dd N_2(y,z).
\]
\end{enumerate}
In (c) and (d) let $s>0$ and put $z_0=(\rho b-b)/s$.
\begin{enumerate}[label=(\alph*),resume]
\item Let $\rho\ge0$, and let $h\colon\R\to\R$ be continuous with $h^2$ and $\abs h^3$ $\Nor$-integrable and
$\int(\Phi(b+h)-\Phi(b))\,\dd\Nor=0$. Then
\[
\left\lvert\int\int_b^{b+h(y)}\Phi\Bigl(\frac{\rho t-b}s\Bigr)\varphi(t)\,\dd t\,\dd\Nor(y)
-\frac\rho s\,\varphi(z_0)\varphi(b)\,\frac{\int h^2\,\dd\Nor}2\right\rvert
\le\Bigl(\frac{\rho^2}{s^2}+\frac\rho s\Bigr)\int\abs h^3\,\dd\Nor .
\]
\item Let $\rho\in\R$, and let $h_1,h_2\colon\R\times\R\to\R$ be continuous with $\abs{h_1}^3$, $\abs{h_2}^3$ and
$h_1h_2$ $N_2$-integrable. Then, all integrals in $(y,z)$ being with respect to $N_2$,
\begin{multline*}
\left\lvert\int\int_b^{b+h_2(y,z)}\Bigl(\Phi\Bigl(\frac{\rho t-b}s\Bigr)-\Phi\Bigl(\frac{\rho t-b-h_1(y,z)}s\Bigr)\Bigr)
\varphi(t)\,\dd t-\frac{\varphi(b)\varphi(z_0)}s\int h_1h_2\right\rvert\\
\le\Bigl(\frac1{s^2}+\frac{1+\abs\rho/s}s\Bigr)\Bigl(\int\abs{h_1}^3+\int\abs{h_2}^3\Bigr).
\end{multline*}
\item Let $h\colon\R\to\R$ be continuous with $h^2$ and $\abs h$ $\Nor$-integrable. Then
$\bigl\lvert\int\abs{\Phi(b+h)-\Phi(b)}\,\dd\Nor-\varphi(b)\int\abs h\,\dd\Nor\bigr\rvert\le\int h^2\,\dd\Nor$.
\item Let $\varepsilon,c\in\R$ and $q=q_{\varepsilon,c}$. Then $q$, $q^2$ and $\abs q^3$ are $\Nor$-integrable,
$\int q\,\dd\Nor=c$ and $\int q^2\,\dd\Nor=2\varepsilon^2+c^2$; for $\rho\in[-1,1]$ the function
$(y,z)\mapsto q(y)\,q(\rho y+s_\rho z)$ is $N_2$-integrable with integral $2\rho^2\varepsilon^2+c^2$. If $\varepsilon\ge0$,
then $\bigl\lvert\int\abs q\,\dd\Nor-4\varphi(1)\varepsilon\bigr\rvert\le\abs c$; if moreover
$\abs c\le\varepsilon/32$, then $\abs{q(y)}\le\varepsilon(y^2+33/32)$ for every $y\in\R$ and
$\int\abs q^3\,\dd\Nor\le29\varepsilon^3$.
\end{enumerate}
\end{lemma}

\begin{proof}
We use three facts on $\Nor$ and $N_2$. First, $\gamma_2$ is the image of $\Nor\otimes\Nor$ under the
identification of $\R\times\R$ with $\R^2$ by the standard basis (\cref{sec:defs-gaussian}), so by Fubini's theorem a
$\gamma_2$-integral of an integrable function of $(x_0,x_1)$ is an iterated $\Nor$-integral with the outer variable
$y=x_1$. For a product $f(x_0)g(x_1)$ of measurable functions the identity
$\int f(x_0)g(x_1)\,\dd\gamma_2=\int f\,\dd\Nor\int g\,\dd\Nor$ holds in all cases: for integrable factors by Fubini's
theorem; if either factor vanishes almost everywhere it is immediate; otherwise Tonelli's theorem applied to the absolute
value shows that a nonintegrable factor makes the product nonintegrable, and both sides are zero by the convention of
\cref{app:lean}. Second, $\int\ind{[c,\infty)}\,\dd\Nor=\Phibar(c)$ and
$\int\ind{[c,\infty)}(t)\,t\,\dd\Nor(t)=\int_{(c,\infty)}t\varphi(t)\,\dd t=\varphi(c)$ for $c\in\R$. Third, for
$\rho\in[-1,1]$ the image of $N_2$ under $(y,z)\mapsto\rho y+s_\rho z$ is $\Nor$, as the variances add up to
$\rho^2+s_\rho^2=1$; hence $\int F(\rho y+s_\rho z)\,\dd N_2=\int F\,\dd\Nor$ for measurable $F$, the function
$(y,z)\mapsto F(\rho y+s_\rho z)$ is $N_2$-integrable when $F$ is $\Nor$-integrable, and $\int F\,\dd\Nor=0$ when $F$ is
odd, as $\Nor$ is invariant under $t\mapsto-t$.

(a) $E_p$ is the set where the continuous function $x\mapsto p(x_1)-x_0$ is nonpositive. The three integrals are
iterated integrals whose inner integrals are $\int\ind{[p(y),\infty)}\,\dd\Nor$, $\int\ind{[p(y),\infty)}(t)\,t\,\dd\Nor(t)$
and $y\int\ind{[p(y),\infty)}\,\dd\Nor$. Next, $\ind{E_p\symdiff H}(x)=\abs{\ind{[p(x_1),\infty)}(x_0)-\ind{[b,\infty)}(x_0)}$ and
$\int\abs{\ind{[a,\infty)}-\ind{[b,\infty)}}\,\dd\Nor=\abs{\Phi(a)-\Phi(b)}$. Finally
$\T\rho\ind H(x)=\Phi((\rho x_0-b)/s_\rho)$ by \cref{lem:ou-elementary}(c), and the inner integral of
$(\ind H-\ind{E_p})\T\rho\ind H$ is the difference of the integrals of $\Phi((\rho t-b)/s_\rho)\varphi(t)$ over
$[b,\infty)$ and over $[p(y),\infty)$, which is $I_b(p(y))$.

(b) For a continuous $p$, writing the noise of $x$ in its two coordinates,
$\T\rho\ind{E_p}(x)=\int\Phi\bigl((\rho x_0-p(\rho x_1+sz))/s\bigr)\,\dd\Nor(z)$. Inserting this into
$\int\ind{E_p}\T\rho\ind{E_p}\,\dd\gamma_2$ and exchanging the integrals in $x_0$ and $z$, which is allowed as all
integrands are bounded by $1$, the integral in $x_0$ over $[p(y),\infty)$ is $\Orth(\rho,p(y),p(\rho y+sz))$
(\cref{def:orthant}). So $\Stab\rho{E_p}=\int\Orth(\rho,p(y),p(\rho y+sz))\,\dd N_2(y,z)$, and $H=E_p$ for the
constant $p=b$. For $h_1,h_2\in\R$ the difference formula and the symmetry of \cref{lem:orthant}(f) give
$\Orth(\rho,b,b)-\Orth(\rho,b+h_1,b)=I_b(b+h_1)$ and
$\Orth(\rho,b+h_1,b)-\Orth(\rho,b+h_1,b+h_2)=\int_b^{b+h_2}\Phi((\rho t-b-h_1)/s)\varphi(t)\,\dd t$, hence
\[
\Orth(\rho,b,b)-\Orth(\rho,b+h_1,b+h_2)=I_b(b+h_1)+I_b(b+h_2)
-\int_b^{b+h_2}\Bigl(\Phi\Bigl(\frac{\rho t-b}s\Bigr)-\Phi\Bigl(\frac{\rho t-b-h_1}s\Bigr)\Bigr)\varphi(t)\,\dd t .
\]
Insert this with $h_1=h(y)$ and $h_2=h(\rho y+sz)$ into the difference of the two stabilities. The term $I_b(b+h(y))$
integrates to $\int I_b(b+h)\,\dd\Nor$ by Fubini's theorem, and so does $I_b(b+h(\rho y+sz))$, by the third fact. The
three parameter-dependent integrals are measurable by continuity, and their absolute values are bounded by $\abs{h(y)}$
or $\abs{h(\rho y+sz)}$; these functions are integrable since $\abs h\le1+\abs h^3$, by the cubic-moment hypothesis and
the third fact.

For (c), (d) and (e) we use the Taylor bound $\abs{g(b+h)-g(b)-g'(b)h}\le Lh^2$ for a twice differentiable $g$ with
$\abs{g''}\le L$, applied to $g=\Phi$, where $\abs{\Phi''(t)}=\abs t\varphi(t)\le1$, and to $g(c)=\Phi((a-c)/s)$, where
$\abs{g''}\le s^{-2}$; and $\abs{\varphi(x)-\varphi(y)}\le\abs{x-y}$ and $\varphi\le1$, as $\abs{\varphi'(t)}=\abs t\varphi(t)\le1$.

(c) As $(\rho t-b)/s=z_0+\kappa(t-b)$ with $\kappa=\rho/s\ge0$ and $\int_b^v\varphi=\Phi(v)-\Phi(b)$, the inner integral
equals $\int_b^{b+h(y)}m(t)\,\dd t+\Phi(z_0)\bigl(\Phi(b+h(y))-\Phi(b)\bigr)$ with
$m(t)=\bigl(\Phi(z_0+\kappa(t-b))-\Phi(z_0)\bigr)\varphi(t)$. The second term integrates to $0$ by hypothesis: the
measure condition removes the first-order term. By the Taylor bound for $\Phi$ and the bounds on $\varphi$,
$\abs{m(t)-\kappa\varphi(z_0)\varphi(b)(t-b)}\le(\kappa^2+\kappa)(t-b)^2$, and integrating over the interval between $b$
and $b+h(y)$ gives $\bigl\lvert\int_b^{b+h(y)}m-\kappa\varphi(z_0)\varphi(b)h(y)^2/2\bigr\rvert\le(\kappa^2+\kappa)\abs{h(y)}^3$.
Integrating in $y$ gives (c).

(d) By the Taylor bound for $c\mapsto\Phi((\rho t-c)/s)$ at $c=b$ with increment $h_1$ and the bounds on $\varphi$,
the integrand differs from $\varphi(b)\varphi(z_0)h_1/s$ by at most $h_1^2/s^2+(1+\abs\rho/s)\abs{h_1}\abs{t-b}/s$, since
$\abs{\varphi((\rho t-b)/s)-\varphi(z_0)}\le\abs\rho\abs{t-b}/s$ and $\abs{\varphi(t)-\varphi(b)}\le\abs{t-b}$. Integrating
over an interval of length $\abs{h_2}$ and using $x^2y\le x^3+y^3$ for $x,y\ge0$ gives the pointwise bound
$(1/s^2+(1+\abs\rho/s)/s)(\abs{h_1}^3+\abs{h_2}^3)$; integrate in $(y,z)$.

(e) follows from the Taylor bound for $\Phi$ and $\bigl\lvert\abs x-\abs{x'}\bigr\rvert\le\abs{x-x'}$, as $\varphi(b)>0$.
In (c) and (d) the interval integrals are dominated by $\abs h$ and $\abs{h_2}$, respectively, and the other terms are
integrable by the stated moment assumptions; in (e) the absolute difference of the distribution functions is bounded by
$\abs h/2$.

(f) Gaussian integration by parts, $\frac{\dd}{\dd t}(t^{k+1}\varphi(t))=(k+1)t^k\varphi(t)-t^{k+2}\varphi(t)$, gives
$\int t^{k+2}\,\dd\Nor=(k+1)\int t^k\,\dd\Nor$, so the moments of degrees $0,2,4,6$ are $1,1,3,15$ and the odd ones
vanish; expanding $q$, $q^2$ and $q^3$ as polynomials of degree at most $6$ gives the integrability, $\int q=c$ and
$\int q^2=2\varepsilon^2+c^2$. For fixed $y$ the integral in $z$ of $(\rho y+s_\rho z)^2-1$ is $\rho^2(y^2-1)$, so by
Fubini's theorem $\int(y^2-1)((\rho y+s_\rho z)^2-1)\,\dd N_2=\rho^2\int(y^2-1)^2\,\dd\Nor=2\rho^2$; expanding the product
$q(y)q(\rho y+s_\rho z)$, the terms with the factor $\varepsilon c$ vanish by the third fact, which gives
$2\rho^2\varepsilon^2+c^2$. Next, $\abs{t^2-1}=(t^2-1)+2\,\ind{[-1,1]}(t)(1-t^2)$ and
$\int_{-1}^1(1-t^2)\varphi(t)\,\dd t=[t\varphi(t)]_{-1}^1=2\varphi(1)$ give $\int\abs{t^2-1}\,\dd\Nor=4\varphi(1)$, and the
bound on $\int\abs q$ is the triangle inequality. The pointwise bound on $\abs q$ is the triangle inequality, and
$\int(y^2+a)^3\,\dd\Nor=15+9a+3a^2+a^3<29$ for $a=33/32$.
\end{proof}

\begin{proposition}\label{prop:shift}
For $b,\varepsilon,c\in\R$ put $G_{b,\varepsilon}(c)=\int\Phibar\bigl(b+\varepsilon(y^2-1)+c\bigr)\,\dd\Nor(y)$.
\begin{enumerate}[label=(\alph*)]
\item Let $b\in\R$ and $0<\varepsilon\le\varepsilon_0(b)$, with $\varepsilon_0(b)$ as in \cref{thm:sharp}. Then there is
exactly one $c\in\R$ with $G_{b,\varepsilon}(c)=\Phibar(b)$, and every $c\in\R$ with $G_{b,\varepsilon}(c)=\Phibar(b)$
satisfies $\abs c<(1+\abs b)\varepsilon^2$.
\item For all $b,\varepsilon,c\in\R$ there is $\tau>0$ with
$\int_{\{x\in\R^2:\,b+\varepsilon(x_1^2-1)+c\le x_0\}}x\,\dd\gamma_2(x)=\tau e_0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Write $G=G_{b,\varepsilon}$ and $q=q_{\varepsilon,c}$. As $\varphi\le\varphi(0)\le1/2$, $\Phi$ is $\frac12$-Lipschitz,
so $G$ is continuous; as $\Phi$ is strictly increasing and the integral of a positive integrable function is positive,
$G$ is strictly decreasing. Further $G(c)=\Phibar(b)-X(c)$ with $X(c)=\int(\Phi(b+q)-\Phi(b))\,\dd\Nor$. The
third-order Taylor bound $\abs{\Phi(b+h)-\Phi(b)-\varphi(b)h+b\varphi(b)h^2/2}\le\varphi(0)\abs h^3$, which holds as
$\abs{\Phi'''(t)}=\abs{(t^2-1)\varphi(t)}\le\varphi(0)$, taken at $h=q(y)$ and integrated with \cref{lem:expansions}(f),
gives $\bigl\lvert X(c)-\varphi(b)c+b\varphi(b)(2\varepsilon^2+c^2)/2\bigr\rvert\le\varphi(0)\int\abs q^3\,\dd\Nor$. Let
$C=1+\abs b$, $\sigma\in\{1,-1\}$ and $c=\sigma C\varepsilon^2$. The hypothesis gives $C^2\varepsilon\le1/32$, hence
$C\varepsilon\le1/32$, $\abs c\le\varepsilon/32$, $\abs bC^2\varepsilon^2\le C^3\varepsilon^2\le1/1024$, and
$\varphi(0)\varepsilon\le\varphi(0)e^{-b^2/2}/32=\varphi(b)/32$. With $\int\abs q^3\le29\varepsilon^3$
(\cref{lem:expansions}(f)),
\[
\sigma X(\sigma C\varepsilon^2)\ge\varphi(b)C\varepsilon^2-\abs b\varphi(b)\frac{2\varepsilon^2+C^2\varepsilon^4}2-29\varphi(0)\varepsilon^3
\ge\varphi(b)\varepsilon^2\Bigl(1-\frac1{2048}-\frac{29}{32}\Bigr)>0 .
\]
Hence $G(C\varepsilon^2)<\Phibar(b)<G(-C\varepsilon^2)$. The intermediate value theorem gives a solution of
$G(c)=\Phibar(b)$ in $(-C\varepsilon^2,C\varepsilon^2)$, and strict decrease gives its uniqueness and $\abs c<C\varepsilon^2$
for every solution.

(b) Let $q=q_{\varepsilon,c}$ and $E=E_{b+q}$. As $x=x_0e_0+x_1e_1$, $\int_Ex\,\dd\gamma_2$ has the coordinates
$\int_Ex_0\,\dd\gamma_2$ and $\int_Ex_1\,\dd\gamma_2$. By \cref{lem:expansions}(a) the first is
$\tau=\int\varphi(b+q(y))\,\dd\Nor(y)>0$, and the second is $\int\Phibar(b+q(y))\,y\,\dd\Nor(y)=0$, as $q$ is even and the
integrand is odd.
\end{proof}

The perturbation is the second Hermite polynomial $x_1^2-1$: its mean $0$ makes the measure-preserving shift of order
$\varepsilon^2$, and its evenness keeps the barycentre on $\R e_0$ (\cref{prop:shift}(b)), so that the comparison
half-space stays $H$.

\begin{proof}[Proof of \cref{thm:sharp}]
By \cref{lem:ou-elementary}(c), $\gamma(H)=\Phibar(b)$, and by \cref{lem:expansions}(a) applied to the continuous
function $p=b+q_{\varepsilon,c}$, $A(\varepsilon,c)$ is measurable and $\gamma(A(\varepsilon,c))=G_{b,\varepsilon}(c)$. So
the condition $\gamma(A(\varepsilon,c))=\gamma(H)$ is $G_{b,\varepsilon}(c)=\Phibar(b)$, and (a) is \cref{prop:shift}(a).
In (b), the bound on $c(\varepsilon)$ is \cref{prop:shift}(a) and the barycentre is \cref{prop:shift}(b).

For the limits in (b) fix $\rho\in(0,1)$, put $s=s_\rho$, $z_0=(\rho b-b)/s$ and $K_\star=\varphi(b)\varphi(z_0)/s$, and
for $0<\varepsilon\le\varepsilon_0(b)$ write $c=c(\varepsilon)$, $q=q_{\varepsilon,c}$, $\eta=\eta(A_\varepsilon)$,
$\Delta=\Delta(A_\varepsilon)$ and $d=d(A_\varepsilon)$; let $O(\varepsilon^k)$ denote a quantity bounded by a constant
depending only on $b$ and $\rho$ times $\varepsilon^k$. As $\varepsilon_0(b)\le1/(32(1+\abs b)^2)$, the bound
$\abs c<(1+\abs b)\varepsilon^2$ gives $\abs c\le\varepsilon/32$ and $c^2=O(\varepsilon^3)$, so by
\cref{lem:expansions}(f), $\int q^2\,\dd\Nor=2\varepsilon^2+c^2$, $\int\abs q^3\,\dd\Nor\le29\varepsilon^3$,
$\int q(y)q(\rho y+sz)\,\dd N_2=2\rho^2\varepsilon^2+c^2$ and $\int\abs q\,\dd\Nor=4\varphi(1)\varepsilon+O(\varepsilon^2)$.
The mass condition says $\int(\Phi(b+q)-\Phi(b))\,\dd\Nor=0$, and \cref{lem:expansions}(a),(b) give
\[
\eta=\int I_b(b+q)\,\dd\Nor,\qquad\Delta=2\eta-\mathcal B,\qquad d=\int\abs{\Phi(b+q)-\Phi(b)}\,\dd\Nor,
\]
with $\mathcal B$ as in \cref{lem:expansions}(b) for $h=q$. Now \cref{lem:expansions}(c) with $h=q$ gives
$\eta=\rho K_\star\varepsilon^2+O(\varepsilon^3)$; \cref{lem:expansions}(d) with $h_1(y,z)=q(y)$ and
$h_2(y,z)=q(\rho y+sz)$, whose cubes have the integral $\int\abs q^3\,\dd\Nor$ by the image of $N_2$ under
$(y,z)\mapsto\rho y+sz$, gives $\mathcal B=2\rho^2K_\star\varepsilon^2+O(\varepsilon^3)$; and \cref{lem:expansions}(e)
gives $d=4\varphi(1)\varphi(b)\varepsilon+O(\varepsilon^2)$. Hence $\Delta=2\rho(1-\rho)K_\star\varepsilon^2+O(\varepsilon^3)$,
and as $\varepsilon\to0^+$, $\eta/\varepsilon^2\to\rho K_\star>0$, $\Delta/\varepsilon^2\to2\rho(1-\rho)K_\star$ and
$d/\varepsilon\to4\varphi(1)\varphi(b)>0$. So $\Delta/\eta\to2(1-\rho)$, $d\to0$,
$\Delta/d^2\to2\rho(1-\rho)K_\star/(4\varphi(1)\varphi(b))^2$, and $\eta>0$ and $d>0$ for all small $\varepsilon>0$. For the
value of the last limit, $s=\sqrt{1-\rho}\sqrt{1+\rho}$ and $z_0^2=b^2(1-\rho)/(1+\rho)$, so that
$\varphi(z_0)=\varphi(b)e^{\rho b^2/(1+\rho)}$, and $\varphi(1)^2=e^{-1}/(2\pi)$; thus
\[
\frac{2\rho(1-\rho)K_\star}{(4\varphi(1)\varphi(b))^2}
=\frac{2\rho(1-\rho)\,e^{\rho b^2/(1+\rho)}\cdot2\pi e}{16\sqrt{1-\rho}\sqrt{1+\rho}}=\Lstar(b,\rho).
\]

(c) For $\varepsilon\in(0,\varepsilon_0(b)]$ let $c(\varepsilon)$ be the number of \cref{prop:shift}(a), and put
$c(\varepsilon)=0$ for other $\varepsilon$. For $0<\varepsilon\le\varepsilon_0(b)$ the set $A_\varepsilon$ is
admissible, by the above and \cref{prop:shift}(b). If $\kappa>2(1-\rho)$, then by the limits of (b) the conditions
$\varepsilon\le\varepsilon_0(b)$, $\Delta(A_\varepsilon)/\eta(A_\varepsilon)<\kappa$ and $\eta(A_\varepsilon)>0$ hold for
all small $\varepsilon>0$, and any such $\varepsilon$ gives $B=A_\varepsilon$. The same argument with
$\Delta/d^2\to\Lstar(b,\rho)<\kappa$ and $d>0$ gives the second claim. For $p<2$ and $\kappa>0$, wherever
$d(A_\varepsilon)>0$ we have $\Delta/d^p=(\Delta/d^2)\,d^{2-p}$ (real powers), and $d^{2-p}\to0$ as $d\to0$, as $2-p>0$.
Hence $\Delta(A_\varepsilon)/d(A_\varepsilon)^p\to0<\kappa$, and an $\varepsilon\in(0,\varepsilon_0(b)]$ with
$d(A_\varepsilon)>0$ and $\Delta/d^p<\kappa$ gives $B$.
\end{proof}

\begin{proof}[Proof of the sharpness statements after \cref{thm:sharp}]
The admissible sets satisfy the hypotheses of \cref{thm:robust}, as $\gamma(H)=\Phibar(b)\in(0,1)$ by
\cref{lem:ou-elementary}(c). Let $b\in\R$ and $\rho\in(0,1)$. If $c\,\eta(B)\le\Delta(B)$ for every admissible $B$ and $c>2(1-\rho)$, then
\cref{thm:sharp}(c) with $\kappa=c$ gives an admissible $B$ with $\Delta(B)<c\,\eta(B)$, a contradiction; so
$c\le2(1-\rho)$. The bound $c\le\Lstar(b,\rho)$ for a factor of $d(B)^2$ follows in the same way from the second clause
of \cref{thm:sharp}(c). For the bounds on $\Lstar$, $\rho/(1+\rho)\le1/2$ gives $1\le e^{\rho b^2/(1+\rho)}\le e^{b^2/2}$,
and $1\le\sqrt{1+\rho}\le\sqrt2$.

For the factor $c\,(1-\rho)^\theta$ let $a\in(0,1)$, $c>0$ and $\theta<1$, and let $b=\Phiinv(1-a)$, so that
$\gamma(\hs{e_0}b)=\Phibar(b)=a$ by \cref{lem:ou-elementary}(c) and $\Phi(\Phiinv(1-a))=1-a$. Put
$w=\min\bigl(1/2,(c/4)^{1/(1-\theta)}\bigr)$, so that $0<w\le1/2$ and $w^{1-\theta}\le c/4$, hence
$w=w^\theta w^{1-\theta}\le\frac c4w^\theta$ and $2w<c\,w^\theta$. With $\rho=1-w\in(0,1)$ this reads $2(1-\rho)<\kappa$
for $\kappa=c\,(1-\rho)^\theta$, and \cref{thm:sharp}(c) gives an admissible $A\subseteq\R^2$ with $\eta>0$ and
$\Delta<\kappa\,\eta$. It has $\gamma(A)=\gamma(\hs{e_0}b)=a$ and $\int_Ax\,\dd\gamma=t\,e_0$ with $t\ge0$, so $u=e_0$
and this $b$ have the required properties.
\end{proof}

\subsection{Thin layers}

To show that the constant $2$ of \cref{thm:robust}(ii) cannot be lowered, a small mass of $H$ is moved from just above
the threshold $b$ to just below it. By \cref{lem:bilinear}(c), $\Delta=2\eta-\chi_f(\rho)$, and the equality of the
two masses turns $\T\rho f$ into a second difference, so that $\chi_f(\rho)$ is quadratic in the widths of the layers
times their mass, while $\eta$ is quadratic in the widths alone.

Throughout, $n\in\N$, $u\in\R^n$, $b\in\R$ and $H=\hs ub$, and for real $p$ and $q$ we put
\[
A(u;p,b,q)=\{x\in\R^n:p\le\ip ux<b\}\cup\{x\in\R^n:\ip ux\ge q\},\qquad Q=(q-b)^2+(p-b)^2,
\]
and $f=\ind H-\ind{A(u;p,b,q)}$; here $p$ and $q$ are endpoints, not the number $p=\Phibar(b)$ of
\cref{sec:defs-robust}. The quantities $\eta_\rho$ and $\Delta_\rho$ are those of \cref{def:deficits} for
$A=A(u;p,b,q)$, $u$ and $b$, and $\chi_f(\rho)=\int f\,\T\rho f\,\dd\gamma$ (\cref{lem:ou-elementary}(b)).

\begin{proposition}\label{prop:layers}
Let $b\in\R$, $\rho\in(0,1)$ and $\kappa<2$.
\begin{enumerate}[label=(\alph*)]
\item Let $n\in\N$ and $u\in\R^n$ with $\abs u=1$. Then there are $p,q\in\R$ with $p<b<q$, $b-p\le\varphi(\abs b+1)$,
$q\le b+1$ and $\Phi(q)-\Phi(b)=\Phi(b)-\Phi(p)$ such that, for $A=A(u;p,b,q)$, $\eta_\rho>0$ and
$\kappa\,\eta_\rho<\Delta_\rho$.
\item Let $H=\hs{e_0}b\subseteq\R^1$ and $\gamma=\gamma_1$. Then there is a measurable $A\subseteq\R^1$ with
$\gamma(A)=\gamma(H)$ and $\int_Ax\,\dd\gamma=\tau e_0$ for some $\tau\ge0$ such that, with
$\eta=\int(\ind H-\ind A)\,\T\rho\ind H\,\dd\gamma$, we have $\eta>0$ and $\kappa\,\eta<\Stab\rho H-\Stab\rho A$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $s=s_\rho$, $z=(\rho b-b)/s$, $\alpha=(\rho/s)\varphi(\abs z+\rho/s)>0$, $K=1/(1-\rho^2)+1/(s\varphi(b))>0$ and
$\beta=\varphi(\abs b+1)\in(0,1]$, and put $m=\min\bigl(\beta^2,(2-\kappa)\alpha\beta/(16K)\bigr)$, so that
$0<m\le\beta^2\le\beta$ and $16Km\le(2-\kappa)\alpha\beta$. We use the mean value inequality
$\varphi(R)(y-x)\le\Phi(y)-\Phi(x)$ for $-R\le x\le y\le R$.

The offsets. By the mean value inequality with $R=\abs b+1$, $\Phi(b+1)-\Phi(b)\ge\beta\ge m$ and
$\Phi(b)-\Phi(b-1)\ge\beta\ge m$, so $\Phi(b)\pm m\in(0,1)$, and $q=\Phiinv(\Phi(b)+m)$ and $p=\Phiinv(\Phi(b)-m)$ satisfy
$\Phi(q)=\Phi(b)+m$ and $\Phi(p)=\Phi(b)-m$. As $\Phi$ is strictly increasing, $b<q\le b+1$ and $b-1\le p<b$, and the
mean value inequality on $[b,q]$ and $[p,b]$ gives $\beta(q-b)\le m$ and $\beta(b-p)\le m\le\beta^2$, so $b-p\le\beta$.

The layers. Let $A=A(u;p,b,q)$. The half-spaces are nested, $\hs uq\subseteq H\subseteq\hs up$, so $A$ is measurable,
$\ind A=\ind{\hs up}-\ind H+\ind{\hs uq}$, $f=2\ind H-\ind{\hs up}-\ind{\hs uq}$ and $\abs f\le\ind{\hs up}-\ind{\hs uq}$.
By \cref{lem:ou-elementary}(c), $\gamma(A)=\Phibar(p)-\Phibar(b)+\Phibar(q)=\Phibar(b)=\gamma(H)$, and, by the linearity
of $\T\rho$, for every $x$, with $a=\rho\ip ux$ and $F(c)=\Phi((a-c)/s)$,
\[
\T\rho f(x)=2F(b)-F(p)-F(q)=\frac ws(p+q-2b)-R_p-R_q,\qquad w=\varphi\Bigl(\frac{a-b}s\Bigr),\quad
R_c=F(c)-F(b)+\frac ws(c-b).
\]
The Taylor bound for $F$, whose second derivative is bounded by $s^{-2}$, gives $\abs{R_c}\le(c-b)^2/s^2$. The mass
condition gives $\varphi(b)(q+p-2b)=-[\Phi(q)-\Phi(b)-\varphi(b)(q-b)]-[\Phi(p)-\Phi(b)-\varphi(b)(p-b)]$, and the
Taylor bound for $\Phi$ gives $\abs{q+p-2b}\le Q/\varphi(b)$. As $w\le1$, $\abs{\T\rho f}\le QK$ pointwise, and with
$\int(\ind{\hs up}-\ind{\hs uq})\,\dd\gamma=\Phi(q)-\Phi(p)=2m$ we get $\abs{\chi_f(\rho)}\le2QKm$.

The marginal quantity. As $\gamma(A)=\gamma(H)$, \eqref{eq:eta-abs} gives
$\eta_\rho=\int\abs f\,\abs{L_\rho(\theta)-L_\rho(b)}\,\dd\gamma$ with $\theta(x)=\ip ux$ and $L_\rho(y)=\Phi((\rho y-b)/s)$.
Since $(\rho y-b)/s=z+(\rho/s)(y-b)$ and $\abs{y-b}\le1$ for $y\in[p,q]$, the mean value inequality with
$R=\abs z+\rho/s$ gives $L_\rho(y)-L_\rho(b)\ge\alpha(q-b)/2$ for $y\in[(b+q)/2,q)$ and $L_\rho(b)-L_\rho(y)\ge\alpha(b-p)/2$
for $y\in[p,(p+b)/2)$. The slab $\{(b+q)/2\le\theta<q\}$ lies in $H\setminus A$ and the slab $\{p\le\theta<(p+b)/2\}$ in
$A\setminus H$, so $\abs f=1$ on both, and as $\theta$ has the law $\Nor$, their measures are at least $\beta(q-b)/2$
and $\beta(b-p)/2$. Hence $\eta_\rho\ge\alpha\beta Q/4>0$, as $Q>0$.

Conclusion. By \cref{lem:bilinear}(c), $\Delta_\rho=2\eta_\rho-\chi_f(\rho)$, and
$\chi_f(\rho)\le2QKm\le\frac18(2-\kappa)\alpha\beta Q<(2-\kappa)\eta_\rho$, so
$\Delta_\rho-\kappa\eta_\rho=(2-\kappa)\eta_\rho-\chi_f(\rho)>0$.

(b) Taking $n=1$ and $u=e_0$ in (a) gives sets with nonnegative barycentre. Indeed, let $A=A(e_0;p,b,q)$ with $p,q$ as
in (a); it is measurable with $\gamma(A)=\gamma(H)$ by the above, and $\eta>0$ and $\kappa\eta<\Stab\rho H-\Stab\rho A$ by
(a). Every $x\in\R^1$ equals $x_0e_0$, and the identity for $\ind A$ with $\int_{\hs{e_0}c}x_0\,\dd\gamma=\varphi(c)$ gives
$\int_Ax\,\dd\gamma=\tau e_0$ with $\tau=\varphi(p)-\varphi(b)+\varphi(q)$. Finally
$\varphi(p)-\varphi(b)\ge-(b-p)\ge-\varphi(\abs b+1)$, as $\abs{\varphi'}\le1$, and $\varphi(q)\ge\varphi(\abs b+1)$, as
$\abs q\le\abs b+1$; so $\tau\ge0$.
\end{proof}

\section{Small sets and the choice of direction}\label{sec:smallsets}

This section proves \cref{prop:small-sets}. Throughout, $\gamma=\gamma_2$ unless a dimension $n$ is named, and
for $\rho\in(-1,1)$ we write $s=\sqrt{1-\rho^2}$ and $\ell=\ell(\rho)=s/(1+\rho)$ (\cref{sec:profile}), so that
$\ell=(1-\rho)/s$ and $(\rho b-b)/s=-b\ell$ for $b\in\R$; for $c,d\in\R$ we put
$U(c,d)=\hs{e_0}c\cup\hs{e_1}d=\{x\in\R^2:x_0\ge c\text{ or }x_1\ge d\}$.

For $b\ge8$ the set of \cref{prop:small-sets} is $U(b',d)$ with $b<b'\le b+1/(4b)$ and $d\ge b$, chosen so that
the half-plane $\hs{e_0}{b'}$ has measure $\Phibar(b)-\Phibar(b)/b$ and $U(b',d)$ has measure $\Phibar(b)$, and
$u$ is the direction of its barycentre. Since $U(b',d)$ contains $\hs{e_0}{b'}$, the deficit is at most an
increment of $\Lam(\rho,\cdot)$ over an interval of length $\Phibar(b)/b$; the far tail $\{x_1\ge d\}$ turns
the direction $u$ away from $e_0$ by an angle whose tangent is at least $3/(4b)$, so that a slab of $U(b',d)$ just to
the right of the line $\{x_0=b\}$ lies at distance at least $1/b$ below the line $\{\ip ux=b\}$, and this slab bounds
$\eta$ from below.

\begin{proposition}\label{prop:small-large-b}
Let $\rho\in(0,1)$ and $b\ge8$ with $2/\sqrt{1-\rho^2}\le b$. Then there are a measurable $A\subseteq\R^2$ and
$u\in\R^2$ with $\abs u=1$, $t\ge0$ with $\int_Ax\,\dd\gamma=t\,u$, and $\gamma(\hs ub)=\gamma(A)$, such that, with
$H=\hs ub$ and $\eta=\int(\ind H-\ind A)\,\T\rho\ind H\,\dd\gamma$, we have $\eta>0$ and
$\rho\,(1+b)\,(\Stab\rho H-\Stab\rho A)\le2^{12}\eta$.
\end{proposition}

\begin{proof}
We use Mills' inequality $\Phibar(x)\le\varphi(x)/x$ for $x>0$, the mean value inequality
$\varphi(R)(y-x)\le\Phi(y)-\Phi(x)$ for $-R\le x\le y\le R$, and $\varphi(y)=\varphi(x)e^{(x^2-y^2)/2}$.

The offsets. Put $a=\Phibar(b)$ and $\varepsilon=a/b$. By Mills' inequality $a\le\varphi(b)/b$, so $8a\le\varphi(b)$;
moreover $2\varepsilon\le a$ and $0<a<1$. The number $b'=\Phiinv(\Phi(b)+\varepsilon)$ satisfies
$\Phi(b')=\Phi(b)+\varepsilon$, hence $b<b'$ and $\Phibar(b')=a-a/b$. If $b'>b+1/(4b)$, the mean value inequality with
$R=b+1/(4b)$ gives $\varepsilon>\Phi(b+\frac1{4b})-\Phi(b)\ge\varphi(b+\frac1{4b})/(4b)$; since
$(b+\frac1{4b})^2\le b^2+1$ and $e^{1/2}\le2$, $\varphi(b+\frac1{4b})\ge\varphi(b)/2$, so $a=\varepsilon b>\varphi(b)/8$, a
contradiction. Hence $b'\le b+1/(4b)$. As $b'>0$, $\Phi(b')\ge1/2$ and $\varepsilon/\Phi(b')\le2\varepsilon\le a<1$, so
$d=\Phiinv(1-\varepsilon/\Phi(b'))$ satisfies $\Phi(d)=1-\varepsilon/\Phi(b')\ge1-a=\Phi(b)$, hence $d\ge b$, and
$\Phi(b')\Phi(d)=\Phi(b')-\varepsilon=\Phi(b)$. Put $m_1=\varphi(b')\Phi(d)>0$ and $m_2=\Phi(b')\varphi(d)>0$. As
$0<b\le b'$, $m_1\le\varphi(b')\le\varphi(b)\le(1+b)\Phibar(b)$ by the lower Mills bound $\varphi(y)\le(1+y)\Phibar(y)$
for $y\ge0$, and Mills' inequality at $d>0$ gives $\varepsilon/\Phi(b')=\Phibar(d)\le\varphi(d)/d$, so
$\Phibar(b)=\varepsilon b\le\varepsilon d\le m_2$.

The set. Let $A=U(b',d)$, $\alpha(x)=\ind{[b',\infty)}(x_0)$ and $\beta(x)=\ind{[d,\infty)}(x_1)$. Then $A$ is
measurable, $\ind A=\alpha+\beta-\alpha\beta$, and as $\gamma_2$ is the product of two copies of $\Nor$
(\cref{sec:defs-gaussian}), $\gamma(A)=\Phibar(b')+\Phibar(d)-\Phibar(b')\Phibar(d)=1-\Phi(b')\Phi(d)=\Phibar(b)$, which is
$\gamma(\hs ub)$ for every unit vector $u$ by \cref{lem:ou-elementary}(c). With
$\int\ind{[c,\infty)}(t)\,t\,\dd\Nor(t)=\varphi(c)$ and $\int t\,\dd\Nor(t)=0$, the coordinates of the barycentre are
$\varphi(b')-\varphi(b')\Phibar(d)=m_1$ and, in the same way, $m_2$. Put $N=\sqrt{m_1^2+m_2^2}>0$ and
$u=N^{-1}(m_1e_0+m_2e_1)$. Then $\abs u=1$, $m_1\le N$, $\int_Ax\,\dd\gamma=N\,u$, so the barycentre condition holds
with $t=N$, and $N\ip ux=m_1x_0+m_2x_1$.

The slab. The direction $u$ is turned away from $e_0$ by the tail $\{x_1\ge d\}$: $m_1\le(1+b)\Phibar(b)\le(1+b)\,m_2$,
and as $1+b\le\frac43b$ this gives $3m_1\le4b\,m_2$. Let $b+\frac1{4b}\le x_0<b+\frac1{2b}$ and $x_1<-2$. Then
$x_0\ge b'$, so $x\in A$, and
\[
N\ip ux=m_1x_0+m_2x_1\le m_1\Bigl(b+\frac1{2b}\Bigr)-2m_2\le m_1\Bigl(b-\frac1b\Bigr)\le N\Bigl(b-\frac1b\Bigr),
\]
where the second step is $\frac3{2b}m_1\le2m_2$ and the last uses $m_1\le N$ and $b-1/b\ge0$. So $\ip ux\le b-1/b<b$
on this slab, whence $x\notin H$ and $\abs{\ind H-\ind A}=1$ there.

The lower bound for $\eta$. Let $L_\rho(y)=\Phi((\rho y-b)/s)$, which is increasing, and
$D=L_\rho(b)-L_\rho(b-1/b)\ge0$. By \eqref{eq:eta-abs}, $\eta=\int\abs{\ind H-\ind A}\,\abs{L_\rho(\ip ux)-L_\rho(b)}\,\dd\gamma$,
and on the slab the integrand is at least $D$, as $\ip ux\le b-1/b$. By the product structure of $\gamma_2$,
\[
\eta\ge D\,\Bigl(\Phi\Bigl(b+\frac1{2b}\Bigr)-\Phi\Bigl(b+\frac1{4b}\Bigr)\Bigr)\Phi(-2).
\]
With $w=\rho/(bs)>0$ we have $(\rho(b-1/b)-b)/s=-b\ell-w$, $w\le1/2$ by $bs\ge2$, and $b\ell w=\rho/(1+\rho)\le1/2$. The
mean value inequality with $R=b\ell+w$ gives $D\ge w\,\varphi(b\ell+w)\ge w\,\varphi(b\ell)e^{-5/8}$, since
$(b\ell+w)^2-(b\ell)^2=2b\ell w+w^2\le5/4$; with $R=b+\frac1{2b}$ it gives that the second factor is at least
$\varphi(b+\frac1{2b})/(4b)\ge\varphi(b)e^{-5/8}/(4b)$, since $(b+\frac1{2b})^2\le b^2+\frac54$; and $\Phi(-2)=\Phibar(2)$.
Hence
\[
\eta\ge w\,(QE)\Bigl(PE\,\frac1{4b}\Bigr)F>0,\qquad P=\varphi(b),\ Q=\varphi(b\ell),\ E=e^{-5/8},\ F=\Phibar(2).
\]

The upper bound for $\Delta=\Stab\rho H-\Stab\rho A$. If $B\subseteq C$ are measurable, then
$0\le\T\rho\ind B\le\T\rho\ind C$ by \cref{lem:ou-elementary}(b), so $\Stab\rho B\le\Stab\rho C$. As $\hs{e_0}{b'}\subseteq A$,
\cref{prop:borell}(b) and \cref{lem:ou-elementary}(c) give $\Delta\le\Lam(\rho,a)-\Lam(\rho,a-a/b)$. By
\cref{lem:profile-calculus}(c) and the mean value theorem this is at most $(a/b)\cdot2\Phi(\ell\,\Phiinv(a))$, since the
derivative $q\mapsto2\Phi(\ell\,\Phiinv(q))$ is increasing; and $\Phiinv(a)=\Phiinv(1-\Phi(b))=-b$, so the slope is
$2\Phi(-b\ell)=2\Phibar(b\ell)\le2Q/(b\ell)$ by Mills' inequality. With $a/b\le P/b^2$ this gives
$\Delta\le2PQ/(b^3\ell)$.

The comparison. As $s=\ell(1+\rho)$, $w=\rho/(b\ell(1+\rho))$. With $Y=\rho PQ/(b^3\ell(1+\rho))\ge0$ the two bounds read
\[
\rho(1+b)\Delta\le Y\cdot2(1+b)(1+\rho),\qquad2^{12}\eta\ge Y\cdot1024\,E^2F\,b .
\]
For $b\ge8$ we have $2(1+b)(1+\rho)\le4(1+b)\le\frac92b$, and $\frac92\le1024\,E^2F$: indeed $e^{1/4}\le\frac{13}{10}$ as
$(13/10)^4>e$, so with $e<2.7182818286$, $e^{5/4}\le3.54$ and $E^2\ge1/3.54$; $\varphi(2)\ge1/(2.51\cdot7.39)$ by
$\sqrt{2\pi}\le2.51$ (from $\pi<3.15$) and $e^2\le7.39$; $F\ge\varphi(2)/3$ by the lower Mills bound at $2$; and
$1024/(3.54\cdot3\cdot2.51\cdot7.39)>\frac92$. Hence $\rho(1+b)\Delta\le2^{12}\eta$.
\end{proof}

\begin{proposition}\label{prop:small-sets}
Let $\rho\in(0,1)$ and $b\in\R$ with $\abs b\ge8$ and $\abs b\ge2/\sqrt{1-\rho^2}$, and put $\gamma=\gamma_2$. Then
there are a measurable $A\subseteq\R^2$ and $u\in\R^2$ with $\abs u=1$, $t\ge0$ with $\int_Ax\,\dd\gamma=t\,u$, and
$\gamma(\hs ub)=\gamma(A)$, such that, with $H=\hs ub$ and $\eta=\int(\ind H-\ind A)\,\T\rho\ind H\,\dd\gamma$, we have
$\eta>0$ and $\rho\,(1+\abs b)\,(\Stab\rho H-\Stab\rho A)\le2^{12}\eta$.
\end{proposition}

\begin{proof}
For $b\ge0$ this is \cref{prop:small-large-b}. For $b<0$, \cref{prop:small-large-b} applied to $-b$ gives $A$, $u$ and
$t$ for $\hs u{-b}$, and $A^{\mathrm c}$ and $-u$ have the required properties: $\int_{A^{\mathrm c}}x\,\dd\gamma=t\,(-u)$ as
$\gamma$ is centred, $\gamma(\hs{-u}b)=1-\gamma(\hs u{-b})=\gamma(A^{\mathrm c})$, and by the reduction at the start of
\cref{sec:robust} the deficit and $\eta$ of $A^{\mathrm c}$ with respect to $\hs{-u}b$ equal those of $A$ with respect to
$\hs u{-b}$, while $1+\abs b=1+(-b)$.
\end{proof}

\section{Limits of the comparison of correlations}\label{sec:limits}

This section proves \cref{prop:near-one}, on the deficits of the sets $A_t$ of \cref{sec:intro-mn} in dimension one
near correlation one, and \cref{prop:angle-multiple} with \cref{cor:angle-unrestricted}, on the comparison of the
deficits at an angle and at its multiples. Both parts use the values of the noise stability of balanced half-spaces in
\cref{lem:sheppard}, and the first also uses the functions $\phitwo$ and $\Orth$ of \cref{def:orthant}; both are in
\cref{sec:profile}.

\subsection{Correlations near one}

In this part $n=1$, $\gamma=\gamma_1$ and $H=\hs{e_0}0$. For $t\in\R$ let
$A_t=\{x\in\R^1:x_0\le-t\}\cup\{x\in\R^1:0\le x_0<t\}$. Since $x\in\hs{-e_0}t$ if and only if $x_0\le-t$,
\[
\{x\in\R^1:x_0\le-t\}\cup\{x\in\R^1:0\le x_0<t\}=\bigl(\hs{e_0}0\setminus\hs{e_0}t\bigr)\cup\hs{-e_0}t
\]
for every $t\in\R$; for $t>0$ this is the set $A_t$ of \cref{sec:intro-mn} with $n=1$ and $u=e_0$.
For $\rho\in\R$ and $B\subseteq\R^1$ put $\Delta_\rho(B)=\Stab\rho H-\Stab\rho B$, and for $t,\sigma,v\in\R$
\[
D_t(\sigma)=2\phitwo(t,t;\sigma)-4\phitwo(t,0;\sigma)+2\phitwo(t,-t;\sigma),\qquad M_t=\frac{\sqrt2\,e^{-t^2/2}}\pi,
\]
\[
G_1(v)=\frac{e^{-t^2/(2-v)}}{\pi\sqrt{2-v}},\qquad
G_2(v)=\frac{2e^{-t^2/(2v(2-v))}-e^{-t^2/v}}{\pi\sqrt{2-v}},\qquad G=G_1-G_2,
\]
where $G_1$, $G_2$ and $G$ depend on $t$, and $c_1(t)=\bigl(2t^2+\frac12+(t^2+\frac12)^2\bigr)/(2\pi)$,
$c_2(t)=32/(\pi t^4)$; for $t>0$ and $w>0$ put $N_t(w)=\Delta_{1-w}(A_t)/\sqrt w$. In $D_t(1-v)$ the function $G_1$ comes
from the pairs of equal boundary points of $A_t$ and $G_2$ from the pairs of distinct boundary points.

\begin{proposition}\label{prop:ray-expansion}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item For every $t\in\R$ and every $\rho>-1$, $D_t$ is integrable on $(\rho,1]$.
For $t>0$ and $-1<\rho<1$, $\Delta_\rho(A_t)=\int_{(\rho,1)}D_t(\sigma)\,\dd\sigma$.
\item For $t\in\R$ and $0<v<2$, $D_t(1-v)=G(v)/\sqrt v$. For $t>0$ and $0<w\le1$,
$\Delta_{1-w}(A_t)=\int_0^wG(v)/\sqrt v\,\dd v$.
\item For $t\in\R$ and $0<v\le1$, $G_2(v)\le\frac2\pi e^{-t^2/(4v)}$. For $t>0$ and $0<v\le1$,
$0\le G_2(v)\le c_2(t)\,v^2$.
\end{enumerate}
Let $t>0$.
\begin{enumerate}[label=(\alph*),resume]
\item For $0<w\le1$,
$\bigl\lvert N_t(w)-M_t-M_t\frac{(1-t^2)w}{12}\bigr\rvert\le\frac25\bigl(c_1(t)+c_2(t)\bigr)w^2$.
\item For $0<w\le1$,
$M_t+M_t\frac{(1-t^2)w}{12}-\frac25c_1(t)\,w^2-\frac4\pi e^{-t^2/(4w)}\le N_t(w)$.
\item $N_t(w)\to M_t$ as $w\to0^+$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) For $\sigma\in(-1,1)$, $\phitwo\le1/(2\pi\sqrt{1-\sigma^2})$ (\cref{lem:orthant}(a)) gives
$\abs{D_t(\sigma)}\le8/(2\pi\sqrt{1-\sigma^2})$, and $D_t(1)=0$ by the conventions of \cref{app:lean}. The function
$\sigma\mapsto1/\sqrt{1-\sigma^2}$ is integrable on $(\rho,1]$, being nonnegative with the antiderivative $\arcsin$ on
$(-1,1)$ and $\arcsin$ continuous on $[-1,1]$; this gives the first claim.

Let $t>0$ and $H_c=\hs{e_0}c$, and put $\epsilon_{-t}=\epsilon_t=-1$ and $\epsilon_0=1$. Checking the four ranges of
$x_0\ne-t$ shows $\ind{A_t}=f$ $\gamma$-almost everywhere for $f=1-\ind{H_{-t}}+\ind{H_0}-\ind{H_t}$, as the point
$x_0=-t$ is a null set. So $\T\sigma\ind{A_t}=\T\sigma f$ at every point and $\Stab\sigma{A_t}=\int f\,\T\sigma f\,\dd\gamma$.
Expanding this bilinear form with \cref{lem:ou-elementary}(b), using $\int\T\sigma1\,\dd\gamma=1$,
$\int\T\sigma\ind{H_c}\,\dd\gamma=\gamma(H_c)=\Phibar(c)$ and $\int\ind{H_p}\T\sigma\ind{H_q}\,\dd\gamma=\Orth(\sigma,p,q)$
(\cref{lem:orthant}(e)), gives for $\sigma\in(-1,1)$
\[
\Stab\sigma{A_t}=1-2\Phibar(-t)+2\Phibar(0)-2\Phibar(t)+\sum_{p,q\in\{-t,0,t\}}\epsilon_p\epsilon_q\,\Orth(\sigma,p,q),
\qquad\Stab\sigma H=\Orth(\sigma,0,0).
\]
Let $F(\sigma)=\Delta_\sigma(A_t)$. By the derivative of the orthant function in the correlation, \cref{lem:orthant}(c),
and the symmetries of $\phitwo$ in \cref{lem:orthant}(a), the nine terms of the sum have the derivative
$2\phitwo(t,t;\sigma)+2\phitwo(t,-t;\sigma)-4\phitwo(t,0;\sigma)+\phitwo(0,0;\sigma)$, so $F'=-D_t$ on $(-1,1)$. As
$\sigma\to1^-$, $\Orth(\sigma,p,q)\to\Phibar(\max(p,q))$ (\cref{lem:orthant}(d)); the nine limits add up to
$\Phibar(-t)-\Phibar(0)+\Phibar(t)$, so $F(\sigma)\to\Phibar(0)-\gamma(A_t)=0$, as integrating $f$ gives
$\gamma(A_t)=1-\Phi(t)+\frac12-\Phibar(t)=\frac12$ (\cref{lem:tail-family}(a)). Also $F(1)=\gamma(H)-\gamma(A_t)=0$ by \cref{lem:sheppard}(a). Thus $F$ is continuous on
$[\rho,1]$ with the derivative $-D_t$ on $(\rho,1)$, which is integrable, and the fundamental theorem of calculus gives
$-F(\rho)=-\int_{(\rho,1]}D_t$; the point $1$ is a null set.

(b) For $\sigma=1-v$, $1-\sigma^2=v(2-v)>0$, $\sqrt{v(2-v)}=\sqrt v\sqrt{2-v}$, and the exponents of
$\phitwo(t,t;\sigma)$, $\phitwo(t,0;\sigma)$ and $\phitwo(t,-t;\sigma)$ are $-t^2/(2-v)$, $-t^2/(2v(2-v))$ and $-t^2/v$.
The second claim is (a) with $\rho=1-w$ and the substitution $\sigma=1-v$.

(c) For $0<v\le1$, $v\le2v(2-v)\le4v$, so $e^{-t^2/v}\le e^{-t^2/(2v(2-v))}\le e^{-t^2/(4v)}$; with $\sqrt{2-v}\ge1$
this gives $0\le G_2(v)\le\frac2\pi e^{-t^2/(4v)}$, and for $t>0$, $e^{-x}\le x^{-2}$ at $x=t^2/(4v)$ gives
$G_2(v)\le32v^2/(\pi t^4)$.

(d) Write $G_1=e^\lambda/\pi$ with $\lambda(v)=-t^2/(2-v)-\log(2-v)/2$. On $[0,1]$, $\lambda\le0$,
$\abs{\lambda'}\le t^2+\frac12$ and $\abs{\lambda''}\le2t^2+\frac12$, from $\lambda'(v)=-t^2/(2-v)^2+1/(2(2-v))$ and
$\lambda''(v)=-2t^2/(2-v)^3+1/(2(2-v)^2)$; hence $\abs{G_1''}=e^\lambda\abs{\lambda''+\lambda'^2}/\pi\le2c_1(t)$, and with
$a=G_1(0)=M_t/2$ and $a'=G_1'(0)=a(1-t^2)/4$ the Taylor bound gives $\abs{G_1(v)-a-a'v}\le c_1(t)v^2$ on $[0,1]$. Now
$\int_0^wv^{j-1/2}\,\dd v=2\sqrt w,\ \frac23w\sqrt w,\ \frac25w^2\sqrt w$ for $j=0,1,2$, and by (b),
\[
\sqrt w\,N_t(w)=2a\sqrt w+\tfrac23a'w\sqrt w+X-Y,\qquad
X=\int_0^w\frac{G_1(v)-a-a'v}{\sqrt v}\,\dd v,\quad Y=\int_0^w\frac{G_2(v)}{\sqrt v}\,\dd v,
\]
with $2a=M_t$, $\frac23a'=M_t(1-t^2)/12$, $\abs X\le\frac25c_1(t)w^2\sqrt w$ and, by (c), $0\le Y\le\frac25c_2(t)w^2\sqrt w$;
divide by $\sqrt w$.

(e) In (d), the first bound of (c) and $e^{-t^2/(4v)}\le e^{-t^2/(4w)}$ for $v\le w$ give
$Y\le\frac2\pi e^{-t^2/(4w)}\cdot2\sqrt w$.

(f) By (d), $\abs{N_t(w)-M_t}\le\abs{M_t(1-t^2)/12}\,w+\frac25(c_1(t)+c_2(t))w^2$, which tends to $0$.
\end{proof}

\begin{proposition}\label{prop:near-one}
Let $H$, $A_t$ for $t>0$, $\Delta_\rho$, $D_t$ and $M_t$ be as above, with $\gamma=\gamma_1$.
\begin{enumerate}[label=(\alph*)]
\item For every $t>0$: $A_t$ is measurable and $\gamma(A_t)=1/2$; for every $\rho\in(-1,1)$, $D_t$ is integrable on
$(\rho,1)$ and $\Delta_\rho(A_t)=\int_{(\rho,1)}D_t(\sigma)\,\dd\sigma$; and for every $w\in(0,1]$,
\[
\left\lvert\frac{\Delta_{1-w}(A_t)}{\sqrt w}-M_t-M_t\frac{(1-t^2)w}{12}\right\rvert
\le\frac25\Bigl(\frac{2t^2+\frac12+(t^2+\frac12)^2}{2\pi}+\frac{32}{\pi t^4}\Bigr)w^2 .
\]
\item For $0<t<1$, the function $\rho\mapsto\Delta_\rho(A_t)/\sqrt{1-\rho}$ is strictly decreasing on $[1-w_0,1)$, where
$w_0=\min\bigl(1-t^2,\ t^2/(8\log(512/(t^2(1-t^2))))\bigr)$.
\item For $t\ge1$, the function $\rho\mapsto\Delta_\rho(A_t)/\sqrt{1-\rho}$ is strictly increasing on
$[1-t^2/(2t^2+24),1)$.
\item Every $C\in\R$ such that $\sqrt{1-\rho}\,\Delta_r(B)\le C\sqrt{1-r}\,\Delta_\rho(B)$ for every measurable
$B\subseteq\R^1$ with $\gamma(B)=1/2$ and all $r,\rho$ with $0\le r\le\rho<1$ satisfies $C\ge1+2^{-12}$.
\end{enumerate}
\end{proposition}

\begin{proof}
For $\rho<1$ the quotient in (b) and (c) is $N_t(1-\rho)$.

(a) The measurability and $\gamma(A_t)=1/2$ are \cref{lem:tail-family}(a), and the rest is
\cref{prop:ray-expansion}(a), whose integrability on $(\rho,1]$ restricts to $(\rho,1)$, and \cref{prop:ray-expansion}(d).

(b), (c) Let $t>0$. Substituting $v=ws$ in \cref{prop:ray-expansion}(b) gives $N_t(w)=\int_0^1G(ws)/\sqrt s\,\dd s$ for
$0<w\le1$. On $(0,1]$, $0\le G_1\le1/\pi$ and $0\le G_2\le c_2(t)$ by \cref{prop:ray-expansion}(c), so the integrand is
integrable, and if $w_1,w_2\in(0,1]$ satisfy $G(w_1s)<G(w_2s)$ for every $s\in(0,1)$, then $N_t(w_1)<N_t(w_2)$. With
$E_1=e^{-t^2/(2-v)}$, $E_2=e^{-t^2/(2v(2-v))}$ and $E_3=e^{-t^2/v}$, the function $G=(E_1-2E_2+E_3)\,e^{-\log(2-v)/2}/\pi$
is differentiable on $(0,2)$ with derivative $R_t(v)\,e^{-\log(2-v)/2}/\pi$, where
\[
R_t(v)=E_1\frac{2-v-2t^2}{2(2-v)^2}-2E_2\frac{t^2(4-4v)}{(2v(2-v))^2}-\frac{E_2}{2-v}+E_3\Bigl(\frac{t^2}{v^2}+\frac1{2(2-v)}\Bigr),
\]
from the derivatives $-t^2/(2-v)^2$, $t^2(4-4v)/(2v(2-v))^2$ and $t^2/v^2$ of the three exponents and
$e^{-\log(2-v)/2}/(2(2-v))$ of $e^{-\log(2-v)/2}$.

Let $0<t<1$ and $0<v\le w_0$. Put $q=t^2(1-t^2)\le1/4$, so that $512/q\ge2048\ge e^7$, $v\le1/8$, $2-v\in[15/8,2]$
and $y=t^2/(8v)\ge\log(512/q)\ge7$, whence $e^{-y}\le t^2(1-t^2)/512$, and $y^2e^{-y}\le1/2$, as $y^2e^{-y}$ decreases
for $y\ge2$ and $49e^{-7}<1/2$. The term with $E_1$ is at least $E_1(1-t^2)/8\ge(1-t^2)/16$, as $2-v\ge1+t^2$ and
$t^2/(2-v)\le8/15<\log2$. Since $E_2\le e^{-2y}$, $(2-v)^2\ge3$ and $t^2/v^2=64y^2/t^2$ with $y^2/t^2\ge49$,
\[
2E_2\frac{t^2(4-4v)}{(2v(2-v))^2}+\frac{E_2}{2-v}\le e^{-2y}\Bigl(\frac{128y^2}{3t^2}+\frac8{15}\Bigr)
\le44e^{-2y}\frac{y^2}{t^2}\le\frac{11}{256}(1-t^2),
\]
the last step by $y^2e^{-y}\le1/2$ and $e^{-y}\le t^2(1-t^2)/512$. The term with $E_3$ is nonnegative, so
$R_t(v)\ge(1-t^2)(\frac1{16}-\frac{11}{256})>0$. As $w_0\le1$, $G$ is continuous on $(0,w_0]$ with a positive derivative
in its interior, hence strictly increasing there. For $1-w_0\le\rho_1<\rho_2<1$ and $w_i=1-\rho_i$ we have
$0<w_2<w_1\le w_0$, so $G(w_2s)<G(w_1s)$ for $s\in(0,1)$ and $N_t(w_2)<N_t(w_1)$, which is (b).

Let $t\ge1$ and $0<v\le t^2/(2t^2+24)$; then $v\le1/2$ and $2-v\in[3/2,2]$. The term with $E_1$ is at most $-E_1v/8$, as
$2-v-2t^2\le-v$, and $E_1\ge e^{-2t^2/3}$. Since $2v(2-v)\ge v$, $E_3\le E_2$, so the terms with $E_2$ together with
$E_3/(2(2-v))$ are at most $0$. With $y=t^2/v\ge2t^2+24$, $E_3t^2/v^2=e^{-y}y^3v/t^4\le16e^{-y/2}v\le16e^{-t^2-12}v$,
as $y^3e^{-y/2}$ decreases for $y\ge6$ and its value at $24$ is less than $0.085$; and $16e^{-t^2-12}<e^{-2t^2/3}/8$, as
$e^{12}>128$. Hence $R_t(v)<0$, $G$ is strictly decreasing on $(0,t^2/(2t^2+24)]$, and the argument of (b) gives (c).

(d) Let $t=7/10$ and $w=3/250$. From $3.14<\pi<3.15$, $\sqrt2\ge1.414$, $e^{-t^2/2}\ge0.755$ (by $1+x\le e^x$),
$e^{t^2/(4w)}\ge e^{10}e^{0.2}\ge2.718^{10}\cdot1.2$ (from $e>2.7182818283$ and $1+x\le e^x$) and
$2t^2+\frac12+(t^2+\frac12)^2=2.4601$, the two sides of the inequality below are bounded by rational numbers,
\begin{multline*}
\tfrac25c_1(t)\,w^2+\tfrac4\pi e^{-t^2/(4w)}\le\frac25\cdot\frac{2.4601}{6.28}\,w^2+\frac4{3.14}\cdot\frac1{2.718^{10}\cdot1.2}\\
<\frac{1.414\cdot0.755}{3.15}\Bigl(\frac{(1-t^2)w}{12}-2^{-12}\Bigr)\le M_t\frac{(1-t^2)w}{12}-2^{-12}M_t ,
\end{multline*}
where the middle inequality between rational numbers holds as the left number is less than $0.0000709$ and the right
number exceeds $0.0000901$. With \cref{prop:ray-expansion}(e) this gives $N_t(w)>(1+2^{-12})M_t$. Now let $C$ have the
property of (d), and let $w'\in(0,w)$. By (a), $B=A_t$ is measurable with $\gamma(B)=1/2$, and with $r=1-w$ and
$\rho=1-w'$ the hypothesis reads $N_t(w)\le C\,N_t(w')$. Letting $w'\to0^+$, \cref{prop:ray-expansion}(f) gives
$N_t(w)\le C\,M_t$. If $C<1+2^{-12}$, then $C\,M_t<(1+2^{-12})M_t<N_t(w)$, as $M_t>0$, which is impossible.
\end{proof}

\subsection{Multiples of an angle}

In this part $n\in\N$ and $\gamma=\gamma_n$. For $A\subseteq\R^n$, $u\in\R^n$, $b\in\R$ and $\sigma\in\R$ put
$\Delta_\sigma(A)=\Stab\sigma{\hs ub}-\Stab\sigma A$; when $\abs u=1$ and $\gamma(\hs ub)=1/2$, $b=0$ by \cref{lem:sheppard}(e).

Jones uses the sets $\{X:X_1\cdots X_n>0\}$ (his notation) as an example of mass escaping to infinity
\cite[p.~13]{Jones2026Regularity}; here, for $m\in\N$, $\Pim m=\{x\in\R^m:\prod_{i<m}x_i\ge0\}$. Let
$\operatorname{sign}(s)$ be $-1$, $0$ or $1$ according as $s<0$, $s=0$ or $s>0$, for $x\in\R^m$ let
$P(x)=\prod_{i<m}\operatorname{sign}(x_i)$, and for $\sigma\in\R$ let
\[
c(\sigma)=\int\operatorname{sign}(t)\int\operatorname{sign}\bigl(\sigma t+\sqrt{1-\sigma^2}\,y\bigr)\,\dd\Nor(y)\,\dd\Nor(t).
\]

\begin{lemma}\label{lem:sign-product}
Let $m\in\N$ and $\gamma=\gamma_m$.
\begin{enumerate}[label=(\alph*)]
\item $\Pim m$ is measurable, and $\ind{\Pim m}=\frac12+\frac12P$ $\gamma$-almost everywhere.
\item For $\sigma\in\R$ and $x\in\R^m$,
$\T\sigma P(x)=\prod_{i<m}\int\operatorname{sign}\bigl(\sigma x_i+\sqrt{1-\sigma^2}\,y\bigr)\,\dd\Nor(y)$, and
$\int P\,\T\sigma P\,\dd\gamma=c(\sigma)^m$.
\item Let $m\ge1$. Then $\int P\,\dd\gamma=0$, $\gamma(\Pim m)=1/2$, and for every $\sigma\in[-1,1]$,
$\Stab\sigma{\Pim m}=\bigl(1+c(\sigma)^m\bigr)/4$ and $c(\sigma)=(2/\pi)\arcsin\sigma$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\Pim m$ is the preimage of $[0,\infty)$ under the continuous map $x\mapsto\prod_ix_i$. Each hyperplane
$\{x:\ip{e_i}x=0\}$ is a null set, and if no $x_i$ vanishes, then $P(x)=\pm1$ with the sign of $\prod_ix_i$.

(b) In the coordinates of the standard basis, $\gamma$ is the image of $\Nor^{\otimes m}$ (\cref{sec:defs-gaussian}),
and $P$ is a product of bounded measurable functions of single coordinates; Fubini's theorem for products gives both
formulas.

(c) Since $\Nor$ is symmetric and $\operatorname{sign}$ is odd, $\int\operatorname{sign}\,\dd\Nor=0$, and the product
formula gives $\int P\,\dd\gamma=0$; with (a), $\gamma(\Pim m)=\frac12$. Let $\sigma\in[-1,1]$ and $f=\frac12+\frac12P$. By
\cref{lem:ou-elementary}(b), $\Stab\sigma{\Pim m}$ and $\int f\,\T\sigma f\,\dd\gamma$ are the integrals of
$F(x)F(\sigma x+\sqrt{1-\sigma^2}\,y)$ for $F=\ind{\Pim m}$ and $F=f$; as both arguments have the law $\gamma$, the almost
everywhere identity (a) may be used in both factors, also at $\sigma=\pm1$. Expanding with
$\int\T\sigma P\,\dd\gamma=\int P\,\dd\gamma=0$ and (b) gives $\Stab\sigma{\Pim m}=\frac14+\frac14c(\sigma)^m$. For $m=1$,
$\Pim1=\hs{e_0}0$, and \cref{lem:sheppard}(c) gives $\frac14(1+c(\sigma))=\frac14+\arcsin(\sigma)/(2\pi)$.
\end{proof}

\begin{proposition}\label{prop:angle-multiple}
For $n\in\N$, $A\subseteq\R^n$, $u\in\R^n$, $b\in\R$ and $\sigma\in\R$ put
$\Delta_\sigma(A)=\Stab\sigma{\hs ub}-\Stab\sigma A$, and for $m\in\N$ let $\Pim m=\{x\in\R^m:\prod_{i<m}x_i\ge0\}$.
\begin{enumerate}[label=(\roman*)]
\item Let $n,k\in\N$, let $A\subseteq\R^n$ be measurable with $\gamma(A)=1/2$, $u\in\R^n$ with $\abs u=1$, and
$b,g\in\R$ with $\gamma(\hs ub)=1/2$, and suppose that $0\le g$ and $kg\le\pi$, or that $0\le\cos g$ and
$\cos(kg)\le0$. Then $\Delta_{\cos(kg)}(A)\le k\,\Delta_{\cos g}(A)$.
\item Let $m\ge1$. Then $\Pim m$ is measurable, $\gamma_m(\Pim m)=1/2$, and for all $u\in\R^m$ with $\abs u=1$, all
$b$ with $\gamma_m(\hs ub)=1/2$ and all $\sigma\in[-1,1]$, $\Delta_\sigma(\Pim m)=(h-h^m)/4$ with
$h=(2/\pi)\arcsin\sigma$.
\item For all $u\in\R^3$ with $\abs u=1$ and $b$ with $\gamma_3(\hs ub)=1/2$, and $g=15\pi/32$,
$\Delta_{\cos g}(\Pim 3)=255/16384$ and $\Delta_{\cos(4g)}(\Pim 3)=21/256$.
\item For every $C\in\R$ and every $k\in\N$ with $k>0$ and $4\mid k$ there are $n\in\N$, a measurable $A\subseteq\R^n$
with $\gamma(A)=1/2$ and $g\in(0,\pi/2)$ such that for all $u\in\R^n$ with $\abs u=1$ and $b$ with
$\gamma(\hs ub)=1/2$: $\Delta_{\cos g}(A)>0$ and $C\,k\,\Delta_{\cos g}(A)<\Delta_{\cos(kg)}(A)$.
\end{enumerate}
\end{proposition}

In (iii), $21/256>4\cdot255/16384$. For $\theta\in[0,\pi]$, $\arcsin(\cos\theta)=\pi/2-\theta$, so the number $h$ of (ii)
at $\sigma=\cos\theta$ is $1-2\theta/\pi$.

\begin{proof}
In each part $\abs u=1$ and $\gamma(\hs ub)=1/2$, so $b=0$ and $H=\hs u0$.

(i) We first prove, for every measurable $A\subseteq\R^n$, $g\in\R$ and $k\in\N$, the union bound along a rotation
\[
\gamma(A)-\Stab{\cos(kg)}A\le k\bigl(\gamma(A)-\Stab{\cos g}A\bigr).
\]
All integrals over $\R^n\times\R^n$ are with respect to $\gamma\otimes\gamma$, with points $(x,y)$, and
$Z_\theta(x,y)=\ind A(\cos\theta\,x+\sin\theta\,y)$. The rotations
$(x,y)\mapsto(\cos\theta\,x+\sin\theta\,y,\,-\sin\theta\,x+\cos\theta\,y)$ preserve $\gamma\otimes\gamma$, as $\gamma$
is a centred Gaussian measure (a theorem of Mathlib), and so does $(x,y)\mapsto(x,-y)$, as $\gamma$ is symmetric. By
the rotation with $\theta=\alpha$, the addition formulas for $\cos\beta$ and $\sin\beta$, and the reflection, the pair
$(\cos\alpha\,x+\sin\alpha\,y,\cos\beta\,x+\sin\beta\,y)$ has the law of $(x,\rho x+\sqrt{1-\rho^2}\,y)$ with
$\rho=\cos(\beta-\alpha)$. On $\{0,1\}$, $\abs{a-b}=a+b-2ab$, and by \cref{lem:ou-elementary}(b) the integral of
$\ind A(x)\ind A(\rho x+\sqrt{1-\rho^2}\,y)$ is $\Stab\rho A$; hence $\int\abs{Z_\alpha-Z_\beta}=2\gamma(A)-2\Stab{\cos(\beta-\alpha)}A$.
Integrating the pointwise bound $\abs{Z_0-Z_{kg}}\le\sum_{j<k}\abs{Z_{jg}-Z_{(j+1)g}}$, where $Z_0(x,y)=\ind A(x)$, gives the
union bound.

Suppose first that $0\le g$ and $kg\le\pi$. With $\gamma(A)=1/2$ the union bound reads
$\frac12-\Stab{\cos(kg)}A\le k\bigl(\frac12-\Stab{\cos g}A\bigr)$. For the half-space, \cref{lem:sheppard}(d), which
requires $kg\in[0,\pi]$, gives $\frac12-\Stab{\cos(kg)}H=kg/(2\pi)$ and, for $k\ge1$, $\frac12-\Stab{\cos g}H=g/(2\pi)$ as
$0\le g\le kg\le\pi$; for $k=0$, $\cos(kg)=1$ and both sides of the claim vanish by \cref{lem:sheppard}(a). Subtracting
the identity for $H$ from the inequality for $A$ gives the claim.

Suppose next that $0\le\cos g$ and $\cos(kg)\le0$. For $\tau\in[0,1]$ and every measurable $B$ with $\gamma(B)=1/2$,
$\Stab\tau B\le\Stab\tau H$, by \cref{prop:borell}(c) for $\tau<1$ and by \cref{lem:sheppard}(a) for $\tau=1$; so
$\Delta_{\cos g}(A)\ge0$. Let $\tau=-\cos(kg)\in[0,1]$ and $B=\{x:-x\in A\}$, which is measurable with $\gamma(B)=1/2$ as
$\gamma$ is symmetric. By \cref{lem:sheppard}(b), $\Stab{-\tau}A=\int\ind B\,\T\tau\ind A\,\dd\gamma$, and as
$\ind{A^{\mathrm c}}=1-\ind A$ and $\T\tau1=1$, $\int\ind B\,\T\tau\ind{A^{\mathrm c}}\,\dd\gamma=\frac12-\Stab{-\tau}A$. By
\cref{lem:ou-elementary}(b), $\chi_{\ind{A^{\mathrm c}}-\ind B}(\tau)\ge0$, which \cref{lem:bilinear}(a) expands to
$2\bigl(\frac12-\Stab{-\tau}A\bigr)\le\Stab\tau{A^{\mathrm c}}+\Stab\tau B\le2\Stab\tau H$. By \cref{lem:sheppard}(c),
$\Stab{-\tau}H=\frac12-\Stab\tau H$, so $\Delta_{\cos(kg)}(A)\le0\le k\,\Delta_{\cos g}(A)$.

(ii) \Cref{lem:sign-product}(a),(c) give the measurability, $\gamma_m(\Pim m)=1/2$ and
$\Stab\sigma{\Pim m}=(1+h^m)/4$, and \cref{lem:sheppard}(c) gives $\Stab\sigma H=\frac14+\arcsin(\sigma)/(2\pi)=(1+h)/4$.

(iii) By (ii) with $m=3$ and $h=1-2\theta/\pi$ at $\sigma=\cos\theta$: at $\theta=g=15\pi/32$, $h=1/16$ and
$(h-h^3)/4=255/16384$; and $4g=15\pi/8=2\pi-\pi/8$, so $\cos(4g)=\cos(\pi/8)$, $h=3/4$ and $(h-h^3)/4=21/256$.

(iv) Let $k=4j$ with $j\ge1$, let $N=\lceil4j\abs C\rceil+8j\in\N$, so that $N\ge4j\abs C+8j\ge8$, and take
$n=N^2$, $A=\Pim{N^2}$ and $g=\pi/2-\pi/(2N)\in(0,\pi/2)$; by (ii), $A$ is measurable with $\gamma(A)=1/2$. At
$\sigma=\cos g$, $h=1/N$, so $\Delta_{\cos g}(A)=(1/N-N^{-N^2})/4>0$. Further $kg=2\pi j-2\pi j/N$, so
$\cos(kg)=\cos(2\pi j/N)$ with $0\le2\pi j/N\le\pi/4$, and $h=1-4j/N\in[0,1-4/N]$. Since $(1-4/N)^{N^2}\le1/N$ (from
$1-x\le e^{-x}$ and $N\le e^{4N}$), $\Delta_{\cos(kg)}(A)\ge(1-4j/N-1/N)/4$. On the other side,
$C\,k\,\Delta_{\cos g}(A)=jC(1/N-N^{-N^2})\le j\abs C/N<(N-4j-1)/(4N)$, because $N>4j\abs C+4j+1$.
\end{proof}

\begin{corollary}\label{cor:angle-unrestricted}
It is not true that for all $n\in\N$, all measurable $A\subseteq\R^n$ with $\gamma(A)=1/2$, all $u\in\R^n$ with
$\abs u=1$ and $b\in\R$ with $\gamma(\hs ub)=1/2$, all $\rho\in[-1,1]$ and all integers $j\ge1$,
\[
\Delta_{\cos(j\arccos\rho)}(A)\le j\,\Delta_\rho(A).
\]
\end{corollary}

\begin{proof}
Take $n=3$, $A=\Pim3$, which is measurable with $\gamma_3(\Pim3)=1/2$ by \cref{prop:angle-multiple}(ii), $u=e_0$ and
$b=0$, for which $\gamma_3(\hs{e_0}0)=\Phibar(0)=1/2$, $\rho=\cos(15\pi/32)$ and $j=4$. Since $15\pi/32\in[0,\pi]$,
$\arccos\rho=15\pi/32$, and \cref{prop:angle-multiple}(iii) turns the inequality into $21/256\le4\cdot255/16384=255/4096$,
which is false.
\end{proof}

For $k\in\N$ with $k\le3$ the inequality of \cref{prop:angle-multiple}(i) holds for every $g\in[0,\pi/2]$: for all
$n$, measurable $A\subseteq\R^n$ with $\gamma(A)=1/2$, $u$ with $\abs u=1$ and $b$ with $\gamma(\hs ub)=1/2$,
$\Delta_{\cos(kg)}(A)\le k\,\Delta_{\cos g}(A)$. Indeed either $kg\le\pi$, or $\pi<kg\le3\pi/2$ and then
$\cos(kg)\le0\le\cos g$. By the proof of \cref{cor:angle-unrestricted} this fails for $k=4$ and $g=15\pi/32$.

For sets of every measure, \cref{thm:comparison} gives a comparison at multiples of an angle. Let $n,k\in\N$, let
$A\subseteq\R^n$ be measurable, $u\in\R^n$ with $\abs u=1$, $b\in\R$ with $\gamma(\hs ub)=\gamma(A)$, and $g\in\R$ with
$0<g\le\pi/2$ and $0\le\cos(kg)\le\cos g<1$. Then $\Delta_{\cos(kg)}(A)\le\cot(g/2)\,\Delta_{\cos g}(A)$, and if moreover
$k\ge1$ and $kg>\pi$, then $\Delta_{\cos(kg)}(A)\le k\,\Delta_{\cos g}(A)$. Indeed, with $r=\cos(kg)$ and $\rho=\cos g$,
\cref{thm:comparison}(a) gives $\sqrt{1-\rho}\,\Delta_r(A)\le\sqrt{1+\rho-2r}\,\Delta_\rho(A)\le\sqrt{1+\rho}\,\Delta_\rho(A)$,
as $r\ge0$ and $\Delta_\rho(A)\ge0$ (\cref{prop:borell}(c)); with $1-\cos g=2\sin^2(g/2)$ and $1+\cos g=2\cos^2(g/2)$
this is the first bound. For the second, $\tan(g/2)>g/2$ gives $\cot(g/2)<2/g<k$, as $kg>\pi>2$.

\section{Open question}\label{sec:open}

What is the least constant $C$ such that $\sqrt{1-\rho}\,\Delta_r\le C\sqrt{1-r}\,\Delta_\rho$ for every
$n$, every measurable $A\subseteq\R^n$, every half-space $H=\hs ub$ with $\abs u=1$ and
$\gamma(H)=\gamma(A)$, and all $0\le r\le\rho<1$? By \cref{thm:comparison}(b) and
\cref{prop:near-one}(d), $1+2^{-12}\le C\le\sqrt2$.

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. They are declarations of batch \texttt{B0070} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, of the Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0016/lean}{\texttt{papers/P0016/lean}} of
\cite{li2026math}, of batch \texttt{B0130} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\revb}{\texttt{\StrLeft{\revb}{8}}}, of the Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0016/lean-barycentre}{\texttt{papers/P0016/lean-barycentre}}
of \cite{li2026math}, of batch \texttt{B0129} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\revc}{\texttt{\StrLeft{\revc}{8}}}, of the Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0016/lean-sharp}{\texttt{papers/P0016/lean-sharp}} of
\cite{li2026math}. A path such as
\path{B0070/Statements/Main.lean} denotes the file
\path{batches/B0070/B0070/Statements/Main.lean} of \cite{clarelab2026math} at that commit, the
commit of the tag \texttt{B0070}, and the names in it are relative to the
namespace \texttt{B0070}. A path such as \path{P0016/Theorems.lean} denotes the file
\path{papers/P0016/lean/P0016/Theorems.lean} of \cite{li2026math}, and the names in it are relative
to the namespace \texttt{P0016}. A path such as \path{B0130/Barycentre.lean} denotes the file
\path{batches/B0130/B0130/Barycentre.lean} of \cite{clarelab2026math} at the commit of the tag
\texttt{B0130}, and the names in it are relative to the namespace \texttt{B0130}; this batch contains
an unchanged copy of the files of batch \texttt{B0070} that it uses, and a path beginning with
\path{B0070/} always denotes the file of batch \texttt{B0070} described above. A path such as
\path{P0016Barycentre/Theorems.lean} denotes the file
\path{papers/P0016/lean-barycentre/P0016Barycentre/Theorems.lean} of \cite{li2026math}, and the names
in it are relative to the namespace \texttt{P0016Barycentre}. A path such as
\path{B0129/QuadraticPerturbation.lean} denotes the file \path{batches/B0129/B0129/QuadraticPerturbation.lean} of
\cite{clarelab2026math} at the commit of the tag \texttt{B0129}, and the names in it are relative to the namespace
\texttt{B0129}; this batch also contains an unchanged copy of the files of batch \texttt{B0070} that it uses, and a
path beginning with \path{B0070/} always denotes the file of batch \texttt{B0070} described above. A path such as
\path{P0016Sharp/Theorems.lean} denotes the file \path{papers/P0016/lean-sharp/P0016Sharp/Theorems.lean} of
\cite{li2026math}, and the names in it are relative to the namespace \texttt{P0016Sharp}.

The following conventions describe the corresponding Lean expressions, and the paper uses them
throughout. For real $x$ we put $x/0=0$, $0^{-1}=0$ and $\log0=0$, and
$\sqrt t=0$ for $t<0$. All subtractions in the deficit and moment formulas are real subtractions.
Integrals are Bochner integrals: for a measure $\mu$ and a function $f$ with values in a real normed
space $V$, $\int f\,\dd\mu$ is the integral of $f$ if $V$ is complete and $f$ is $\mu$-integrable, and
$0$ otherwise, and $\int_Bf\,\dd\mu$ is the integral with respect to the restriction of $\mu$ to $B$.
For real $a$ and $c$, $\int_a^cf(r)\,\dd r$ is the oriented integral, equal to $\int_{(a,c]}f$ if $a\le c$
and to $-\int_{(c,a]}f$ if $c<a$. For a measure $\mu$ and an arbitrary set $B$, $\mu(B)$ is the outer
measure of $B$; for the probability measures $\Nor$ and $\gamma$ of \cref{sec:defs-gaussian} it is a
real number in $[0,1]$.

\input{leanmap}

\end{document}